\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\renewcommand{\needspace}[1]{\Needspace*{#1}}
\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\usepackage{tikz}
\newcommand{\C}{\mathbb{C}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\arsinh}{arsinh}
\newcommand{\HH}{\mathbb{H}}

\begin{document}

\title{Nearly neutral cycles of unicritical polynomials}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{\href{mailto:manvirjaswal@icloud.com}{manvirjaswal@icloud.com}}
\urladdr{\url{https://manvirjaswal.github.io}}
\date{December 23, 2026}
\subjclass[2020]{Primary 37F46; Secondary 37F10, 37F25, 30F45}
\keywords{Multibrot set, Mandelbrot set, hyperbolic component, multiplier map, nearly neutral cycle, invariant quadratic differential, hyperbolic metric, local connectivity, renormalization}
\hypersetup{pdftitle={Nearly neutral cycles of unicritical polynomials},pdfauthor={Manvir Jaswal},pdfkeywords={Multibrot set, Mandelbrot set, hyperbolic component, multiplier map, nearly neutral cycle, invariant quadratic differential, hyperbolic metric, local connectivity, renormalization}}

\begin{abstract}
For $z^d+c$ with $d\ge2$ we show that the inverse branches of the multiplier on the hyperbolic components extend injectively to disks about every point $\xi\ne1$ of the unit circle, with a radius that depends only on $d$ and $|\xi-1|$ and not on the period. Distinct branches of one period have disjoint images on the same disk, the images of the disks of half the radius shrink as the period grows, and no multiplier has a critical value in the disks. No $z^d+c$ has two distinct cycles of the same exact period whose multipliers both lie close to the unit circle and away from~$1$; how close depends only on $d$ and the distance from~$1$, not on the period. For $d=2$ the inverse multiplier of every satellite component also extends injectively to a disk about~$1$ whose radius is an absolute constant, and the critical values of the multiplier maps stay away from the unit disk uniformly in the period, which answers a question of Belova and Gorbovickis. We deduce that the limbs of a component of period $p$ at internal angles away from~$0$ shrink as $p$ grows, once their denominators exceed a multiple of $p$ that depends only on the distance of the angle from~$0$. So the Mandelbrot set is locally connected at every infinitely renormalizable parameter with infinitely many satellite renormalizations of this kind.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

Fix an integer $d\ge2$. A cycle $B$ of exact period $p$ of $P_c(z)=z^d+c$ has multiplier $\mu=(P_c^p)'(b)$, $b\in B$. Where $\mu\ne1$, both continue holomorphically in $c$. How does the multiplier vary with $c$ when it is close to the unit circle, and which bounds hold for all periods at once? For $d=2$, Belova and Gorbovickis asked whether the critical values of the multiplier maps stay away from the unit disk uniformly in the period \cite[\S5]{BG}.

A hyperbolic component of period $p$ is a connected component of the set of $c$ for which $P_c$ has an attracting cycle of exact period $p$. On it the multiplier of this cycle is a function with values in the unit disk $\D$. Our main result is \cref{thm:charts}. Near every point $\xi\ne1$ of the unit circle, the inverse branches of this function extend past the circle to a disk about $\xi$ whose radius depends only on $d$ and $|\xi-1|$, and not on the period. The extensions are injective, distinct branches of one period have disjoint images on the same disk, and no multiplier has a critical value in the disk. For $d=2$ we also show that the multiplier has nonzero derivative in $c$ near~$1$ and that the charts of satellite components extend injectively to a disk about~$1$ whose radius is an absolute constant (\cref{thm:one}); so the answer to the question above is yes (\cref{cor:BG}).

That one radius serves all periods matters for the Mandelbrot set $M$, the case $d=2$. The images of the disks of half that radius then shrink as the period $p$ grows, and they contain the limbs of the components of period $p$, at internal angles away from~$0$, whose denominators exceed a suitable fixed multiple of $p$. At an infinitely renormalizable parameter the periods of the renormalizations tend to infinity, and $M$ is locally connected there if infinitely many of them are satellite renormalizations of this kind (\cref{thm:limbs}). The proof of \cref{thm:limbs}(2) uses only \cref{thm:charts} and classical facts, and it gives explicit connected neighborhoods of each of these parameters, the limbs, with diameters bounded in terms of the periods. That $M$ is locally connected at every parameter is proved in our paper on local connectivity~\cite[Theorem~1.1]{JasLC}; that proof uses the present paper, through our paper on unbounded denominators~\cite{JasSat}, and the proof of \cref{thm:limbs}(2) uses neither of the two.

\Cref{thm:twins}, the input of \cref{thm:charts} that excludes two cycles of one period, is also a statement of its own.

\begin{theorem}[no twins]\label{thm:twins}
For every $\delta>0$ there is $\eta>0$, depending only on $d$ and $\delta$, such that for no $c\in\C$ does $z^d+c$ have two distinct cycles of the same exact period whose multipliers both lie at distance less than $\eta$ from points of the unit circle at distance at least $\delta$ from $1$.
\end{theorem}

\begin{remark}\label{rem:twins}
Of two examples for $d=2$, the first bounds $\eta$ in terms of $\delta$, and the second shows that the theorem fails for cycles of different periods. In the first, $c=\xi/2-\xi^2/4$ with $|\xi|=1$ and $\xi\ne1$. The two fixed points have multipliers $\xi$ and $2-\xi$, and $\bar\xi$, a point of the circle at distance $|\xi-1|$ from $1$, satisfies $|(2-\xi)-\bar\xi|=|\xi-1|^2$; so $\eta\le\delta^2$ in \cref{thm:twins} for $\delta\le2$. For the second, let $H_q$ be the hyperbolic component of period $q$ attached to the main cardioid at internal angle $t_q=(q-1)/(2q)$, $q\ge3$ odd, and let $c_q\in\partial H_q$ be the point where the $q$-cycle has multiplier $-1$. Let $\mu_q$ be the multiplier of the fixed point of $z^2+c_q$ that continues the attracting fixed point of the cardioid. By the Pommerenke--Levin--Yoccoz inequality \cite{Pom86,Lev91,Pet93}, \cite[Theorem~I.B]{Hub93}, it satisfies $|\log\mu_q-2\pi it_q|\le2\log2/q$ for a branch of the logarithm. So $z^2+c_q$ has cycles of periods $1$ and $q$ with multipliers $\mu_q\to-1$ and $-1$.
\end{remark}

On a hyperbolic component $H$ the multiplier of the attracting cycle is a proper map $\mu_H\colon H\to\D$ of degree $d-1$, ramified only over $0$ \cite[\S3.2, Theorem~4.5, Corollary~4.7]{EMS}, \cite[Theorem~2]{Le11}. For $d=2$ it is a conformal isomorphism (Douady and Hubbard; see \cite[Theorem~6.5]{Mil00}), and its inverse $\psi_H$ is the \emph{multiplier chart} of $H$. The points $\psi_H(0)$ and $\psi_H(1)$, the latter for the continuous extension of $\psi_H$ to $\overline\D$, are the \emph{center} and the \emph{root} of $H$. If $t$ is a rational number with denominator $q\ge2$, then the component $H'$ \emph{attached to $H$} at internal angle $t$ has its root at $\psi_H(e^{2\pi it})$, and its period is $q$ times that of $H$; such components are the \emph{satellite components} \cite[Theorem~6.5]{Mil00}. We write $D(a,s)$ for the open disk of center $a$ and radius $s$.

\begin{theorem}\label{thm:charts}
For every $\delta>0$ there is $\rho\in(0,1/2)$, depending only on $d$ and $\delta$, such that for every $\xi$ with $|\xi|=1$ and $|1-\xi|\ge\delta$, with $\Delta=D(\xi,\rho)$:
\begin{enumerate}[(1)]
\item for each hyperbolic component $H$ of $z^d+c$, each of the $d-1$ inverse branches of $\mu_H$ on $\Delta\cap\D$ extends to an injective holomorphic map on $\Delta$;
\item the images of $\Delta$ under all distinct branches of one exact period, branches of one component included, are pairwise disjoint;
\item the diameters of the images of $D(\xi,\rho/2)$ under these branches tend to $0$ as the period grows, uniformly in $\xi$;
\item no multiplier of a cycle of any exact period $p$, continued as a function of $c$, has a critical value in $\Delta$.
\end{enumerate}
\end{theorem}

In (3) the convergence is uniform over the components and branches of each period, with $\diam\psi(D(\xi,\rho/2))\le108\sqrt{\area H/\pi}$ for every branch $\psi$ of a component $H$ (\cref{ss:proofcharts}), and in (4) a critical value is a value $\mu(c_0)$ of a local branch $c\mapsto\mu(c)$ of the multiplier of a cycle of period $p$ with $\mu'(c_0)=0$.

For every $d$ the fixed point $b$ of the period-one component satisfies $c=b-b^d$ and $\mu=db^{d-1}$, so $dc/d\mu=(1-\mu)\,db/d\mu$ vanishes at $\mu=1$; the extension of this branch is not injective near $1$, and $\rho\le\delta$ in \cref{thm:charts}. Neither $\rho$ nor $\eta$ is computed here, since both come from compactness arguments.

For $d=2$ each component has one branch, $\psi_H$. A disk about $1$ must be excluded in (1), since for a primitive component $\psi_H$ extends holomorphically past the root with a critical point at multiplier $1$ \cite[Theorem~6.5]{Mil00}. For satellite components, which are attached to another component at a point where its multiplier is a root of unity other than~$1$, it need not be.

\begin{theorem}\label{thm:one}
Let $d=2$.
\begin{enumerate}[(1)]
\item There is an absolute $\eta_0\in(0,1)$ such that, if a cycle of $z^2+c$ has multiplier $\mu$ with $0<|\mu-1|<\eta_0$, then $\mu'\ne0$ at $c$.
\item There is an absolute $\varkappa\in(0,1/2)$ such that for every satellite component $H$ the function $\psi_H$ extends holomorphically to the disk $D(0,1+\varkappa)$, and the extension is injective on $D(\xi,\varkappa)$ for every $\xi$ with $|\xi|=1$.
\end{enumerate}
\end{theorem}

With \cref{thm:one}(1), proved in \cref{app:chart}, and \cref{thm:charts}(4) we answer the question of Belova and Gorbovickis. For $n\ge1$ let $\lambda_n$ be the multiplier map on the curve $\mathrm{Per}_n/\mathbb Z_n$ of \cite[\S5]{Mil00}, which contains the cycles of exact period $n$ of $z^2+c$. By \cite[Lemma~5.2]{Mil00}, where $\lambda_n\ne1$, $c$ is a local coordinate on this curve, so there the critical values of $\lambda_n$ are values $\mu(c_0)$ with $\mu'(c_0)=0$, as in \cref{thm:charts}(4); near each point where $\lambda_n=1$, $\lambda_n$ is itself a local coordinate, so $1$ is not a critical value.

\begin{corollary}\label{cor:BG}
Let $d=2$. The critical values of the maps $\lambda_n$ are bounded away from the unit disk uniformly in $n$: there is an absolute $\rho_2>0$ such that for every $n\ge1$ no critical value of $\lambda_n$ has modulus less than $1+\rho_2$.
\end{corollary}

\Cref{thm:charts}(1) also bounds the distortion of the charts for $d=2$. By the Koebe distortion theorem applied to $w\mapsto\psi_H(\xi+\rho w)$ on $\D$, for every component $H$, every point $\xi$ of the unit circle with $|\xi-1|\ge\delta$ and all $\mu_1\in D(\xi,\rho/2)$ we have $4/27\le|\psi_H'(\mu_1)/\psi_H'(\xi)|\le12$. Moreover, $\psi_H(D(\xi,\rho/2))$ lies between the disks about $\psi_H(\xi)$ of radii $\tfrac29\rho|\psi_H'(\xi)|$ and $2\rho|\psi_H'(\xi)|$. Away from multiplier~$1$, these are the uniform bounds on the shape of the components that Belova and Gorbovickis suggested obtaining from Koebe's theorem \cite[\S5]{BG}.

The next theorem concerns infinitely renormalizable parameters $c$. Their renormalization periods $1=p_0<p_1<\cdots$ are the periods of the nested small copies of $M$ that contain $c$. Let $H_n$ be the component of period $p_n$ with the same center as the copy of period $p_n$. The next renormalization is of satellite type if the next copy has its root on $\partial H_n$. The multiplier of $H_n$ there is $e^{2\pi it_{n+1}}$; the internal angle $t_{n+1}$ of the root of the satellite copy on $\partial H_n$ is its rotation number, of denominator $q_{n+1}=p_{n+1}/p_n$ (\cref{sec:shrinking}).

\begin{theorem}\label{thm:limbs}
Let $d=2$. For every $\eps\in(0,1/2]$ there is $C(\eps)>0$ such that the following hold.
\begin{enumerate}[(1)]
\item For a hyperbolic component $H$ of period $p$ and a rational $t$ with $\dist(t,\mathbb Z)\ge\eps$ whose denominator $q$ satisfies $q>C(\eps)p$, let $L(H,t)$ be the connected component of $M\setminus\{c(H,t)\}$ disjoint from $H$, where $c(H,t)$ is the point of $\partial H$ at which $\mu_H$, extended continuously, equals $e^{2\pi it}$. Then $L(H,t)\subset\psi_H(D(e^{2\pi it},\rho/4))$, where $\rho$ is the radius of \cref{thm:charts} for $\delta=4\eps$ and $\psi_H$ is extended as in \cref{thm:charts}; in particular $\diam L(H,t)$ tends to $0$ as $p\to\infty$, uniformly in $H$ and $t$.
\item Let $c$ be infinitely renormalizable, with renormalization periods $p_n$. If at infinitely many levels $n$ the next renormalization is of satellite type, with rotation number $t_{n+1}$ at distance at least $\eps$ from $\mathbb Z$ and denominator $q_{n+1}>C(\eps)p_n$, whatever the other levels, then $M$ is locally connected at $c$.
\end{enumerate}
\end{theorem}

Under the hypotheses of \cref{thm:limbs}(1) we also have
\[
\diam L(H,t)\le K_\eps\,\frac pq\,\sqrt{\area H},
\]
where $K_\eps$ depends only on $\eps$ (end of the proof of \cref{thm:limbs}(1)). When $q$ is comparable to $p$, it is the area of $H$ that gives shrinking.

For (1), Yoccoz's form of the inequality in \cref{rem:twins} keeps the multiplier of the cycle continued from $H$ within $O(p/q)$ of $e^{2\pi it}$ on the whole limb, inside the disks of \cref{thm:charts}, which applies with $\delta=4\eps$ since $|e^{2\pi it}-1|\ge4\dist(t,\mathbb Z)$. The limb is connected, so it lies in one chart image (for the main cardioid see \cref{fig:limb}), as in \cite[proof of Proposition~4.2(b)]{Hub93} and \cite[Theorem~5(1)]{Le09}. In (2) these limbs, at the levels of the hypothesis, are connected neighborhoods of $c$ in $M$. The constant $C(\eps)$ is defined through $\rho(4\eps)$, so it is not computed either.

In (2) linear growth of $q_{n+1}$ in $p_n$ along the levels of the hypothesis suffices. At those levels the next period, $p_{n+1}=q_{n+1}p_n$, exceeds $C(\eps)p_n^2$. The class of parameters in (2) is not empty; an example follows the proof of \cref{thm:limbs}. \Cref{sec:shrinking} proves \cref{thm:limbs} and a criterion for the nested small copies of $M$ around an infinitely renormalizable parameter $c$ to shrink to $c$ (\cref{cor:pinned}), in terms of multipliers on $M_\infty$, the intersection of these copies. Besides \cref{thm:charts}, \cref{sec:shrinking} uses Lyubich's correspondence of renormalization periods and small copies \cite{Lyu} and standard facts on wakes and tuning \cite{Mil00,DH85,Hai00}; only the last conclusion of \cref{cor:pinned}, local connectivity at $c$, uses Schleicher's fibers \cite{Sch99,Sch04} with our paper on primitive copies~\cite{JasA}.

\subsection*{What was known}
With no margin, that is, for multipliers in the closed unit disk, \cref{thm:twins} and parts (1), (2) and (4) of \cref{thm:charts} are classical. For \cref{thm:twins} this is the Fatou--Shishikura inequality: a polynomial of degree $d$ has at most $d-1$ non-repelling cycles in $\C$ \cite[Chapter~I, \S1]{DH85}, \cite{Sh87}, and $z^d+c$ at most one, by Epstein's form, which counts critical orbits \cite[Theorem~1]{Ep99}. For \cref{thm:charts} it is the statement that the multiplier of a non-repelling cycle has nonzero derivative in $c$ where $\mu\ne0,1$ \cite[Theorem~2]{Le11}; for $d=2$ see also \cite[Proposition~20]{EpT}, for multipliers in the closed unit disk other than $0$ and $1$, and \cite[proof of Theorem~6.5]{Mil00}.

With a margin that depends on the period, Levin proved two results for $d=2$. The first is that $\mu'\ne0$ for cycles of period $n$ with $1<|\mu|<e$ and $n|\mu-1|>K_n(c)\log|\mu|$, where $K_n(c)\le B_04^n$ \cite[Theorem~3 and Corollary~2.1(B)]{Le09}; the margin from this bound is of order $n4^{-n}$. The second is that each chart $\psi_H$ extends holomorphically across the unit circle away from $1$, on a domain depending on the period, and univalently on a smaller domain \cite[Theorem~4]{Le09}; for satellite components he also extended it at $1$, on domains that shrink as the period grows \cite[Theorem~4]{Le11b}. In \cref{thm:charts} the margin depends on $d$ and $\delta$ alone, and part (2) adds the disjointness of the images of different components; in \cref{thm:one}(2) it is absolute.

In the computations of Belova and Gorbovickis the smallest modulus they found for a critical value of $\lambda_n$ falls from $7.384$ at $n=3$ to $3.610$ at $n=10$ \cite[Table~3]{BG}. The critical points of $\lambda_n$ equidistribute on $\partial M$ \cite{FG21}, and they accumulate on a bounded connected set strictly larger than $M$ \cite{FG22}; these results locate the critical points, not the critical values. Part (4) of \cref{thm:charts} adds a band free of critical values for all $n$ at once: no critical value $w$ of $\lambda_n$ satisfies $||w|-1|<\rho(\delta)$ and $|w/|w|-1|\ge\delta$. \Cref{thm:one}(1) excludes critical values in $D(1,\eta_0)\setminus\{1\}$, and with the closed unit disk this gives \cref{cor:BG}.

For \cref{thm:limbs}(1), the limbs of a fixed $H$ shrink as $q\to\infty$ by Yoccoz's argument \cite[Proposition~4.2(b)]{Hub93}, with $\diam L(H,t)$ at most $A_Hp\log2/q$ if the root of $H$ is not primitive and $A_H(p\log2/q)^{1/2}$ if it is, for a constant $A_H$ depending on $H$ \cite[Remark~4.3]{Hub93}. Levin bounded $\diam L(H,t)$, for $t=a/q\in(-1/2,1/2]$ in lowest terms, by a constant times $4^p/|a|$ \cite[Theorem~1]{Le09}, and by a constant times $8^p/q$ if $H$ is not primitive \cite[Theorem~6]{Le11b}.

For \cref{thm:limbs}(2), local connectivity at the parameters whose $q_{n+1}$ grow exponentially in $p_n$ along the levels of the hypothesis is Levin's theorem \cite[Theorem~1]{Le11b}, and his theorem on the limits of satellite nests needs the rotation numbers to tend to $0$ \cite[Theorem~2(1)]{Le11b}, \cite[Theorem~1]{Lev14}. Local connectivity of $M$ was also known for sufficiently big type \cite{Lyu97}, under the decoration and molecule conditions \cite{KL08,KL09}, for bounded primitive combinatorics \cite{Kah06}, at some satellite parameters of bounded type \cite{DL23} and at the Feigenbaum points \cite{DL26}, for parabolically bounded families of prime primitive types \cite{KKL26}, and for satellite renormalizations at the angles $\pm1/q$ with growing denominators \cite[Theorem~A and Corollary~2.6]{Red26}; for the elephant eyes it is outlined in \cite{KL26}. Cheraghi and Shishikura proved that the copies shrink exponentially, and that $M$ is locally connected at their limit, for parameters that are infinitely renormalizable of satellite type with rotation numbers satisfying a quadratic growth condition on their modified continued fractions \cite[Theorem~D]{CS15}. The parameters of \cref{thm:limbs}(2) include those named above to which Levin's theorem applies, and lie in none of the other classes (\cref{rem:classes}).

\subsection*{The idea}
\Cref{thm:charts} follows from two statements that are uniform in the period. A cycle is \emph{nearly neutral} if its multiplier is close to the unit circle, inside or outside. The multiplier of a nearly neutral cycle away from $1$ has nonzero derivative in $c$ (\cref{prop:regular}), a transversality statement uniform in the period, and there are no twins: no two distinct cycles of one exact period have such multipliers (\cref{prop:twins}, which gives \cref{thm:twins}). These suffice for the following reason. The curve of cycles of exact period $p$ with multiplier different from $1$ is mapped properly to $\C\setminus\{1\}$ by the multiplier, so by the first statement its part over $\Delta$ consists of sheets mapped homeomorphically onto $\Delta$. By the second, the projection to $c$ is injective on their union. So the inverse branches of $\mu_H$ on $\Delta\cap\D$ extend over their sheets to injective maps on $\Delta$ with disjoint images. The images of the concentric disks of half the radius shrink as the period grows, since the images of their parts inside the unit disk lie in hyperbolic components of vanishing area, and Koebe's theorem bounds the diameter of each image by a constant times the square root of the area of its component (\cref{ss:proofcharts}).

Suppose that one of the two statements fails for multipliers that tend to the unit circle. Either failure gives a quadratic differential $Q$ with double poles on the cycles that is invariant under push-forward by $P=P_c$ (\cref{lem:levin}). If the first statement fails, the multiplier $\mu$ of a cycle is stationary, $\mu'=0$, and $Q$ is Levin's differential of that cycle; if the second fails for two cycles $B$ and $W$ with multipliers $\mu$ and $\lambda$, $Q$ is the combination of their two Levin differentials with coefficients $\beta_B,\beta_W$, not both zero, such that $\beta_B\mu'/\mu+\beta_W\lambda'/\lambda=0$. The push-forward of $|Q|$ exceeds $|Q|$ by a nonnegative density. The total of this density, the created mass (Epstein's $\mathrm{Dec}$ \cite[\S4]{Ep99}), is by Epstein's Balance Principle the sum of $2\pi\log|\mu|$ over the cycles, weighted by the moduli of the coefficients of their double poles, so, after normalizing, it tends to $0$. In the limit the inverse branch of $P^p$ that fixes a suitable point of the cycle pulls $Q$ back to $kQ$ with $k\in[0,1]$, and $k=1$ since the limiting multiplier has modulus $1$, so $Q$ is invariant under this branch and under its analytic continuations. This is impossible if some continuation differs from the branch over a nearby disk $V$. Together the two would carry twice the mass of $V$, but a tree bound, which follows mass down the tree of preimages of $V$ (\cref{lem:tree}), allows them only the mass of $V$ plus $\nu$ times the created mass. Here the partial branches of a branch $I$ of $P^{-p}$ are the branches $P^{p-j}\circ I$ of $P^{-j}$, $0\le j<p$, and the overlap $\nu$ is the largest number of images of $V$, under partial branches of the two, that have a common point.

The work is to keep $\nu$ bounded, the rescaled differential nonzero in the limit, and the rescaled first return nontrivial, as $p\to\infty$. There are two cases, according to the two smallest moduli $r\le r'$ of points of the cycle: $L=r'/r$ bounded and $L\to\infty$. If $L\to\infty$, the first return, rescaled at a point $b_j$ of the cycle at which the unit $r_j$ of \cref{prop:isolatedreturns} is smallest, tends to a polynomial of degree $d$ with a fixed point of multiplier $\xi$ at $0$; invariance under it is impossible, by degree if the limit differential is a polynomial, and otherwise because the pull-back has a pole at a second zero of the limit polynomial, where the differential has none. If $L$ stays bounded, an area argument for the hyperbolic metric of the plane punctured at the cycle keeps the points $c,\dots,P^{p-1}(c)$ of the critical orbit off the cycle on the cycle's own scales. The inverse branch, continued around the limiting critical values, then has nontrivial monodromy, which gives two such branches. Both cases occur in computed examples. Along the period-doubling cascade the cycles of period $2^n$ at multiplier $-1$ have $L=3+2\sqrt2\approx5.83$ for $n=1$ and $L\approx5.78$ for $n=9$, while $r=1.4\cdot10^{-4}$ at $n=9$. For the leftmost real component of period $p$, at multiplier $-1$, $r'$ tends to $\sqrt2$ and $r$ is about $\pi\cdot4^{-p}$, so that $L$ is about $0.45\cdot4^p$, with $L=4.7\cdot10^5$ at $p=10$.

For $d=2$ and multipliers tending to $1$ (\cref{app:chart}) the limit return in the case of bounded $L$ is the identity near a point of the cycle, and there is no monodromy to use. Then the return tends to the identity on the whole plane (\cref{st:F42}), and we pass to the first order. The displacement of the return, divided by $\mu-1$, tends to an entire function $v$, and the invariance of the differential gives $v^2Q_*=1$ for the limit $Q_*$ of the rescaled differentials. This leaves two pairs $(v,Q_*)$, each invariant under $x\mapsto x+1$, and the argument principle on a polygon through points of the cycle excludes both (\cref{st:A.2}).

\section{Cusps of a punctured plane}\label{sec:cusps}

We study a cycle through the hyperbolic metric of the plane punctured at its points. Each puncture has a cusp chart, and \cref{lem:cost} bounds what one more puncture changes in these charts. Hence, when $|\mu|$ and $L$ are bounded, small disks about the points of a cycle can be followed through a whole period (\cref{lem:transport}). The section ends with the case $|\mu|\le2$ and $L\to\infty$, in which the first return near the point $b_0$ of smallest modulus is asymptotic, in units of $b_0$, to $z\mapsto1+(\mu/d)(z^d-1)$ (\cref{prop:isolated}).

\subsection{Notation}\label{ss:notation}
Throughout, $d\ge2$ is a fixed integer and $P(z)=z^d+c$ with $c\in\C$, so that $P'(z)=dz^{d-1}$. We write $\D=D(0,1)$ and $\D^*=\D\setminus\{0\}$. A cycle $B=\{b_0,\dots,b_{p-1}\}$ of exact period $p$ is indexed modulo $p$ with $P(b_i)=b_{i+1}$; its multiplier is $\mu=\prod_iP'(b_i)$, and $F=P^p$. We label it so that $r=|b_0|$ is the smallest modulus on $B$. For $p\ge2$ let $r'$ be the second smallest modulus, counted with multiplicity, put $L=r'/r$ when $r>0$, and let $s_i=\dist(b_i,B\setminus\{b_i\})$, the \emph{spacing} of $b_i$ in $B$; two points of $B$ at distance $\min_is_i$ form a \emph{closest pair}. The critical orbit is $z_j=P^j(0)$; thus $z_1=c$. We often drop the index of a sequence, usually $n$, and \emph{eventually} means for all but finitely many of its members.

For a finite set $E\subset\C$ with at least two points, $X=\C\setminus E$ carries a unique complete conformal metric $\lambda_X|dz|$ of curvature $-1$, whose area is $2\pi(\#E-1)$ by the Gauss--Bonnet formula. For $e\in E$ put $s_e=\dist(e,E\setminus\{e\})$, the spacing of $e$ in $E$. One positive traversal of the circle $|z-e|=t<s_e$ has $\lambda_X$-length at most $2\pi/\log(s_e/t)$, by comparison with $D(e,s_e)\setminus\{e\}$. So the covering of $X$ corresponding to the cyclic subgroup generated by such a loop is a punctured disk, and we write it as $\pi_e\colon\D^*\to X$. The punctured disk $D(e,s_e)\setminus\{e\}$ lifts to $\D^*$ with winding number one around $0$, so the lift extends holomorphically to $e$ with value $0$ and nonzero derivative, and $\pi_e$ is its inverse near $0$. We extend $\pi_e$ by $\pi_e(0)=e$. We call $\pi_e$ the \emph{cusp chart} at $e$ and $R_e=|\pi_e'(0)|$ the \emph{cusp radius}. When the set matters we write $\pi_e^E$ and $R_e^E$. The chart is unique up to a rotation of $\D$, and it is a local isometry from the metric $|dt|/(|t|\log(1/|t|))$ of $\D^*$ to $\lambda_X|dz|$. If $E\subset E'$, the inclusion $\C\setminus E'\subset\C\setminus E$ lifts to a holomorphic map $\D\to\D$ fixing $0$, so $R_e^{E'}\le R_e^E$ by Schwarz's lemma. Throughout, every such $E$ has at least two points.

\subsection{Size of a cusp and the cost of a puncture}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:radius}
Let $C_0=R_0^{\{0,1\}}$ and $u=1/(12C_0)$. For every finite $E\subset\C$ with $\#E\ge2$ and every $e\in E$:
\begin{enumerate}
\item $s_e\le R_e\le C_0s_e$;
\item $\pi_e$ is univalent on $D(0,u)$ and maps it into $D(e,s_e/3)$; in particular the sets $\pi_e(D(0,u))$, $e\in E$, are pairwise disjoint;
\item $\lambda_{\C\setminus\{0,1\}}(z)\ge1/\bigl(|z|(C_H+|\log|z||)\bigr)$ for all $z\in\C\setminus\{0,1\}$, where $C_H=\Gamma(1/4)^4/(4\pi^2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By monotonicity, $R_e$ lies between the cusp radius of $D(e,s_e)\setminus\{e\}$, which is $s_e$, and that of $\C\setminus\{e,e'\}$ for a nearest point $e'$, which is $C_0s_e$ by an affine change of variable. (b) Let $\varphi\colon D(e,s_e)\to\D$ be the lift above, so that $\pi_e\circ\varphi$ is the identity and $|\varphi'(e)|=1/R_e$. By the Koebe quarter theorem $\varphi(D(e,s_e/3))$ contains $D(0,s_e/(12R_e))$, which contains $D(0,u)$ by (a), so on $D(0,u)$ the map $\pi_e$ is the inverse of $\varphi$. Part (c) is Hempel's bound \cite{Hem79}, in the form stated in \cite[\S2.2]{KRS}.
\end{proof}

Now add points. For a finite set $V\subset X$ write $E^V=E\cup V$. For $e\in E$ the inclusion $\C\setminus E^V\subset X$ lifts to a holomorphic map $\iota_e\colon\D\to\D$ with $\pi_e\circ\iota_e=\pi_e^{E^V}$ and $\iota_e(0)=0$; rotating $\pi_e^{E^V}$ we take $\iota_e'(0)>0$. Since $\iota_e$ does not vanish on $\D^*$ and $|\iota_e(t)|\le|t|$, we can write
\[
\iota_e(t)=t\exp(-g_e(t)),\qquad \operatorname{Re}g_e\ge0,\qquad g_e(0)=\log\bigl(R_e^E/R_e^{E^V}\bigr).
\]
We call $\kappa_e(V)=g_e(0)\ge0$ the \emph{cost} of $V$ at $e$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:cost}
In this notation, for $|t|<1$,
\begin{equation}\label{eq:caratheodory}
|g_e(t)-\kappa_e(V)|\le\frac{2\kappa_e(V)|t|}{1-|t|},\qquad|g_e'(t)|\le\frac{2\kappa_e(V)}{(1-|t|)^2}.
\end{equation}
There is an absolute constant $C_1$ such that if $V=\{v\}$ and $e'\in E$ is a point nearest to $v$, then
\begin{equation}\label{eq:onepoint}
\sum_{e\in E\setminus\{e'\}}\kappa_e(v)\le C_1,\qquad\kappa_{e'}(v)\le\log^+\frac{s_{e'}}{|v-e'|}+\log C_0.
\end{equation}
\end{lemma}

\begin{proof}
Write $\kappa=\kappa_e(V)$. If $\kappa=0$ then $\iota_e$ is the identity. Otherwise $g_e/\kappa$ has positive real part and value $1$ at $0$, so its Taylor coefficients have modulus at most $2$ (Carath\'eodory), and \eqref{eq:caratheodory} follows by summing the series.

The second bound in \eqref{eq:onepoint} follows from \cref{lem:radius}(a), since $R_{e'}^E\le C_0s_{e'}$, while the spacing of $e'$ in $E^v$ is $\min(s_{e'},|v-e'|)$.

For the first we compare areas. The area of $X\setminus\{v\}$ exceeds that of $X$ by exactly $2\pi$, and $\lambda_{X\setminus\{v\}}\ge\lambda_X$ pointwise by the Schwarz--Pick lemma. We show that the cusp at each $e\in E$ takes at least a constant times $\min(1,\kappa_e(v))$ of this excess. In the cusp of $X\setminus\{v\}$ at $e$, at the point $\pi_e^{E^v}(t)$ with $y=-\log|t|$, the two charts being local isometries give
\[
\frac{\lambda_X}{\lambda_{X\setminus\{v\}}}=\frac{|t|\,|\iota_e'(t)|\,y}{|\iota_e(t)|\log(1/|\iota_e(t)|)}=|1-tg_e'(t)|\,\frac{y}{y+\operatorname{Re}g_e(t)}.
\]
Fix an absolute $Y$ with $e^{-Y}<\min(u,1/8)$ and $64Ye^{-Y}\le1$. On the band $Y<y<2Y$, \eqref{eq:caratheodory} gives $|tg_e'(t)|\le3\kappa e^{-Y}$ and $\operatorname{Re}g_e(t)\ge\kappa/2$, so the ratio is at most $(y+\kappa/4)/(y+\kappa/2)$ and
\[
1-\frac{\lambda_X^2}{\lambda_{X\setminus\{v\}}^2}\ge1-\frac{\lambda_X}{\lambda_{X\setminus\{v\}}}\ge\frac{\kappa}{8Y+2\kappa}\ge\frac{\min(1,\kappa)}{8Y+2}.
\]
In the coordinates $t=e^{-y+i\theta}$ the area element of $\lambda_{X\setminus\{v\}}$ is $d\theta\,dy/y^2$, and the band has area $\pi/Y$. So the area gained there, the integral of $\lambda_{X\setminus\{v\}}^2-\lambda_X^2$, is at least $c_1\min(1,\kappa)$ with $c_1=\pi/(Y(8Y+2))$. The bands at different points of $E$ are disjoint by \cref{lem:radius}(b) for $E^v$, so $\sum_ec_1\min(1,\kappa_e(v))\le2\pi$. Finally, for $e\ne e'$ we have $|e-v|\ge s_e/2$, hence $\kappa_e(v)\le\log(2C_0)$ by \cref{lem:radius}(a), and \eqref{eq:onepoint} follows with $C_1=2\pi\max(1,\log(2C_0))/c_1$.
\end{proof}

\needspace{7\baselineskip}
\begin{lemma}\label{lem:normal}
For each $a\in(0,1)$ there are absolute constants $C(a)\ge1$ and $c(a)>0$ such that for every finite $E$, every $e\in E$ and every $|t|\le a$,
\[
|\pi_e(t)-e|\le C(a)s_e,\qquad |\pi_e(t)-e'|\ge c(a)|e-e'|\quad\text{for }e'\in E\setminus\{e\}.
\]
\end{lemma}

\begin{proof}
Normalize by the affine map $A$ with $A(e)=0$ and $A(e'')=1$ for a nearest point $e''$. The maps $A\circ\pi_e$ omit $A(E)\ni0,1$ on $\D^*$; on $D(0,u)$ they are univalent with image in $D(0,1/3)$ and derivative of modulus $R_e/s_e\in[1,C_0]$ at $0$. By Montel's theorem they form a normal family on $\D$ whose limits are holomorphic and nonconstant; by Hurwitz's theorem a limit vanishes only at $0$, and it omits on $\D^*$ every limit of points of $A(E)$. Each assertion now follows by contradiction along a sequence. For the second, suppose $|A(\pi_e(t))-A(e')|<|A(e')|/n$ along a sequence. If the points $A(e')$ stay bounded, then after extraction the limit map takes a limit of them, of modulus at least $1$, at a point of $\D^*$, against the omission. If they do not, the first bound already gives a contradiction.
\end{proof}

\subsection{Cusps at a cycle}

Along a cycle the cusp radius is multiplied by $|P'(b_i)|$ at each step, up to the costs of the points added to make $P$ a covering and of their preimages.

\needspace{8\baselineskip}
\begin{lemma}\label{lem:identities}
Let $B$ be a cycle with $r>0$.
\begin{enumerate}
\item Let $E\supset B$ be finite and let $V\subset\C\setminus E$ be finite, possibly empty, with $P(E)\cup\{c\}\subset E^V$. Put $\kappa_i=\kappa_{b_i}(V)$, relative to $E$, and $\kappa_i^*=\log(R_{b_i}^E/R_{b_i}^{P^{-1}(E^V)})$. Then $\kappa_i^*\ge0$,
\begin{equation}\label{eq:covering}
\begin{gathered}
|P'(b_i)|\,R_{b_i}^{P^{-1}(E^V)}=R_{b_{i+1}}^{E^V},\qquad \log\frac{|P'(b_i)|R_{b_i}^E}{R_{b_{i+1}}^E}=\kappa_i^*-\kappa_{i+1},\\
\sum_i\kappa_i^*=\log|\mu|+\sum_i\kappa_i.
\end{gathered}
\end{equation}
\item Let $p\ge2$ and take $E=B$, $V=\{c\}$. Then $c\notin B$, $\dist(c,B)=|c-b_1|=r^d$, $P^{-1}(B\cup\{c\})=\{0\}\cup\bigcup_{\omega^d=1}\omega B$, and there is an absolute constant $C_2$ with
\begin{equation}\label{eq:costbounds}
\sum_i\kappa_i\le d\log L+C_2,\qquad\kappa_0^*\ge\log L-C_2,\qquad\sum_{i\ne0}\kappa_i^*\le\log|\mu|+(d-1)\log L+2C_2.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $P^{-1}(E^V)\supset E$, monotonicity gives $\kappa_i^*\ge0$. Because $c\in E^V$, the map $P$ is an unbranched covering from $\C\setminus P^{-1}(E^V)$ to $\C\setminus E^V$, and it has local degree one at $b_i$. So it carries the peripheral subgroup at $b_i$ onto the one at $b_{i+1}$ and lifts to a covering of degree one between the cusp charts, a rotation $\zeta_i$:
\begin{equation}\label{eq:liftrotation}
P\circ\pi_{b_i}^{P^{-1}(E^V)}=\pi_{b_{i+1}}^{E^V}(\zeta_i\,\cdot\,),\qquad|\zeta_i|=1.
\end{equation}
Differentiating at $0$ gives the first identity. Dividing by $R_{b_{i+1}}^E$ and taking logarithms gives the second, and summing it around the cycle gives the third.

(b) The only preimage of $c$ is $0\notin B$, so $c\notin B$, and $|c-b_{i+1}|=|b_i|^d\ge r^d$ with equality at $i=0$. The sets $\omega B$, $\omega^d=1$, are pairwise disjoint, since $P$ is injective on $B$. By \eqref{eq:onepoint} with $v=c$ and $e'=b_1$, $\sum_i\kappa_i\le C_1+\log^+(s_1/r^d)+\log C_0$. Moreover, $s_1\le r^d+r'^d\le2L^dr^d$, using the image of a point of modulus $r'$. This proves the first bound. Next $R_{b_0}^B\ge s_0\ge r'-r$ and $R_{b_0}^{B^*}\le C_0r$ for $B^*=P^{-1}(B\cup\{c\})$, since $0$ is at distance $r$ from $b_0$. This gives $\kappa_0^*\ge\log((L-1)/C_0)\ge\log L-\log(2C_0)$ when $L\ge2$, and $\kappa_0^*\ge0\ge\log L-\log2$ otherwise. The last bound follows from the first two and \eqref{eq:covering}. All three hold with $C_2=C_1+\log(2C_0)$.
\end{proof}

When \cref{lem:identities}(a) is applied we say that $V$ is added to $E$. The numbers $\kappa_i$ and $\kappa_i^*$ are the costs of $V$ and of the full preimage at $b_i$. Bounds on their sums control $P^l$ for $1\le l\le p$.

\begin{remark}\label{rem:costs}
The term $d\log L$ in \eqref{eq:costbounds} is not a sum of small costs around a long cycle. It is the cost at $b_1$ alone, which is $d\log L+O(1)$, while the costs at all other points of the cycle add up to at most $C_1$. Indeed $r'^d-r^d\le s_1\le r'^d+r^d$, and the spacing of $b_1$ becomes $\min(s_1,r^d)$ when $c$ is added. So their ratio lies between $L^d/2$ and $2L^d$, and by \cref{lem:radius}(a) the same holds for the cusp radii, up to the factor $C_0$.
\end{remark}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:transport}
For every $S\ge0$ there are $\rho_0\in(0,1/3)$ and $C\ge1$ with the following property. Let $B$ be a cycle of exact period $p\ge2$ with $r>0$, and let $E,V$ be as in \cref{lem:identities}(a) with $\sum_i(\kappa_i+\kappa_i^*)\le S$. Then for every $i$ and $1\le l\le p$, the map $P^l$ is univalent on $D(b_i,\rho_0s_i^E)$, where $s_i^E=\dist(b_i,E\setminus\{b_i\})$, and
\[
C^{-1}\frac{|z-b_i|}{s_i^E}\le\frac{|P^l(z)-b_{i+l}|}{s_{i+l}^E}\le C\frac{|z-b_i|}{s_i^E}\qquad\bigl(z\in D(b_i,\rho_0s_i^E)\bigr);
\]
moreover $P^l(D(b_i,\rho_0s_i^E))\subset\pi_{b_{i+l}}^E(D(0,u))\subset D(b_{i+l},s_{i+l}^E/3)$. The same holds for the branch of $P^{-l}$ that sends $b_{i+l}$ to $b_i$, on $D(b_{i+l},\rho_0s_{i+l}^E)$.
\end{lemma}

\begin{proof}
In the cusp charts $P$ acts by maps $\Phi_i$ that change moduli by factors controlled by the costs. We compose these maps. Write $\pi_i=\pi_{b_i}^E$, and $\iota_i^*,g_i^*$ and $\iota_i,g_i$ for the lifts of the inclusions of $\C\setminus P^{-1}(E^V)$ and $\C\setminus E^V$ at $b_i$. By \eqref{eq:liftrotation}, $P\circ\pi_i=\pi_{i+1}\circ\Phi_i$ wherever $\Phi_i=\iota_{i+1}\circ\zeta_i\circ(\iota_i^*)^{-1}$ is defined. Let $t_0=\min(u,1/(10S+10))$. On $|t|\le t_0$, \eqref{eq:caratheodory} gives $|g-\kappa|\le4\kappa|t|\le2/5$ and $|tg'|\le4/5$ for each of these lifts. So each is univalent there with $|\iota(t)|=|t|e^{-\kappa}e^{\pm\kappa/2}$, and by Rouch\'e's theorem, with $|g-\kappa|\le2/5$, every $|x|<e^{-\kappa}t_0/2$ has exactly one preimage in $D(0,t_0)$. Hence $\Phi_i$ is univalent on $|x|<e^{-S}t_0/2$, and there
\[
|\Phi_i(x)|=|x|\exp\bigl(\operatorname{Re}g_i^*(t)-\operatorname{Re}g_{i+1}(\zeta_it)\bigr)\in|x|\,e^{\kappa_i^*-\kappa_{i+1}}\bigl[e^{-(\kappa_i^*+\kappa_{i+1})/2},e^{(\kappa_i^*+\kappa_{i+1})/2}\bigr].
\]
A sum of $\kappa_m^*-\kappa_{m+1}$ over at most $p$ consecutive steps has modulus at most $S$, so for $|x|<t_0e^{-3S}/2$ the composition $\Phi_{i+l-1}\circ\dots\circ\Phi_i$ is defined and univalent for $1\le l\le p$, with $e^{-2S}|x|$ and $e^{2S}|x|$ as lower and upper bounds for its modulus. It satisfies $P^l\circ\pi_i=\pi_{i+l}\circ \Phi_{i+l-1}\circ\dots\circ\Phi_i$. By \cref{lem:radius} and the Koebe distortion theorem, $|\pi_m(x)-b_m|$ lies between $4R_m|x|/9$ and $4R_m|x|$ for $|x|\le u/2$, and $R_m\asymp s_m^E$. Choosing $\rho_0$ small in terms of $t_0$ and $S$ proves the forward statement. The inverse branch is treated in the same way, with the maps $\Phi_i^{-1}=\iota_i^*\circ\zeta_i^{-1}\circ\iota_{i+1}^{-1}$, which obey the same bounds.
\end{proof}

When $E=B$ and $V=\{c\}$, \eqref{eq:costbounds} and \eqref{eq:covering} give $\sum_i(\kappa_i+\kappa_i^*)\le\log|\mu|+2d\log L+2C_2$, so \cref{lem:transport} applies with $s_i^E=s_i$ whenever $|\mu|$ and $L$ are bounded.

\subsection{The case \texorpdfstring{$L\to\infty$}{L → ∞}}

\begin{proposition}\label{prop:isolated}
Let $B_n$ be cycles of exact periods $p_n\ge2$ of $P_{c_n}$ with $r>0$, $|\mu|\le2$ and $L\to\infty$. For each $\varrho\ge1$, eventually:
\begin{enumerate}
\item $P^{p-1}$ is univalent on $D(b_1,\varrho r^d)$, with $(P^{p-1})'(b_1)=\mu/(db_0^{d-1})$;
\item for $0\le l\le p-2$ the image $P^l(D(b_1,\varrho r^d))$ lies in $D(b_{l+1},s_{l+1}/3)$ and is disjoint from $D(0,\varrho r)$.
\end{enumerate}
Moreover, locally uniformly in $z\in\C$,
\begin{equation}\label{eq:quadraticlimit}
\frac{P^p(b_0z)}{b_0}=1+\frac{\mu}{d}(z^d-1)+o(1).
\end{equation}
\end{proposition}

\begin{proof}
Here $\kappa_0^*$ is unbounded by \eqref{eq:costbounds}, so \cref{lem:transport} does not apply. Instead we use that the images of $D(b_1,\varrho r^d)$ have size $O(1/L)$ in the cusp charts.

\emph{The sizes in the cusp charts.} Use \cref{lem:identities}(b) and the notation of the proof of \cref{lem:transport} with $E=B$, $V=\{c\}$. Put $y_1=r^d/R_{b_1}$ and $y_{i+1}=e^{\kappa_i^*-\kappa_{i+1}}y_i$ for $1\le i<p$, so that $y_i=r^d|(P^{i-1})'(b_1)|/R_{b_i}$ and $y_p=|\mu|r/(dR_{b_0})$ by \eqref{eq:covering}. Since $s_1\ge r'^d-r^d$, we have $y_1\le2/L^d$ for $L\ge2$, and \eqref{eq:costbounds} gives, for $1\le i<p$,
\[
e^{\kappa_i^*}y_i\le y_1\exp\Bigl(\sum_{m\ne0}\kappa_m^*\Bigr)\le\frac{4e^{2C_2}}{L}.
\]
The cost of the current step is included here, because a bound on the product around the whole cycle alone would not suffice.

\emph{Univalence.} Fix $\varrho$. A point of $D(b_1,\varrho r^d)$ has cusp coordinate $x_1$ at $b_1$ with $|x_1|\le2\varrho y_1$ for large $L$, by the Koebe growth theorem for the inverse of $\pi_{b_1}$ on $D(b_1,s_1)$. Suppose $1\le i<p$ and $|x_i|\le4\varrho y_i$. On the circle $|t|=8\varrho e^{\kappa_i^*}y_i$ we have $|g_i^*(t)-\kappa_i^*|\le4\kappa_i^*|t|=O_{d,\varrho}((1+\log L)/L)$, so by Rouch\'e's theorem $x_i=\iota_i^*(t)$ has exactly one solution inside, and the step gives
\[
\frac{|x_{i+1}|}{y_{i+1}}\le\frac{|x_i|}{y_i}\exp\Bigl(C_\varrho\frac{\kappa_i^*+\kappa_{i+1}}{L}\Bigr).
\]
The exponents sum to $O_{d,\varrho}((1+\log L)/L)$ by \eqref{eq:costbounds}, so inductively $|x_i|\le4\varrho y_i$ for all $1\le i\le p$, and every coordinate involved lies in $D(0,u)$. On $|x_i|\le4\varrho y_i$ the inverse of $\iota_i^*$ supplied by Rouch\'e's theorem is univalent with values in $D(0,u)$. On that disk $\iota_{i+1}$ is injective, since $\pi_{i+1}\circ\iota_{i+1}$ is univalent by \cref{lem:radius}(b). Thus each $\Phi_i$ is univalent on the inputs used, so $P^{p-1}$ is univalent on $D(b_1,\varrho r^d)$, and its derivative at $b_1$ is $\prod_{i=1}^{p-1}P'(b_i)=\mu/(db_0^{d-1})$. For $l\le p-2$ the image $P^l(D(b_1,\varrho r^d))$ lies in $\pi_{b_{l+1}}(D(0,u))\subset D(b_{l+1},s_{l+1}/3)$. Since $s_{l+1}\le|b_{l+1}|+r$ and $|b_{l+1}|\ge r'$, this disk misses $D(0,(2L-1)r/3)$, which contains $D(0,\varrho r)$ for large $L$.

\emph{The return.} We have $P(b_0z)=b_1+b_0^d(z^d-1)$, and the Koebe distortion theorem on $D(b_1,\varrho r^d)$ with $\varrho\to\infty$ gives $P^{p-1}(b_1+r^dw)=b_0+(\mu r^d/(db_0^{d-1}))(w+o(1))$ locally uniformly in $w$. Substituting $w=(b_0/r)^d(z^d-1)$ and dividing by $b_0$ gives \eqref{eq:quadraticlimit}.
\end{proof}

\section{Adding a point unseen from the cusps}\label{sec:unseen}

Adding a point costs little in total at the cusps from which the point cannot be seen (\cref{prop:invisible}). When these costs vanish, the iterates of $P$ along a nearly neutral cycle are close to rotations in the cusp charts (\cref{prop:rotation}). It follows that the critical value is seen from such a cycle if its multiplier is away from~$1$ (\cref{prop:visible}). This is the case $T=\emptyset$ of \cref{prop:obstruction}, here without a bound on $L$, and its proof is the model for the proof of that proposition.

Let $E_n\subset\C$ be finite sets, $S_n\subset E_n$ and $v_n\notin E_n$. We call $v_n$ \emph{unseen} from $S_n$ if for every $a<1$, eventually $v_n\notin\pi_e^{E_n}(D(0,a))$ for all $e\in S_n$, and \emph{seen} from $S_n$ if $v_n=\pi_e^{E_n}(t)$ for some $e\in S_n$ and $|t|\le1-\theta$, with $\theta>0$ fixed.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:concentration}
There is an absolute constant $C_3$ such that for every finite $E$ with $\#E\ge2$, every $v\in X=\C\setminus E$ and every $\ell_0\ge1$,
\begin{equation}\label{eq:concentration}
\int_{\{z\in X:\ d_X(z,v)\ge\ell_0\}}\log\frac{\lambda_{X\setminus\{v\}}}{\lambda_X}\,\lambda_X^2\,dA\le C_3e^{-\ell_0},
\end{equation}
where $d_X$ is the distance of $\lambda_X|dz|$.
\end{lemma}

\begin{proof}
In the universal covering $\D$ of $X$ the point $v$ becomes a closed discrete set $W$, and we bound the logarithm by a sum over $W$ of one-point contributions.

\emph{One point in the disk.} Remove one point $w$ from $\D$. With $l$ the hyperbolic distance to $w$, the formulas $\lambda_\D=2/(1-|z|^2)$ and $\lambda_{\D^*}=1/(|z|\log(1/|z|))$, taken at $w=0$, give
\[
\log\frac{\lambda_{\D\setminus\{w\}}}{\lambda_\D}=k(l),\qquad k(l)=\log\frac{\sinh y}{y},\quad y=-\log\tanh(l/2).
\]
Thus $k\ge0$ and $k(l)\le Ce^{-2l}$ for $l\ge1$.

\emph{Discrete sets in the disk.} First let $W\subset\D$ be finite, and let $\omega=\log(\lambda_{\D\setminus W}/\lambda_\D)$ and $\omega_w=k(d_\D(\cdot,w))$. Each satisfies $\Delta\omega=\lambda_\D^2(e^{2\omega}-1)$ off its punctures, and since $x\mapsto e^{2x}-1$ is superadditive on $[0,\infty)$, the sum $\sigma=\sum_{w\in W}\omega_w$ satisfies $\Delta\sigma\le\lambda_\D^2(e^{2\sigma}-1)$. Hence $\omega-\sigma$ has no positive interior maximum. It tends to at most $0$ at each $w\in W$, where $\omega-\omega_w\to0$, and at $\partial\D$, where $\omega\to0$ by comparison with an annulus $\{a<|z|<1\}$ containing no point of $W$. So $\omega\le\sigma$. This extends to closed discrete $W$ by exhausting $W$ with finite subsets $W_m$, whose complements have densities $\lambda_m$ increasing to $\lambda_{\D\setminus W}$. Indeed, at $z\in\D\setminus W$ the universal coverings $\D\to\D\setminus W_m$ sending $0$ to $z$, with positive derivatives $2/\lambda_m(z)$ at $0$, have derivatives decreasing to a limit at least $2/\lambda_{\D\setminus W}(z)>0$; a subsequential limit of these coverings maps $\D$ into $\D\setminus W$ by Hurwitz's theorem, so the Schwarz--Pick lemma gives the reverse inequality.

\emph{The punctured plane.} Let $\D\to X$ be a universal covering and $W$ the full preimage of $v$. Then $\D\setminus W\to X\setminus\{v\}$ is a covering, so the two densities lift to $\lambda_{\D\setminus W}$ and $\lambda_\D$. Integrate $\omega\le\sigma$ over a fundamental domain, on the set where every point of $W$ is at distance at least $\ell_0$, and unfold the sum over $W$ by the deck group. The integral is at most $\int_{\ell_0}^\infty2\pi\sinh(l)\,k(l)\,dl\le C_3e^{-\ell_0}$.
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:invisible}
If $v_n$ is unseen from $S_n\subset E_n$, then $\sum_{e\in S_n}\kappa_e(v_n)\to0$, the costs being relative to $E_n$.
\end{proposition}

\begin{proof}
We first show that the largest cost tends to $0$. Let $a<1$. Eventually $\pi_e$ maps $D(0,a)\setminus\{0\}$ into $X\setminus\{v\}$ for all $e\in S$, so it lifts to the cusp chart of $X\setminus\{v\}$ at $e$, and Schwarz's lemma gives $R_e^{E\cup\{v\}}\ge aR_e^E$, that is, $\kappa_e(v)\le\log(1/a)$. Hence $\max_{e\in S}\kappa_e(v)\to0$.

Take $Y$ as in the proof of \cref{lem:cost}. On the band $Y<y<2Y$ of the cusp of $X\setminus\{v\}$ at $e$, the ratio $\lambda_X/\lambda_{X\setminus\{v\}}$ computed there is at most $(y+\kappa_e/4)/(y+\kappa_e/2)\le1-c_2\kappa_e$, and at least $1/2$ once $\kappa_e$ is small. So the integral of $\log(\lambda_{X\setminus\{v\}}/\lambda_X)\lambda_X^2$ over the band is at least $c_3\kappa_e(v)$, with $c_2,c_3>0$ absolute. The bands are disjoint. They also leave every neighborhood of $v$ that is bounded for the distance $d_X$. Indeed, under $\iota_e$ a band point goes to a point of modulus at most $e^{-Y}$ in the cusp chart of $X$ at $e$, and a path of $\lambda_X$-length at most $\ell_0$ from it to $v$ would lift to that chart and end at a preimage of $v$ of modulus at most some $a(\ell_0)<1$, which is excluded eventually. By \eqref{eq:concentration}, $c_3\sum_{e\in S}\kappa_e(v)\le C_3e^{-\ell_0}$ eventually, for every $\ell_0$.
\end{proof}

Where we derive that a point is unseen, rather than assume it, the reason is the next lemma: an added point is much closer to it than the cycle is (\cref{cor:companions,lem:terminals}).

\needspace{4\baselineskip}
\begin{lemma}\label{lem:hiding}
Let $S_n\subset E_n$ be finite and $v_n\notin E_n$ with $\dist(v_n,E_n\setminus S_n)/\dist(v_n,S_n)\to0$. Then $v_n$ is unseen from $S_n$.
\end{lemma}

\begin{proof}
If $v=\pi_e(t)$ with $e\in S$ and $|t|\le a$, then \cref{lem:normal} gives $\dist(v,S)\le|v-e|\le C(a)s_e$ and $\dist(v,E\setminus S)\ge\dist(v,E\setminus\{e\})\ge c(a)s_e$.
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:rotation}
Let $B_n$ be cycles of exact periods $p_n\ge2$ of $P_{c_n}$ with $r>0$ and $\mu\to\xi$, $|\xi|=1$. Let $E_n\supset B_n$ and $V_n$ be as in \cref{lem:identities}(a), and suppose that $\sum_i\kappa_i\to0$. Then $\sum_i\kappa_i^*\to0$, and for every $h<1$, eventually for all $i$ and $1\le l\le p$ there are univalent maps $\Phi_{i,l}\colon D(0,h)\to\D$ and numbers $|\zeta_{i,l}|=1$ with
\begin{equation}\label{eq:rotation}
P^l\circ\pi_{b_i}^E=\pi_{b_{i+l}}^E\circ\Phi_{i,l}\ \text{ on }D(0,h),\qquad\sup_{|t|<h}\bigl(|\Phi_{i,l}(t)-\zeta_{i,l}t|+|\Phi_{i,l}'(t)-\zeta_{i,l}|\bigr)\to0
\end{equation}
uniformly in $i$ and $l$, and $\zeta_{i,p}=\mu/|\mu|$.
\end{proposition}

\begin{proof}
By \eqref{eq:covering}, $\sum_i\kappa_i^*=\log|\mu|+\sum_i\kappa_i\to0$. Fix $h<h_1<h_2<1$ and use the steps $\Phi_i=\iota_{i+1}\circ\zeta_i\circ(\iota_i^*)^{-1}$ of the proof of \cref{lem:transport}, which are close to rotations when the costs are small. On $|t|\le h_2$, \eqref{eq:caratheodory} bounds $|g-\kappa|$ and $|g'|$ by $C(h_2)\kappa$ for each lift. Once all costs are small, Rouch\'e's theorem on $|t|=h_2$ shows that $\iota_i^*$ has a univalent inverse on $|x|\le h_1$ with values in $D(0,h_2)$, and there $\Phi_i(x)=\zeta_ix\exp(\mathcal E_i(x))$ with $\mathcal E_i(x)=g_i^*(t)-g_{i+1}(\zeta_it)$ and $|\mathcal E_i|\le C(h_2)(\kappa_i^*+\kappa_{i+1})$. Starting from $|x|\le h$, after at most $p$ steps the modulus has grown by at most $\exp(C(h_2)\sum_m(\kappa_m^*+\kappa_m))$, so the inputs stay in $|x|\le h_1$ eventually. Put $\Phi_{i,l}=\Phi_{i+l-1}\circ\dots\circ\Phi_i$ and $\zeta_{i,l}=\zeta_{i+l-1}\cdots\zeta_i$; then $\Phi_{i,l}(x)=\zeta_{i,l}x\exp(\sum_m\mathcal E_m)$ with an exponent tending to $0$ uniformly, which gives \eqref{eq:rotation} after Cauchy's estimate on a slightly larger disk. The identity holds because $P\circ\pi_{b_m}^E=\pi_{b_{m+1}}^E\circ\Phi_m$ by \eqref{eq:liftrotation}. Finally $\Phi_{i,p}'(0)=\mu$, by differentiating $P^p\circ\pi_{b_i}^E=\pi_{b_i}^E\circ\Phi_{i,p}$ at $0$, while $\mathcal E_m(0)=\kappa_m^*-\kappa_{m+1}$ is real with sum $\log|\mu|$; so $\zeta_{i,p}=\mu/|\mu|$.
\end{proof}

\needspace{6\baselineskip}
\begin{proposition}\label{prop:visible}
For every $\delta>0$ there are $\eps,\theta\in(0,1/2)$ such that for every cycle $B$ of exact period $p\ge2$ with $||\mu|-1|<\eps$ and $|\mu-1|\ge\delta$, there are $j$ and $t$ with $|t|\le1-\theta$ and $\pi_{b_j}^B(t)=c$.
\end{proposition}

\begin{proof}
If not, $c$ is not seen from $B$ along a sequence with $|\mu|\to1$ and $|\mu-1|\ge\delta$, so along a subsequence it is unseen from $B$ and $\mu\to\xi$ with $|\xi-1|\ge\delta$. Along it the return, with two points of the cycle placed at $0$ and $1$, converges to $z\mapsto\xi z$, which does not fix~$1$. Note that $r>0$ since $\mu\ne0$. By \cref{prop:invisible}, with $E=S=B$ and $v=c$, the costs $\kappa_i$ of \cref{lem:identities}(b) have sum tending to $0$, so \cref{prop:rotation} applies with $E=B$ and $V=\{c\}$.

\emph{Rescaling.} Let $A$ be the affine map sending a closest pair $b_k,b_{k'}$ of $B$ to $0$ and $1$, and write $\tilde F=A\circ F\circ A^{-1}$ and $\tilde\pi_m=A\circ\pi_{b_m}^B$. After extraction, $A(B)\cup\{\infty\}$ converges in the Hausdorff metric of the sphere to $E_\infty\cup\{\infty\}$, where $E_\infty\subset\C$ contains $0$ and $1$ and its points are at mutual distance at least $1$. Since $b_k,b_{k'}$ is a closest pair, both points have spacing $|b_k-b_{k'}|$ in $B$, so for each $h<1$, \cref{lem:normal} with $a=h$ gives $|\tilde\pi_k|\le C(h)$ and $|\tilde\pi_{k'}-1|\le C(h)$ on $D(0,h)$.

\emph{The return is locally bounded on $\C$.} Near $0$ write $\tilde F=\tilde\pi_k\circ\Phi_{k,p}\circ\tilde\pi_k^{-1}$, with the local inverse on a fixed disk. The same works near $1$. For $z_0\in\C\setminus E_\infty$ take a path from a point near $0$ to $z_0$ and a closed disk $\Delta_0$ about $z_0$, both in $\C\setminus E_\infty$. Eventually they lie in $A(X)$, where they have bounded $\lambda$-length and radius, since $\lambda_{A(X)}(z)\le2/\dist(z,A(B))$. Lifting to the cusp chart at $b_k$ keeps the arguments in $D(0,h)$ for some $h<1$ independent of $n$, so $\tilde F=\tilde\pi_k\circ\Phi_{k,p}\circ(\text{lift})$ is bounded on $\Delta_0$. At the points of $E_\infty$ use the maximum principle on small circles.

\emph{The limit.} Let $G$ be an entire limit of $\tilde F$. Every point of $E_\infty$ is a limit of fixed points of $\tilde F$, so $G(e)=e$ for $e\in E_\infty$, and $G'(0)=G'(1)=\xi$ since $F'=\mu$ on $B$. On a compact subset of $\C\setminus E_\infty$ the same lifts show that $\tilde F$ takes values in $\tilde\pi_k(\D^*)\subset A(X)$, because $\Phi_{k,p}$ vanishes only at $0$. So $\tilde F$ omits $A(B)\ni0,1$ there, and by Hurwitz's theorem $G$ omits $0$ and $1$ on $\C\setminus E_\infty$. Hence $0$ and $1$ each have exactly one preimage under $G$, a simple one. By the great Picard theorem $G$ is a polynomial, so $G(z)=\xi z$, and $G(1)=1$ gives $\xi=1$, a contradiction.
\end{proof}

\section{The critical orbit near a nearly neutral cycle}\label{sec:critical}

Let $P$ have a nearly neutral cycle with multiplier away from~$1$ whose two smallest moduli are comparable. We control the critical orbit of $P$ near this cycle up to time $p$. Everything comes from \cref{prop:obstruction}. Add to the cycle a set $T$ of at most $p$ points that keeps its distance from at least one point of the cycle, and suppose that the resulting set contains its own image and $c$, up to one further point $v$, as the beginning $z_0,\dots,z_{j-1}$ of the critical orbit does with $v=z_j$. Then $v$ is a new point and is seen from the cycle. The proof is an area argument on the punctured plane.

Fix $\delta>0$ and $K\ge1$. For $\eps\in(0,1/2]$ we say that a cycle $B$ satisfies $(\mathrm H_\eps)$ if it has exact period $p\ge2$ and
\[
\bigl||\mu|-1\bigr|<\eps,\qquad|\mu-1|\ge\delta,\qquad L\le K.
\]
In this section all constants depend only on $d$, $\delta$ and $K$, apart from the dependence on $h$ in \cref{prop:obstruction}, and $\eps$ is decreased finitely many times. Under $(\mathrm H_\eps)$ we have $r>0$, and for every $i$, comparing $b_i$ with one of the two points of smallest modulus,
\begin{equation}\label{eq:spacingmodulus}
s_i\le(1+K)|b_i|.
\end{equation}
By \eqref{eq:covering} and \eqref{eq:costbounds}, \cref{lem:transport} applies with $E=B$, $V=\{c\}$ and $S=\log2+2d\log K+2C_2$; we refer to this as \emph{transport along $B$}.

\needspace{6\baselineskip}
\subsection{The extra point is new and seen}

\begin{proposition}\label{prop:obstruction}
For every $h>0$ there are $\eps,\theta>0$, depending only on $d$, $\delta$, $K$ and $h$, with the following property. Let $B$ satisfy $(\mathrm H_\eps)$, let $T\subset\C\setminus B$ be a set of at most $p$ points with $\dist(b_i,T)\ge hs_i$ for at least one $i$, and let $v\in\C$ satisfy
\[
P(B\cup T)\cup\{c\}\subset B\cup T\cup\{v\}.
\]
Then $v\notin B\cup T$, and $v=\pi_{b_j}^{B\cup T}(t)$ for some $j$ and some $t$ with $|t|\le1-\theta$.
\end{proposition}

\begin{proof}
Suppose not. Then there is a sequence along which $\eps\to0$, $\mu\to\xi$ with $|\xi|=1$ and $|\xi-1|\ge\delta$, and either $v\in B\cup T$ for all $n$, or $v\notin B\cup T$ is unseen from $B$ in $E=B\cup T$. Put $X=\C\setminus E$, and $V=\emptyset$ or $V=\{v\}$ accordingly; \cref{lem:identities}(a) applies. The contradiction will be with the hyperbolic area of $X$, which is $2\pi(\#E-1)\le2\pi(2p-1)$. Compact sets in a limit domain $\Omega$ will have $p$ disjoint images of almost the same area, so that their area is at most $4\pi$ in the limit (Steps 1 to 4), while the area of $\Omega$ is infinite (Step 5).

\emph{Step 1: the costs vanish.} In the first case $\kappa_i=0$; in the second $\sum_i\kappa_i\to0$ by \cref{prop:invisible}. So \cref{prop:rotation} applies: $\sum_i\kappa_i^*\to0$, and \eqref{eq:rotation} holds for the cusp charts $\pi_i=\pi_{b_i}^E$.

\emph{Step 2: separation at every point of $B$.} Let $R_i=R_{b_i}^B$ and $R_i'=R_{b_i}^E$. By the second identity in \eqref{eq:covering}, applied once with $E=B$, $V=\{c\}$ and once with $E,V$ as here, the difference $\log(R'_{m+1}/R_{m+1})-\log(R'_m/R_m)$ is a difference of costs. Summing over consecutive $m$ and using \eqref{eq:costbounds}, we see that $\log(R_i'/R_i)-\log(R_l'/R_l)$ is bounded for all $i,l$. By \cref{lem:radius}(a), $R_i\asymp s_i$ and $R_i'\asymp\min(s_i,\dist(b_i,T))$. At the index in the hypothesis the ratio $R_i'/R_i$ is at least $\min(1,h)/C_0$, so there is $h'>0$, depending on $d$, $h$ and $K$, with
\begin{equation}\label{eq:separatedT}
\dist(b_i,T)\ge h's_i\qquad\text{for all }i.
\end{equation}

\emph{Step 3: the limit of the return.} Let $A$ be the affine map sending a closest pair $b_k,b_{k'}$ of $B$ to $0$ and $1$, and $\tilde F=A\circ F\circ A^{-1}$. After extraction $A(E)\cup\{\infty\}$ converges in the Hausdorff metric of the sphere to a closed set $E_\infty$; by \eqref{eq:separatedT} and $s_i\ge|b_k-b_{k'}|$, the points $0$ and $1$ are isolated in $E_\infty$. Let $\Omega$ be the component of $\C\setminus E_\infty$ containing a punctured neighborhood of $0$. The spacing of $b_k$ in $E$ is comparable to $1$ in these units, and as in the proof of \cref{prop:visible}, after extraction $\tilde F$ converges locally uniformly on $\Omega\cup\{0\}$ to a holomorphic map $G$ with $G(0)=0$ and $G'(0)=\xi$. Near $0$, $G$ is conjugate to $t\mapsto\xi t$ by the limit of the normalized cusp charts at $b_k$. On compact subsets of $\Omega$, $\tilde F$ eventually omits $A(E)$, so $G$ omits $E_\infty$ on $\Omega$ by Hurwitz's theorem. Since $G$ maps a punctured neighborhood of $0$ into $\Omega$, it follows that $G(\Omega)\subset\Omega$.

Let $\hat\Omega$ be the union of the compact subsets of $\Omega$ with their holes filled in, that is, with the bounded components of their complements added. It is open and simply connected and contains $0$. Exhaust $\Omega$ by relatively compact domains with smooth boundary and fill their holes; the filled domains exhaust $\hat\Omega$ and have their boundaries in $\Omega$, so by the maximum principle $\tilde F\to G$ locally uniformly on $\hat\Omega$. The image under $G$ of the outer boundary of each lies in $\Omega$, so its winding number about any point outside $\hat\Omega$ is $0$, and by the argument principle $G(\hat\Omega)\subset\hat\Omega$.

We claim that $G$ is injective on $\hat\Omega$ with $0$ as its only fixed point. If $\hat\Omega\ne\C$, a Riemann map fixing $0$ conjugates $G$ to a self-map of $\D$ fixing $0$ with derivative $\xi$, a rotation by Schwarz's lemma. If $\hat\Omega=\C$, take integers $l_m\to\infty$ with $\xi^{l_m}\to1$. Then $G^{l_m}\to\mathrm{id}$ near $0$ by the conjugacy. The iterates of $G$ map $\Omega$ into $\Omega\subset\C\setminus\{0,1\}$ and form a normal family there, so $G^{l_m}\to\mathrm{id}$ on $\Omega$, and on $\C$ by the maximum principle. Hence $G$ is injective and entire, so $G(z)=\xi z$. In either case $1\notin\hat\Omega$, since $\tilde F(1)=1$ would give $G(1)=1$.

\emph{Step 4: area.} Let $\mathcal K\subset\Omega$ be compact. We show that eventually the sets $P^m(A^{-1}\mathcal K)$, $0\le m<p$, are pairwise disjoint, each $P^m$ is injective on $A^{-1}\mathcal K$, and its derivative measured in $\lambda_X$ is $1+o(1)$ there, uniformly in $m$. Then, since $X$ has area $2\pi(\#E-1)\le2\pi(2p-1)$,
\begin{equation}\label{eq:areabound}
\limsup\int_{\mathcal K}\lambda_{A(X)}^2\,dA\le4\pi.
\end{equation}
Points of $A^{-1}\mathcal K$ are $\pi_k(t)$ with $t$ in a fixed compact subset of $D(0,h_0)\setminus\{0\}$ for some $h_0<1$, by lifting paths of bounded length as in the proof of \cref{prop:visible}. The derivative statement follows from \eqref{eq:rotation}, since cusp charts are local isometries from the metric of $\D^*$. Injectivity of $P^m$ follows from that of $\tilde F$ on a neighborhood of $\mathcal K$, which holds eventually because $G$ is injective there. For the disjointness, suppose that $P^m(x)=P^l(y)$ with $x,y\in A^{-1}\mathcal K$ and $0\le m<l<p$. Then $F(x)=P^{l-m}(F(y))$, where $\tilde F(Ax)$ and $\tilde F(Ay)$ lie in a fixed compact subset $\mathcal K'$ of $\Omega$. Writing $F(y)=\pi_k(t)$, \eqref{eq:rotation} gives $F(x)=\pi_{b}(\Phi_{k,l-m}(t))$ with $b=b_{k+l-m}\ne b_k$ and $\Phi_{k,l-m}(t)$ in a fixed compact subset of $\D^*$. The spacing of $A(b)$ in $A(E)$ lies between $\min(1,h')$ and $|A(b)|$, and \cref{lem:normal} gives $|\tilde F(Ax)|\ge c|A(b)|$. So $A(b)$ and this spacing stay bounded. After extraction $A(b)\to b_*$ with $|b_*|\ge1$, an isolated point of $E_\infty$, and the normalized cusp charts at $b$ converge to a nonconstant map $\pi_*$ with $\pi_*(0)=b_*$ that omits $E_\infty$ on $\D^*$ and takes a value in $\mathcal K'$. Hence $\pi_*(\D^*)\subset\Omega$, a punctured neighborhood of $b_*$ lies in $\Omega$, and $b_*\in\hat\Omega$. But $\tilde F(A(b))=A(b)$ gives $G(b_*)=b_*\ne0$, a contradiction.

\emph{Step 5: infinite area near the boundary of $\Omega$.} Since $1$ is isolated in $E_\infty$ and $1\notin\hat\Omega$, some disk $D(1,\Theta_1)$ is disjoint from $\Omega$. Fix $a\in\Omega$ and $\Theta_0\in(0,\Theta_1)$ with $D(a,\Theta_0)\subset\Omega$. For each $w$ in a segment $J$ of length $\Theta_0$ through $0$ perpendicular to $1-a$, let $e_w$ be the first point of the segment from $a+w$ to $1+w$ that is not in $\Omega$ (\cref{fig:area}). Then $e_w\in E_\infty$, and $|e_w|\le|a|+2$. For $z$ on that segment before $e_w$ with $s=|z-e_w|\le1/4$, approximate $e_w$ by points $e_n\in A(E)$ and keep one point $q\in\{0,1\}$ with $|q-e_w|\ge1/2$. Since $A(X)\subset\C\setminus\{e_n,q\}$, the Schwarz--Pick lemma and \cref{lem:radius}(c) give
\[
\liminf_{n\to\infty}\lambda_{A(X)}(z)\ge\frac{1}{s\bigl(C_H+\log(|a|+4)+\log(1/s)\bigr)}.
\]
By Fatou's lemma and \eqref{eq:areabound} on an exhaustion of $\Omega$, the square of the left side has integral at most $4\pi$ over $\Omega$. But the square of the right side has infinite integral along each segment, so by Fubini's theorem over $w\in J$ the integral over $\Omega$ is infinite. This contradiction proves the proposition.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.25,>=stealth]
\fill[gray!12] plot[smooth cycle,tension=0.8] coordinates {(-1.9,0.1) (-1.5,1.25) (-0.3,1.5) (0.55,0.95) (0.6,0.2) (0.45,-0.8) (-0.5,-1.35) (-1.6,-0.95)};
\draw[thick] plot[smooth cycle,tension=0.8] coordinates {(-1.9,0.1) (-1.5,1.25) (-0.3,1.5) (0.55,0.95) (0.6,0.2) (0.45,-0.8) (-0.5,-1.35) (-1.6,-0.95)};
\foreach \p in {(-1.1,0.7),(-0.6,-0.6),(-1.4,-0.3),(-0.2,0.9)} \fill \p circle (0.9pt);
\fill (0,0) circle (1.3pt) node[below left] {$0$};
\fill (2.6,0) circle (1.3pt) node[right] {$1$};
\draw[dashed] (2.6,0) circle (0.45);
\fill (-1.2,0.15) circle (1.1pt) node[left] {$a$};
\foreach \y in {-0.2,-0.1,0,0.1,0.2} {\draw[->,gray] (-1.2,0.15+\y) -- (2.15,0.15+\y);}
\foreach \y/\x in {-0.2/0.6,-0.1/0.61,0/0.61,0.1/0.6,0.2/0.59} {\fill[black] (\x,0.15+\y) circle (0.7pt);}
\node at (-0.8,-1.0) {$\Omega$};
\draw[gray] (0.64,0.37) -- (1.05,0.7) node[above right,black] {$e_w$};
\end{tikzpicture}
\caption{Step 5 of the proof of \cref{prop:obstruction}, schematic. The component $\Omega$ (shaded) of the limit complement contains a punctured neighborhood of $0$; the point $1$ lies outside $\Omega$ with its holes filled in. The dashed circle bounds $D(1,\Theta_1)$, and the arrows run from the points $a+w$, $w\in J$, toward $1+w$, and the dots mark the first exit points $e_w$. Along each segment the density of the hyperbolic metric near the first exit point $e_w$ is not square integrable, against the area bound \eqref{eq:areabound}.}
\label{fig:area}
\end{figure}

\subsection{Consequences}

No other cycle of period at most $p$ comes within $\alpha r$ of $0$, for a constant $\alpha>0$.

\begin{corollary}\label{cor:companions}
There are $\eps,\alpha>0$ such that if $B$ satisfies $(\mathrm H_\eps)$, then every cycle $W\ne B$ of period at most $p$ satisfies $\min_{w\in W}|w|\ge\alpha r$.
\end{corollary}

\begin{proof}
Suppose not, along a sequence with $\eps\to0$ and $|w_m|=o(r)$ for the point $w_m$ of $W$ of smallest modulus. First, $\dist(b_i,W)\ge hs_i$ for all $i$ and some $h>0$. Otherwise, after extraction, some $w\in W$ has $|w-b_i|=o(s_i)$. By transport along $B$, every point of $W$, being $P^l(w)$ for some $l<p$, is at distance $o(s_{i+l})$ from $b_{i+l}$. For $w_m$ this contradicts $|w_m|=o(r)$, since $|b_l|\ge s_l/(1+K)$ by \eqref{eq:spacingmodulus}. Now \cref{prop:obstruction} with $T=W$ and $v=c$ says that $c\notin W$ and that $c$ is seen from $B$ in $E=B\cup W$ with $|t|\le1-\theta$. But $P(w_m)\in W$ and $|P(w_m)-c|=|w_m|^d=o(r^d)$, while $\dist(c,B)=r^d$, so $c$ is unseen from $B$ by \cref{lem:hiding}.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:terminals}
There are $\eps,\alpha>0$ such that if $B$ satisfies $(\mathrm H_\eps)$, then:
\begin{enumerate}
\item if $|x|<\alpha r$, then $P^l(x)\notin B$ for $0\le l\le p$;
\item $z_0,\dots,z_p$ are pairwise distinct.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose $|x|=o(r)$ along a sequence and $j\le p$ is the first time with $P^j(x)\in B$. Then $j\ge1$, and $j\ne1$ because $|P(x)-c|=|x|^d<r^d=\dist(c,B)$. Let $T=\{x,\dots,P^{j-1}(x)\}$. If some $P^l(x)\in T$ had $|P^l(x)-b_i|=o(s_i)$, then by transport along $B$, $P^j(x)$ would be a point of $B$ other than $b_{i+j-l}$ at distance $o(s_{i+j-l})$ from it, which is impossible. So the separation hypothesis of \cref{prop:obstruction} holds with some fixed $h$. Take $v=c$. Either $c\in T$, or $c$ is unseen from $B$ by \cref{lem:hiding}, since $P(x)\in T$ and $|P(x)-c|=o(r^d)$. Both contradict \cref{prop:obstruction}.

(b) Fix $1\le j\le p$, let $T=\{z_0,\dots,z_{j-1}\}$, disjoint from $B$ by (a) with $x=0$, and $v=z_j$. Then $P(B\cup T)\cup\{c\}\subset B\cup T\cup\{v\}$. By \eqref{eq:spacingmodulus}, $0\notin D(b_i,s_i/(1+K))$ for every $i$, and each of the $j-1\le p-1$ points $z_1,\dots,z_{j-1}$ lies in at most one of the disjoint disks $D(b_i,s_i/3)$. So some $b_i$ has $\dist(b_i,T)\ge\min(1/3,1/(1+K))s_i$, and \cref{prop:obstruction} gives $z_j\notin B\cup T$.
\end{proof}

\subsection{Scales along the critical orbit}

In the next proposition, each $z_j$ lies at a distance comparable to the spacing of some $b_i$ but not closer than $hs_i$, and the critical orbit is separated at its own scales. Put $\sigma_j=\dist(z_j,B)$, so that $\sigma_0=r$, and for $j\ge1$ put
\[
\Pi_j=\prod_{1\le l<j}P'(z_l)=(P^{j-1})'(c),\qquad\text{so that}\qquad P^j(z)=z_j+\Pi_jz^d+O(z^{2d})\ \text{ near }0.
\]

\needspace{4\baselineskip}
\begin{proposition}\label{prop:scaled}
There are $\eps,h>0$ and $C\ge1$ such that if $B$ satisfies $(\mathrm H_\eps)$, then for $1\le j\le p$:
\begin{enumerate}
\item $C^{-1}\sigma_j\le|\Pi_j|r^d\le C\sigma_j$;
\item $\dist(z_j,b_i)\ge hs_i$ for every $i$;
\item there is $i$ with $|z_j-b_i|\le Cs_i$ and $C^{-1}s_i\le\sigma_j\le Cs_i$;
\item $|z_l-z_j|\ge h\max(\sigma_l,\sigma_j)$ for $0\le l<j$.
\end{enumerate}
\end{proposition}

\begin{proof}
Throughout, $\alpha$ is as in \cref{lem:terminals}. We first show that (b) at time $j$ implies the other statements at time $j$, and then prove (b) by following $z_j$ backwards along the cycle.

\emph{Step 1: separation gives the scales.} Let $h_1>0$. We show that if $\eps$ is small enough in terms of $h_1$ and $z_j$ satisfies (b) with $h_1$, then (a), (c) and (d) hold at $j$ with constants depending on $h_1$. By transport along $B$, every $z_l$ with $1\le l<j$ satisfies (b) with some $h_2>0$ depending on $h_1$, and so does $z_0=0$ by \eqref{eq:spacingmodulus}. Let $T=\{z_0,\dots,z_{j-1}\}$ and $E=B\cup T$. By \cref{prop:obstruction} with $h_2$, $z_j\notin E$ and $z_j=\pi_{b_i}^E(t)$ with $|t|\le1-\theta$. The spacing $s_i'$ of $b_i$ in $E$ satisfies $h_2s_i\le s_i'\le s_i$. By \cref{lem:normal}, $|z_j-b_i|\le Cs_i'$ and $|z_j-e|\ge\gamma s_i'$ for $e\in E\setminus\{b_i\}$. With $|z_j-b_i|\ge h_1s_i$ this gives (c) and $|z_l-z_j|\ge\gamma'\sigma_j$; since $\sigma_l\le\sigma_j+|z_l-z_j|$, (d) follows.

For the lower bound in (a), let $E'=E\cup\{z_j\}$; then $P(E)\cup\{c\}\subset E'$, so $P$ is an unbranched covering from $\C\setminus P^{-1}(E')$ to $\C\setminus E'$. For $0\le l<j$ let $R_l$, $R'_l$, $R''_l$ be the cusp radii at $z_l$ for the sets $E$, $E'$ and $P^{-1}(E')$, let $R'_j$ be the cusp radius of $z_j$ in $E'$, and put $\kappa_l'=\log(R_l/R'_l)$ and $\kappa_l''=\log(R_l/R''_l)$, both nonnegative. The covering has local degree one at $z_l$, $1\le l<j$, which are nonzero by \cref{lem:terminals}(b), so as for \eqref{eq:covering} it lifts to rotations between the cusp charts there, and $|P'(z_l)|R''_l=R'_{l+1}$. At $z_0=0$ it carries the peripheral generator to the $d$-th power of the one at $c=z_1$, so it lifts to a covering $t\mapsto\zeta t^d$, $|\zeta|=1$, between the punctured cusp disks, and comparing the coefficients of $t^d$ by means of $P(z)-c=z^d$ gives $(R''_0)^d=R'_1$. Hence
\begin{equation}\label{eq:criticalidentity}
\log\frac{|\Pi_j|R_0^d}{R'_j}=d\kappa_0''+\sum_{1\le l<j}(\kappa_l''-\kappa_l').
\end{equation}
By \eqref{eq:onepoint}, $\sum_l\kappa_l'$ is bounded, because the nearest point $e'$ of $E$ to $z_j$ is at distance comparable to $\sigma_j$ and its spacing in $E$ is $O(\sigma_j)$. The latter holds since $|e'-b_i|\le|e'-z_j|+|z_j-b_i|$ if $e'\ne b_i$, and $s_i'\le s_i$ otherwise. As $\kappa''\ge0$, \eqref{eq:criticalidentity} gives $|\Pi_j|R_0^d\ge\gamma R'_j$. Here $R_0\le C_0r$ and $R'_j\ge\dist(z_j,E)\ge\gamma\sigma_j$ by \cref{lem:radius}(a), so $|\Pi_j|r^d\ge\gamma\sigma_j$.

For the upper bound in (a), the maps $f(w)=(P^j(rw)-b_i)/s_i$ on $D(0,\alpha)$ omit $0$ by \cref{lem:terminals}(a), omit $\infty$, and omit the point $(b'-b_i)/s_i$ of modulus $1$ for a nearest neighbor $b'$ of $b_i$; and $f(0)=(z_j-b_i)/s_i$ is bounded by (c). By Montel's and Hurwitz's theorems they are uniformly bounded on $D(0,\alpha/2)$, and Cauchy's estimate for the coefficient $\Pi_jr^d/s_i$ of $w^d$ gives $|\Pi_j|r^d\le Cs_i\le C'\sigma_j$.

\emph{Step 2: separation holds.} Suppose (b) fails along a sequence: $|z_j-b_i|=o(s_i)$ for some $j\le p$ and $i$. Follow $z_j$ backwards along $B$: by transport along $B$, the branch of $P^{-1}$ sending $b_{m+1}$ to $b_m$ gives points $y_l$, $0\le l\le j$, with $y_j=z_j$, $P(y_l)=y_{l+1}$ and $|y_l-b_{k(l)}|=o(s_{k(l)})$, where $k(l)=i+l-j$. Since $|b_k|\ge s_k/(1+K)$, $y_0\ne0=z_0$. Let $l<j$ be the largest index with $z_l\ne y_l$. Then $z_l=\omega y_l$ for some $\omega\ne1$ with $\omega^d=1$, and $l\ge1$ because $y_0\neq 0$. Write $k=k(l)$, so $z_l=\omega b_k+o(s_k)$.

For every $m$, the cost $\kappa_m^*$ at $b_m$ of the points of $P^{-1}(B\cup\{c\})$ outside $B$ is bounded by \eqref{eq:covering} and \eqref{eq:costbounds}, so by \cref{lem:radius}(a) the spacing of $b_m$ in $P^{-1}(B\cup\{c\})$ is comparable to $s_m$, and for every $\omega\ne1$ with $\omega^d=1$
\begin{equation}\label{eq:opposite}
\dist(\omega b_m,B)=\dist(b_m,\omega^{-1}B)\ge c_4s_m
\end{equation}
with $c_4>0$. Applying \eqref{eq:opposite} at $k$ with $\omega$ and at $m$ with $\omega^{-1}$ gives $|\omega b_k-b_m|\ge c_4\max(s_k,s_m)$, so $z_l$ satisfies (b) with $h_1=c_4/2$, and $\sigma_l\ge c_4s_k/2$. Step 1 at time $l$ gives $|\Pi_l|r^d\ge\gamma\,\sigma_l\ge\gamma's_k$. On the other hand, the maps $g(w)=(P^l(rw)-\omega b_k)/s_k$ on $D(0,\alpha)$ omit $(\omega B-\omega b_k)/s_k$, because $P(\omega B)=P(B)=B$ and $P^{l+1}(rw)\notin B$ by \cref{lem:terminals}(a). This set contains $0$ and the point $\omega(b'-b_k)/s_k$ of modulus $1$, for a nearest neighbor $b'$ of $b_k$. The maps also omit $\infty$, and $g(0)\to0$. By Montel's and Hurwitz's theorems $g\to0$ locally uniformly, so $|\Pi_l|r^d/s_k\to0$ by Cauchy's estimate for the coefficient of $w^d$. This contradiction proves (b), and with Step 1 also (a), (c) and (d).
\end{proof}

\begin{remark}\label{rem:sequences}
\Cref{lem:terminals} and \cref{prop:scaled} hold more generally. Let $B$ run through a sequence of cycles of exact periods $p\ge2$ with $\mu\ne0$, $|\mu|\le2$ and $L\le K$, and suppose that the conclusion of \cref{prop:obstruction} holds along it in this form: for every $h>0$ there is $\theta>0$ such that eventually, whenever $T\subset\C\setminus B$ has at most $p$ points with $\dist(b_i,T)\ge hs_i$ for at least one $i$, and $P(B\cup T)\cup\{c\}\subset B\cup T\cup\{v\}$, then $v\notin B\cup T$ and $v=\pi_{b_j}^{B\cup T}(t)$ for some $j$ and some $|t|\le1-\theta$. Then the conclusions of \cref{lem:terminals} and \cref{prop:scaled} hold eventually, with constants depending on $d$, $K$ and the sequence. Indeed, their proofs use $(\mathrm H_\eps)$ only through $r>0$, \eqref{eq:spacingmodulus}, transport along $B$ and \cref{prop:obstruction}; here $r>0$ because $\mu\ne0$, and \eqref{eq:spacingmodulus} and transport along $B$ need only $p\ge2$, $|\mu|\le2$ and $L\le K$.
\end{remark}

\section{Returns at the scale of the cycle}\label{sec:returns}

At each point of the cycle there are units in which the first return is bounded and the partial branches (\cref{lem:tree}) have disjoint images. If the two smallest moduli are comparable, these units are the spacings $s_i$ (\cref{prop:bounded}). If $L\to\infty$, they are comparable to the sizes of the images of $D(b_1,r^d)$ (\cref{prop:isolatedreturns}).

\begin{proposition}\label{prop:bounded}
Let $\delta>0$, $K\ge1$ and $\eps\in(0,1/2]$. There are $\rho_0>0$ and $C\ge1$, depending only on $d$ and $K$, such that if $B$ satisfies $(\mathrm H_\eps)$, then for every $i$ and $1\le l\le p$ the map $P^l$ is univalent on $D(b_i,\rho_0s_i)$ with image in $D(b_{i+l},s_{i+l}/3)$ and
\[
C^{-1}\le\frac{s_i}{s_{i+l}}\,|(P^l)'(z)|\le C\qquad\bigl(z\in D(b_i,\rho_0s_i)\bigr),
\]
and the same holds for the branch of $P^{-l}$ sending $b_{i+l}$ to $b_i$, on $D(b_{i+l},\rho_0s_{i+l})$. In particular the returns $f_i(w)=(F(b_i+s_iw)-b_i)/s_i$ are univalent on $D(0,\rho_0)$, bounded by $C$, with $f_i'(0)=\mu$.
\end{proposition}

\begin{proof}
This is transport along $B$ (\cref{lem:transport}), with the derivative bounds obtained from the bounds on $|P^l(z)-b_{i+l}|$ by the Koebe distortion theorem on a smaller disk.
\end{proof}

When $L\to\infty$ the spacings $s_i$ are not the right units, because the return then has its critical point at the scale $r$ of $b_0$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:isolatedreturns}
Let $B_n$ be cycles of exact periods $p_n\ge2$ of $P_{c_n}$ with $|\mu|\to1$, $\mu\to\xi$ and $L\to\infty$. Put $r_0=r$ and $r_i=r^d|(P^{i-1})'(b_1)|$ for $1\le i<p$. Then after extraction:
\begin{enumerate}
\item for every $\varrho\ge1$, eventually the disks $D(b_i,\varrho r_i)$, $0\le i<p$, are pairwise disjoint;
\item $|z_i-b_i|/r_i\to1$ for $1\le i<p$ and $|z_p-b_0|/r\to1/d$, uniformly in $i$;
\item for every $\varrho$, the returns $f_i(w)=(F(b_i+r_iw)-b_i)/r_i$ are eventually defined and bounded on $D(0,\varrho)$ by a constant depending only on $\varrho$, uniformly in $i$, and every limit of $f_{i_n}$, for any choice of indices $i_n$, is a polynomial $f$ of degree $d$ with $f(0)=0$ and $f'(0)=\xi$;
\item there is $\varepsilon_0\in(0,1/3)$ such that for every $i$ and $0\le k\le p$ the branch of $P^{-k}$ sending $b_i$ to $b_{i-k}$ is univalent on $D(b_i,\varepsilon_0r_i)$ with image in $D(b_{i-k},r_{i-k})$.
\end{enumerate}
\end{proposition}

\begin{proof}
For $1\le i\le p$ let $\tau_i(w)=(P^{i-1}(b_1+r^dw)-b_i)/r_i$, with $b_p=b_0$ and $r_p=r_0=r$. By \cref{prop:isolated}, for each $\varrho$ these maps are eventually univalent on $D(0,\varrho)$, with $\tau_i(0)=0$, $|\tau_i'(0)|=1$ for $i<p$ and $|\tau_p'(0)|=|\mu|/d$. By the Koebe distortion theorem, $\sup_{|w|\le \varrho_0}|\tau_i(w)-\tau_i'(0)w|\to0$ uniformly in $i$ for every $\varrho_0$, and the inverses $\tau_i^{-1}$ are eventually defined on $D(0,\varrho_0)$ with the same property.

(a) By the Koebe quarter theorem $P^{i-1}(D(b_1,\varrho r^d))$ contains $D(b_i,\varrho r_i/4)$ for $i<p$ and $D(b_0,\varrho|\mu|r/(4d))$ for $i=p$. By \cref{prop:isolated}(b) the first $p-1$ of these sets lie in the pairwise disjoint disks $D(b_i,s_i/3)$ and miss $D(0,(\varrho+1)r)\supset D(b_0,\varrho r)$. As $\varrho$ is arbitrary, (a) follows.

(b) Since $c=b_1-b_0^d$, we have $z_i=P^{i-1}(b_1+r^dw_0)$ with $w_0=-b_0^d/r^d$ of modulus $1$, so $(z_i-b_i)/r_i=\tau_i(w_0)=\tau_i'(0)w_0+o(1)$ uniformly in $i$.

(c) Write $P(b_0+ry)=b_1+r^dq(y)$ with $q(y)=(b_0/r+y)^d-(b_0/r)^d$. For $i\ge1$ and $|w|\le \varrho$,
\[
f_i(w)=\tau_i\Bigl(q\bigl(\tau_p(\tau_i^{-1}(w))\bigr)\Bigr),
\]
which by the uniform approximation above is bounded on $D(0,\varrho)$ uniformly in $i$. Along any sequence of indices $i_n\ge1$, after extraction $\tau_{i_n}'(0)$, $\tau_p'(0)$ and $b_0/r$ converge, to limits of modulus $1$, $1/d$ and $1$, so $f_{i_n}$ converges locally uniformly to a polynomial of degree $d$. For $i=0$, \eqref{eq:quadraticlimit} gives $f_0(w)=(b_0/r)(\mu/d)\bigl((1+rw/b_0)^d-1\bigr)+o(1)$, with the same conclusion. In all cases $f_i(0)=0$ and $f_i'(0)=\mu\to\xi$.

(d) For $i\ge1$ and $k<i$ the branch is $P^{i-k-1}\circ(P^{i-1})^{-1}$, which in the units above is $\tau_{i-k}\circ\tau_i^{-1}$, close to a rotation on $D(0,\varrho_0)$. The branch of $P^{-1}$ sending $b_1$ to $b_0$ is $y\mapsto q^{-1}(y)$ in the units $r_1=r^d$ and $r_0=r$, and $|q'(0)|=d$. From $b_0$ use the identity for $k=0$ and $\tau_{p-m}\circ\tau_p^{-1}$ for $1\le m<p$ steps, with derivative of modulus close to $d/|\mu|$. For $p$ steps from $b_0$ use $q^{-1}\circ\tau_p^{-1}$. A branch of $P^{-k}$ with $k\le p$ passes from $b_1$ to $b_0$ at most once, so a small $\varepsilon_0$ works for all of them.
\end{proof}

\section{Levin's differential}\label{sec:differential}

The tool behind \cref{thm:twins,thm:charts} has two parts. The first is a quadratic differential $Q$ with double poles on one or two cycles, invariant under push-forward by $P$ when the logarithmic derivatives of the multipliers cancel as in \cref{lem:levin}(c). The push-forward of $|Q|$ exceeds $|Q|$ by a nonnegative density, whose total, the created mass, is the sum of $2\pi\log|\mu|$ over the cycles, weighted by the moduli of the coefficients of their double poles (\cref{lem:defect}). The second is the tree bound (\cref{lem:tree}), a mass bound for selected inverse branches that does not grow with the period while their overlap stays bounded.

The differential $Q_B$ below is the one that Levin attached to a cycle \cite{Le03}; see \cite[(8)]{Le09}. The use of the triangle inequality for the push-forward goes back to Thurston \cite{DH93}.

For a meromorphic quadratic differential $Q=q(z)\,dz^2$ and a holomorphic map $I$ we write $I^*Q=q(I(z))I'(z)^2\,dz^2$, and on $\C\setminus\{c\}$, $P_*Q=\sum_GG^*Q$, the sum over the $d$ local inverses $G$ of $P$. The mass measure is $|Q|=|q|\,dA$, and $|Q|$ also denotes its density $|q|$; the measure is invariant under affine changes of coordinates, and $\int_{G(V)}|Q|=\int_V|G^*Q|$ for a univalent $G$. We identify $Q$ with its coefficient $q$. At a pole $b$ of order at most two, the coefficients of $(z-b)^{-2}$ and $(z-b)^{-1}$ in $Q$ are its double and simple coefficients at $b$.

\subsection{The differential of a cycle}

Let $B$ be a cycle of exact period $p\ge1$ with multiplier $\mu\notin\{0,1\}$. Since $\mu\ne1$, the implicit function theorem continues $B$ holomorphically to nearby parameters; primes on $b_i$ and $\mu$ denote derivatives in $c$ along this continuation.

\needspace{6\baselineskip}
\begin{lemma}\label{lem:levin}
\begin{enumerate}
\item The cyclic system $a_i=(d-1)/b_i+P'(b_i)a_{i+1}$ has a unique solution, and
\begin{equation}\label{eq:simplecoeff}
(1-\mu)a_i=\frac{F''(b_i)}{F'(b_i)}.
\end{equation}
\item $\sum_ia_i=\mu'/\mu$ and $\sum_ib_ia_i=-p+\frac{d}{d-1}\,c\sum_ia_i$.
\item Put $Q_B(z)=\sum_i\bigl((z-b_i)^{-2}+a_i(z-b_i)^{-1}\bigr)$. Let $W$ be a second cycle, with multiplier $\lambda\notin\{0,1\}$, or $W=\emptyset$, and let $\beta_B,\beta_W\in\C$ satisfy $\beta_B\mu'/\mu+\beta_W\lambda'/\lambda=0$; if $W=\emptyset$, every term involving $W$ is omitted, here and below. Then $Q=\beta_BQ_B+\beta_WQ_W$ satisfies $Q(z)=O(|z|^{-3})$ as $z\to\infty$ and $P_*Q=Q$.
\end{enumerate}
\end{lemma}

Part (c) follows from Levin's identity \cite[Theorem~1]{Le11} (for this family it goes back to \cite{Le03}), which for $z^d+c$ and one cycle reads $Q_B-P_*Q_B=(\mu'/\mu)(z-c)^{-1}$. For $d=2$, Levin obtains (b) from it by comparing the expansions of the two sides at $\infty$ \cite[\S3.2]{Le09}. The proof below goes the other way: it obtains (b) from the cyclic system of (a), by differentiating the cycle in $c$, and then (c) from (b); it holds for every $d$.

\begin{proof}
(a) If $a_i=P'(b_i)a_{i+1}$ for all $i$, then $a_0=\mu a_0$, so $a_0=0$ and all $a_i=0$; hence the solution is unique. Let $g_i=F''(b_i)/F'(b_i)$. The chain rule for $F=P^{p-1}\circ P$ at $b_i$ and for $F=P\circ P^{p-1}$ at $b_{i+1}$, together with $(P^{p-1})'(b_{i+1})=\mu/P'(b_i)$ and $P''(b)/P'(b)=(d-1)/b$, gives $g_i=(1-\mu)(d-1)/b_i+P'(b_i)g_{i+1}$. So $g_i/(1-\mu)$ solves the system, and \eqref{eq:simplecoeff} follows by uniqueness.

(b) Differentiating $b_{i+1}=b_i^d+c$ gives $P'(b_i)b_i'=b_{i+1}'-1$. Multiplying the system by $b_i'$ and summing, $\sum_ia_ib_i'=(d-1)\sum_ib_i'/b_i+\sum_ia_{i+1}(b_{i+1}'-1)$, so $\sum_ia_i=(d-1)\sum_ib_i'/b_i=\mu'/\mu$, as $\mu=d^p\prod_ib_i^{d-1}$. Multiplying instead by $b_i$ and using $b_iP'(b_i)=d(b_{i+1}-c)$ gives $\sum_ib_ia_i=p(d-1)+d\sum_ib_ia_i-dc\sum_ia_i$.

(c) We show that $P_*Q-Q$ has at most a simple pole, at $c$, and decays at infinity. At infinity, the coefficients of $z^{-1}$ and $z^{-2}$ in the expansion of $Q$ are $\beta_B\sum_ia_i+\beta_W\sum_ia_i^W$ and $\beta_B(p+\sum_ib_ia_i)+\beta_W(\#W+\sum_iw_ia_i^W)$. By (b) for $B$ and for $W$ both vanish, so $Q(z)=O(|z|^{-3})$. Let $G$ be the local inverse of $P$ with $G(b_{i+1})=b_i$. Expanding $G$ at $b_{i+1}$, the principal part of $G^*Q$ there has double coefficient $\beta_B$ and simple coefficient $\beta_B(a_i-(d-1)/b_i)/P'(b_i)=\beta_Ba_{i+1}$. The same holds on $W$. The other $d-1$ preimages of $b_{i+1}$ are not poles, since $P$ is injective on $B\cup W$, and $0$ is not a pole since $\mu\lambda\ne0$. So $P_*Q-Q$ is meromorphic on $\C\setminus\{c\}$ without poles. Near $c$, $P_*Q$ is holomorphic on a punctured disk and integrable there, since $\int_{P^{-1}(U)}|Q|<\infty$ for a small disk $U$ about $c$. So it has at most a simple pole at $c$. At infinity, $|P_*Q(z)|\le d\max|Q(w)|/|P'(w)|^2=O(|z|^{-2-1/d})$ over $w\in P^{-1}(z)$. Hence $(z-c)(P_*Q-Q)$ is entire and tends to $0$, so it vanishes.
\end{proof}

The next lemma is Epstein's \cite[Lemma~2 and the Balance Principle of \S4]{Ep99}; for $d=2$ and one repelling cycle with double-pole coefficient one, the bound $2\pi\log|\mu|$ on the mass created near the cycle is \cite[the bound following (11)]{Le09}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:defect}
In \cref{lem:levin}(c) let $W\cap B=\emptyset$. The density $\vartheta=P_*|Q|-|Q|$, defined off the poles and $c$, is nonnegative, and
\begin{equation}\label{eq:defect}
\int_\C\vartheta\,dA=2\pi\bigl(|\beta_B|\log|\mu|+|\beta_W|\log|\lambda|\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Nonnegativity is the triangle inequality applied to $Q=P_*Q=\sum_GG^*Q$. For $t>0$ small let $\Omega_t$ be $\C$ minus the disks of radius $t$ about the poles. Then $\int_{\Omega_t}\vartheta=\int_{P^{-1}(\Omega_t)}|Q|-\int_{\Omega_t}|Q|$, both finite. The two domains differ only near the poles and their preimages. Near $b_i$, $P^{-1}(\Omega_t)$ omits a hole bounded by circles of radii $(t/|P'(b_i)|)(1+O(t))$; since $|Q|=|\beta_B||z-b_i|^{-2}+O(|z-b_i|^{-1})$ there, the annulus between this hole and the disk of radius $t$ contributes $2\pi|\beta_B|\log|P'(b_i)|+o(1)$. The holes about the other preimages of the poles contain no pole of $Q$, and their mass tends to $0$. Summing over $B$ and $W$, and letting $t\to0$ by monotone convergence, gives \eqref{eq:defect}.
\end{proof}

\subsection{Selected inverse branches}

In the tree of preimages of $V$ the sets at each depth are pairwise disjoint, so estimating the mass one depth at a time costs up to $m\int\vartheta$ over $m$ depths, while counting each point at most $\nu$ times over all depths costs $\nu\int\vartheta$, and $\nu$ will stay bounded while $m=p\to\infty$.

\begin{lemma}\label{lem:tree}
Let $Q$ be as in \cref{lem:defect} and $m\ge1$. Let $V$ be a compact set containing no pole of $Q$, and let $I_1,\dots,I_s$ be distinct branches of $P^{-m}$, each holomorphic on a neighborhood of $V$; when $s\ge2$ let $V$ be connected. For $0\le j\le m$ call the sets $P^{m-j}(I_l(V))$ the \emph{nodes} at depth $j$, counting equal sets once, and suppose that every point of $\C$ lies in at most $\nu$ nodes of depth less than $m$. Then
\begin{equation}\label{eq:tree}
\sum_{l=1}^s\int_{I_l(V)}|Q|\le\int_V|Q|+\nu\int_\C\vartheta\,dA,
\end{equation}
and for a single branch $I$,
\begin{equation}\label{eq:onebranch}
\int_V\bigl(|I^*Q|+|Q-I^*Q|-|Q|\bigr)\,dA\le\nu\int_\C\vartheta\,dA.
\end{equation}
\end{lemma}

The nodes of depth $j<m$ are the images of $V$ under the partial branches $P^{m-j}\circ I_l$ of $P^{-j}$, and the least such $\nu$ is the overlap of \cref{sec:intro}.

\begin{proof}
No node contains a pole, since the poles form a union of cycles and $V$ misses them. So all masses below are finite. Let $U$ be a node of depth $j<m$; along a branch $I_l$ through it write $J_i=P^{m-i}\circ I_l$, so that $U=J_j(V)$, and put $U'=J_{j+1}(V)$. Since $P\circ J_{j+1}=J_j$ is injective on a neighborhood of $V$, $P$ is injective on a neighborhood of $U'$. So $0\notin U'$, the sets $\omega U'$, $\omega^d=1$, are pairwise disjoint, and $P$ maps each of them bijectively onto $U$; they make up $P^{-1}(U)$, and their total mass is $\int_UP_*|Q|=\int_U|Q|+\int_U\vartheta$. The nodes of depth $j+1$ below $U$ are some of these sets: when $s\ge2$, the node of depth $j+1$ below $U$ along another branch is connected, as $V$ is, so it lies in one of the disjoint compact sets $\omega U'$, and it equals that set because $P$ maps it onto $U$. So their total mass is at most $\int_U(|Q|+\vartheta)$; in particular, for a node $U'$ of depth $j+1$ below $U$,
\begin{equation}\label{eq:nodebelow}
\int_{U'}|Q|\le\int_U\bigl(|Q|+\vartheta\bigr).
\end{equation}
Summing over all nodes of depth less than $m$, each node of depth between $1$ and $m$ appears once on the left, below exactly one node. Cancelling the nodes of depths $1,\dots,m-1$ gives \eqref{eq:tree}, since the sets $I_l(V)$ are the nodes of depth $m$ and $\sum_U\int_U\vartheta\le\nu\int\vartheta$.

For \eqref{eq:onebranch}, let $U_0=V,U_1,\dots,U_m=I(V)$ be the nodes along $I$, let $J_j=P^{m-j}\circ I$ be the branch of $P^{-j}$ onto $U_j$, and let $\omega U_{j+1}$, $\omega^d=1$, $\omega\ne1$, be the other preimages of $U_j$, with inverses $G_{j,\omega}$ of $P$. On $U_j$, $Q=P_*Q=G^*Q+\sum_\omega G_{j,\omega}^*Q$, where $G$ is the inverse onto $U_{j+1}$. Pulling back by $J_j$ and telescoping over $j$ gives, on $V$,
\[
Q-I^*Q=\sum_{j<m}\sum_\omega J_j^*G_{j,\omega}^*Q,\qquad\int_V\Bigl|\sum_{j,\omega}J_j^*G_{j,\omega}^*Q\Bigr|\le\sum_{j<m}\sum_\omega\int_{\omega U_{j+1}}|Q|.
\]
The right side equals $\sum_{j<m}\bigl(\int_{U_j}(|Q|+\vartheta)-\int_{U_{j+1}}|Q|\bigr)$, so
\begin{equation}\label{eq:alongbranch}
\int_V|Q-I^*Q|\,dA\le\int_V|Q|-\int_{I(V)}|Q|+\sum_{j<m}\int_{U_j}\vartheta ,
\end{equation}
and \eqref{eq:onebranch} follows, since $\int_{I(V)}|Q|=\int_V|I^*Q|$ and $\sum_{j<m}\int_{U_j}\vartheta\le\nu\int_\C\vartheta$.
\end{proof}

In \cref{sec:multiplier,sec:twins} $V$ is a closed pole-free disk without critical values of $P^m$; compact sets $V$ that need not be disks are used in \cref{app:chart}.

\subsection{Limits}

Rescaled and normalized, the differentials have nonzero limits (\cref{lem:packing}), invariant up to a constant factor when the created mass tends to $0$ (\cref{lem:invariance}).

\needspace{4\baselineskip}
\begin{lemma}\label{lem:packing}
Let $h_0>0$ and $C\ge1$. For each $n$ let $E_n\subset\C$ be finite with $0\in E_n$ and $|e-e'|\ge h_0$ for distinct $e,e'\in E_n$, and let
\[
Q_n(x)=\sum_{e\in E_n}\Bigl(\frac{w_e}{(x-e)^2}+\frac{a_e}{x-e}\Bigr),\qquad|w_e|\le1,\quad|a_e|\le C,\quad\max(|w_0|,|a_0|)\ge1/C.
\]
After extraction there are $N_n\ge1$ such that $E_n\cup\{\infty\}$ converges in the Hausdorff metric of the sphere to $E\cup\{\infty\}$, $E$ closed and discrete, and $Q_n/N_n$ converges locally uniformly on $\C\setminus E$ to a meromorphic $Q_*\not\equiv0$ on $\C$ with poles in $E$. Either $N_n$ is bounded and $Q_*$ has a pole at $0$, a double pole if $|w_0|\ge1/C$ (for instance $w_0=1$); or $N_n\to\infty$ and $Q_*$ is a nonzero polynomial of degree at most one. Write $\mathcal H_e$ for the principal part of $Q_*$ at $e\in E$; it is the limit of $(w_{e_n}(x-e_n)^{-2}+a_{e_n}(x-e_n)^{-1})/N_n$, where $e_n$ is the point of $E_n$ that tends to $e$. Then
\[
Q_*(x)=\mathcal H_0(x)+\sum_{e\in E\setminus\{0\}}\bigl(\mathcal H_e(x)-\mathcal H_e(0)-\mathcal H_e'(0)\,x\bigr)+\mathcal L(x)
\]
with a polynomial $\mathcal L$ of degree at most one, the sum converging locally uniformly on $\C\setminus E$; for finite $E$, $Q_*$ is the sum of its principal parts and a polynomial of degree at most one.
\end{lemma}

The expansion in principal parts is used only in \cref{app:chart}.

\begin{proof}
A disk of radius $T\ge1$ contains $O(T^2/h_0^2)$ points of $E_n$. For $e\ne0$, let $\tau_0(e)$ and $\tau_1(e)x$ be the constant and linear Taylor terms at $0$ of the summand at $e$; on $|x|\le R$ with $|e|\ge2R$ the remainder is $O_R(|e|^{-3})$, so the remainders over $|e|\ge T$ sum to $O_R(1/T)$ by dyadic summation, uniformly in $n$. Let $N_n=\max(1,|\sum_{e\ne0}\tau_0(e)|,|\sum_{e\ne0}\tau_1(e)|)$. After extraction the points of $E_n$ in each disk, the coefficients at them, $N_n$ and the two normalized sums converge, which gives the convergence. The limit is the sum over $E$ of the limits of the principal parts, with the Taylor terms removed at $e\ne0$, plus the limit of the normalized affine part. If $N_n$ stays bounded, the principal part of $Q_n/N_n$ at $0$ has a coefficient of modulus at least $1/(CN_n)$, which does not tend to $0$; it is a double pole if $|w_0|\ge1/C$. If $N_n\to\infty$, the remainders divided by $N_n$ tend to $0$, and the normalized affine part has a coefficient of modulus $1$.
\end{proof}

\begin{lemma}\label{lem:invariance}
Let $Q_n$ be differentials as in \cref{lem:defect}, with $\int\vartheta_n\to0$, let $\Psi_n$ be affine, and let $\tilde Q_n=\Psi_n^*Q_n/N_n\to Q_*\not\equiv0$ as in \cref{lem:packing}, off a closed discrete set $E$. Let $V\subset\C\setminus E$ be a closed disk, and for each $n$ let $\tilde I_n$ be a branch, on a neighborhood $V'$ of $V$ independent of $n$, of the inverse of $\Psi_n^{-1}\circ P^{m_n}\circ\Psi_n$ to which \cref{lem:tree} applies on $\Psi_n(V)$ with $\nu$ independent of $n$. If $\tilde I_n\to I$ uniformly on $V'$, with $I$ nonconstant and $I(V)\cap E=\emptyset$, then $I^*Q_*=kQ_*$ on $V$ for a constant $k\in[0,1]$.
\end{lemma}

\begin{proof}
By \eqref{eq:onebranch}, the affine invariance of the masses, and division by $N_n\ge1$,
\[
\int_V\bigl(|\tilde I_n^*\tilde Q_n|+|\tilde Q_n-\tilde I_n^*\tilde Q_n|-|\tilde Q_n|\bigr)\le\nu\int\vartheta_n\to0.
\] By Cauchy's estimate $\tilde I_n'\to I'$ uniformly on $V$, and $\tilde Q_n\to Q_*$ uniformly near the compact sets $V$ and $I(V)$. So the nonnegative continuous function $|I^*Q_*|+|Q_*-I^*Q_*|-|Q_*|$ vanishes on $V$. Where $Q_*\ne0$ this is equality in the triangle inequality, so $I^*Q_*/Q_*$ takes values in $[0,1]$; being meromorphic, it is constant.
\end{proof}

\section{The derivative of the multiplier}\label{sec:multiplier}

The derivative in $c$ of the multiplier of a nearly neutral cycle away from $1$ does not vanish. In the proof $L$ is either bounded or tends to infinity along a sequence of counterexamples. The first case (\cref{prop:loop}) is stated with a second cycle allowed, for use in \cref{sec:twins}.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:regular}
For every $\delta>0$ there is $\eps_1>0$ such that if $B$ is a cycle of $z^d+c$ of exact period $p\ge1$ with $||\mu|-1|<\eps_1$ and $|\mu-1|\ge\delta$, then $\mu'\ne0$.
\end{proposition}

For a non-repelling cycle with $\mu\ne0,1$ this is \cite[Theorem~2]{Le11}; for $d=2$ see also \cite[Proposition~20]{EpT}.

\subsection{The case of bounded \texorpdfstring{$L$}{L}}

For a cycle $B$ with $p\ge2$ let $s_B=\min_is_i$.

\begin{proposition}\label{prop:loop}
Let $\delta>0$, $K\ge1$, $h_0>0$ and $C\ge1$. There is no sequence with the following properties:
\begin{enumerate}
\item $B_n$ is a cycle of $z^d+c_n$ of exact period $p_n\ge2$ satisfying $(\mathrm H_{\eps_n})$ with $\eps_n\to0$ and $\mu_n\to\xi$;
\item $W_n$ is empty or a cycle of the same polynomial other than $B_n$, with multiplier $\lambda_n\notin\{0,1\}$;
\item $Q_n=Q_{B_n}+\beta_nQ_{W_n}$ with $|\beta_n|\le1$, without the second term if $W_n=\emptyset$, is as in \cref{lem:levin}(c), with $\int\vartheta_n\to0$;
\item when $W_n$ is a cycle, its points are at distance at least $h_0s_{B_n}$ from each other, from $B_n$ and from $z_1,\dots,z_{p_n}$, and the simple coefficients of $\beta_nQ_{W_n}$ are bounded by $C/s_{B_n}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Suppose there is such a sequence. In units of $s_B$ the differentials have a limit that is invariant under a limit $I$ of inverse branches of the return (Steps 1 and 2) and under the continuations of $I$ (Step 3). One of these differs from $I$ (Step 4), and the two would carry twice the mass that \cref{lem:tree} allows (Step 5). Constants below do not depend on $n$.

\emph{Step 1: units.} Let $b_k,b_{k'}$ be a closest pair of $B=B_n$ and $\Psi(x)=b_k+(b_{k'}-b_k)x$; write $\tilde F=\Psi^{-1}\circ F\circ\Psi$, $E_n=\Psi^{-1}(B\cup W)$ and $Z_n=\Psi^{-1}(\{z_1,\dots,z_p\})$, the critical values of $\tilde F$. By \cref{prop:bounded} and Cauchy's estimate, $|F''(b_i)|\le C's_i^{-1}$, so by \eqref{eq:simplecoeff} and $|1-\mu|\ge\delta$, the simple coefficients of $Q_B$ are $O(1/s_i)=O(1/s_B)$. So \cref{lem:packing} applies to $\Psi^*Q_n$ with $h_0$ replaced by $\min(1,h_0)$, and gives $N_n$, $E$ and $Q_*$. By \cref{prop:scaled}(b),(d), the points of $Z_n$ are at distance at least $h^2$ from each other and from $\Psi^{-1}(B)$; with hypothesis (d), after extraction $Z_n\cup\{\infty\}$ converges to $Z\cup\{\infty\}$, $E\cup Z$ is closed and discrete, and there is $h_1\in(0,1)$ with $D(0,2h_1)\cap(E\cup Z)=\{0\}$.

\emph{Step 2: the inverse at $0$.} By \cref{prop:bounded} the branch $\tilde I_n$ of $\tilde F^{-1}$ fixing $0$ is univalent on $D(0,\rho_0)$, bounded by $1/3$, with $\tilde I_n'(0)=1/\mu$, and the partial branches of $P^{-j}$, $0\le j<p$, along it (\cref{lem:tree}) map $\Psi(D(0,\rho_0))$ into the pairwise disjoint disks $D(b_{k-j},s_{k-j}/3)$. After extraction $\tilde I_n\to I$, univalent with $I(0)=0$ and $I'(0)=1/\xi$. Choose $r_*\in(0,\min(\rho_0,h_1)/2)$ with $I(D(0,2r_*))\subset D(0,h_1)$. For every closed disk $V\subset D(0,r_*)\setminus\{0\}$, \cref{lem:tree} applies on $\Psi(V)$ with $\nu=1$, and \cref{lem:invariance} gives $I^*Q_*=kQ_*$ on $V$, with one constant $k\in[0,1]$ on $D(0,r_*)\setminus\{0\}$. If $Q_*$ has order $n_0$ at $0$, then $I^*Q_*/Q_*\to\xi^{-n_0-2}$ at $0$, so $k=1$:
\begin{equation}\label{eq:localinvariance}
I^*Q_*=Q_*\qquad\text{near }0.
\end{equation}

\emph{Step 3: continuation.} Let $U=\C\setminus(E\cup Z)$, fix $y\in D(0,r_*)\setminus\{0\}$, and let $\gamma$ be a path in $U$ from $y$. Cover $\gamma$ by a chain of disks $\Delta_1,\dots,\Delta_J$, consecutive ones overlapping, $\Delta_1\subset D(0,r_*)$, such that the concentric disks $2\Delta_l$ of twice the radius have closures in $U$. Eventually $E_n\cup Z_n$ misses every $2\Delta_l$, so $\tilde I_n$ continues along the chain as a branch of $\tilde F^{-1}$, univalent on each $2\Delta_l$. If $\tilde I_n$ converges on $\Delta_l$ to a nonconstant limit, then on $2\Delta_{l+1}$ its values and derivatives at a point of $\Delta_l\cap\Delta_{l+1}$ converge, the derivative to a nonzero limit; by the Koebe distortion theorem the continued branches are bounded on $\Delta_{l+1}$, and by the identity theorem they converge there. So $\tilde I_n$ converges along the chain to the continuation $I_\gamma$ of $I$ along $\gamma$, which is locally univalent, and \eqref{eq:localinvariance} continues: $I_\gamma^*Q_*=Q_*$ near the end of $\gamma$.

The same chain continues the partial branches $G_{n,j}$ of $P^{-j}$, $0\le j\le p$, that send $b_k$ to $b_{k-j}$, because the critical values of $P^j$ are among $z_1,\dots,z_p$. In the units $s_{k-j}$ about $b_{k-j}$ they start with bounds from \cref{prop:bounded} that do not depend on $j$, so by the Koebe distortion theorem along the chain there is $C_\gamma$ with $|G_{n,j}(\Psi(x))-b_{k-j}|\le C_\gamma s_{k-j}$ on a closed disk $V_\gamma$ about the end of $\gamma$. There is also $c_\gamma>0$ with $\dist(G_{n,j}(\Psi(x)),B)\ge c_\gamma s_{k-j}$ there. Indeed, at $0$ the derivative of $(G_{n,j}\circ\Psi-b_{k-j})/s_{k-j}$ has modulus at least $1/C$ by \cref{prop:bounded}, since $s_k=s_B$, and the Koebe distortion theorem on the doubled disks carries a positive lower bound for it along this fixed chain, uniformly in $n$ and $j$; so every limit of these maps is nonconstant on a neighborhood of $V_\gamma$. If the distance bound failed, then in these units a bounded point of $(B-b_{k-j})/s_{k-j}$ would be approached by their values on $V_\gamma$; by Hurwitz's theorem the maps would take that point of $B$, whereas they omit $B\cup W$, since $B\cup W$ is forward invariant and $\Psi(V_\gamma)$ misses it.

This bounds the overlap. If $x'$ lies in the images at several depths $j<p$, the corresponding points $b_{k-j}$ of $B$ are distinct, lie in $D(x',C_\gamma\dist(x',B)/c_\gamma)$, and are at distance at least $\dist(x',B)/C_\gamma$ from each other. So the nodes along $I_\gamma$ have overlap at most $\nu_\gamma=(1+2C_\gamma^2/c_\gamma)^2$, independently of $n$. By the same omission argument at depth $p$, $I_\gamma(V_\gamma)\cap E=\emptyset$ after shrinking $V_\gamma$.

\emph{Step 4: a loop changes the germ.} Suppose that continuation along every loop in $U$ at $y$ returns $I$. Then $I$ extends to a holomorphic function on $U$. It is injective. Indeed, two points of $U$ can be joined by an arc in $U$ with a simply connected neighborhood $\mathcal N$ whose closure lies in $U$. Eventually the continued $\tilde I_n$ is a single-valued branch of $\tilde F^{-1}$ on $\mathcal N$, hence injective, and its nonconstant limit $I$ is injective on $\mathcal N$. An injective function has no essential isolated singularity, since near one its values are dense while it maps another disk onto an open set. Thus $I$ extends to an injective meromorphic function on $\C$, with at most one pole, and then also at $\infty$, so $I$ is a M\"obius map.

Let $f=I^{-1}$. On a neighborhood of each point of $I(U)$, $\tilde F$ is the inverse of a branch converging univalently to $I$, so $\tilde F\to f$ locally uniformly on $I(U)$, whose complement in the sphere is countable. If $f$ had a pole $a\in\C$, then on a small circle about $a$ inside $I(U)$ the integrals $\oint\tilde F\,dz$, which vanish since $\tilde F$ is a polynomial, would converge to $\oint f\,dz\ne0$. So $f$ is affine, and by the maximum principle on large circles inside $I(U)$, $\tilde F\to f$ locally uniformly on $\C$. As $\tilde F$ fixes $0$ and $1$, $f$ is the identity, which contradicts $f'(0)=\lim\mu=\xi\ne1$.

\emph{Step 5: the mass.} Take a loop $\gamma$ at $y$ with $I_\gamma\ne I$, and a closed disk $V\subset V_\gamma$ about a point near $y$ on which the two germs differ. Then for large $n$ the branches $\tilde I_n$ and $\tilde I_{n,\gamma}$ on $V$ are distinct, and \cref{lem:tree} applies to them on $\Psi(V)$ with $\nu=1+\nu_\gamma$. Dividing \eqref{eq:tree} by $N_n$ and letting $n\to\infty$, with $I^*Q_*=I_\gamma^*Q_*=Q_*$ on $V$ and $I(V)\cup I_\gamma(V)$ a compact subset of $\C\setminus E$, gives $2\mathcal M\le\mathcal M$ for $\mathcal M=\int_V|Q_*|$. But $0<\mathcal M<\infty$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{prop:regular}}{Proposition 7.1}}

\emph{Period one.} For $p=1$ the fixed point $b$ satisfies $c=b-b^d$ and $\mu=db^{d-1}$, so $\mu'=d(d-1)b^{d-2}/(1-\mu)\ne0$, as $\mu\ne0$.

\emph{Bounded $L$.} Suppose the proposition fails for some $\delta$: there are cycles $B_n$ of exact periods $p_n\ge2$ with $\mu_n'=0$, $|\mu_n|\to1$ and $\mu_n\to\xi$, $|\xi-1|\ge\delta$. By \cref{lem:levin}(c) with $W=\emptyset$ and $\beta_B=1$, $Q_n=Q_{B_n}$ is invariant, and $\int\vartheta_n=2\pi\log|\mu_n|\to0$ by \cref{lem:defect}. If $L$ is bounded along a subsequence, \cref{prop:loop} with $W_n=\emptyset$ gives a contradiction. So $L\to\infty$.

\emph{The case $L\to\infty$.} Let $r_i$ be the units of \cref{prop:isolatedreturns}, $j$ an index with $r_j=\min_ir_i$, and $\Psi(x)=b_j+r_jx$. The index $j$ need not be $0$, so \cref{prop:isolatedreturns}(c) is needed at every point of the cycle. By \cref{prop:isolatedreturns}(a), for each fixed $\varrho$, eventually $|b_i-b_j|\ge \varrho(r_i+r_j)$ for $i\ne j$. So $E=\{0\}$, and the critical values $z_i$, which satisfy $|z_i-b_i|\le2r_i$ by \cref{prop:isolatedreturns}(b), leave every disk in the units $r_j$ except one, at distance tending to $1$ or $1/d$ from $0$. By \cref{prop:isolatedreturns}(c) and Cauchy's estimate the simple coefficients satisfy $|a_i|=O(1/r_i)=O(1/r_j)$. So \cref{lem:packing} applies to $\Psi^*Q_n$, and $Q_*$ is either a nonzero polynomial of degree at most one or has a double pole at $0$ and no other pole.

By \cref{prop:isolatedreturns}(c), after extraction $\tilde F=\Psi^{-1}\circ F\circ\Psi$ converges locally uniformly to a polynomial $f$ of degree $d$ with $f(0)=0$ and $f'(0)=\xi$, and the branch $\tilde I_n$ of $\tilde F^{-1}$ fixing $0$ converges on a disk $D(0,r_*)$ to the local inverse $I$ of $f$. By \cref{prop:isolatedreturns}(a) and~(d), the partial branches of depths $0\le k<p$ along $\tilde I_n$ have pairwise disjoint images, so \cref{lem:tree} applies with $\nu=1$ on closed disks in $D(0,r_*)\setminus\{0\}$, and as in Step~2 of the proof of \cref{prop:loop}, $I^*Q_*=Q_*$ near $0$. Applying $f^*$ gives $f^*Q_*=Q_*$ near $0$, hence on $\C$.

This is impossible. If $Q_*$ is a nonzero polynomial of degree $m\le1$, then $f^*Q_*=Q_*(f)f'^2$ has degree $dm+2(d-1)>m$. Otherwise $0$ is the only pole of $Q_*$. Since $f(0)=0\ne f'(0)$ and $d\ge2$, $f$ has a zero $x_1\ne0$. If $f$ vanishes to order $k$ at $x_1$, then $Q_*(f)f'^2$ has a double pole at $x_1$, where $Q_*$ is regular. In both cases $f^*Q_*\ne Q_*$. \qed

\section{Two cycles of one period}\label{sec:twins}

The proof of \cref{thm:twins} uses the differential of \cref{lem:levin}(c) for two cycles, with weights chosen to cancel the two logarithmic derivatives of the multipliers. When both cycles are non-repelling, this differential is excluded in the proofs of the Fatou--Shishikura inequality by Epstein \cite[Proposition~2]{Ep99} and Levin \cite[\S4, Comment~9]{Le11}. Here it is used uniformly as the period grows. The two cycles have comparable scales and are separated from each other (\cref{lem:comparison}), and then \cref{prop:loop} excludes them.

\Cref{thm:twins} follows from the next statement with $\eta=\min(\eta_1(\delta/2),\delta/2)$, since $|\mu-\xi|<\eta$ with $|\xi|=1$ and $|\xi-1|\ge\delta$ gives $||\mu|-1|<\eta$ and $|\mu-1|>\delta/2$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:twins}
For every $\delta>0$ there is $\eta_1>0$ such that no $z^d+c$ has two distinct cycles $B$, $W$ of the same exact period whose multipliers $\mu$, $\lambda$ satisfy $||\mu|-1|<\eta_1$, $||\lambda|-1|<\eta_1$, $|\mu-1|\ge\delta$ and $|\lambda-1|\ge\delta$.
\end{proposition}

For $p=1$, distinct fixed points $b,w$ satisfy $b^d-w^d=b-w$, so $\sum_{j=0}^{d-1}b^{d-1-j}w^j=1$. If $|\mu|=d|b|^{d-1}$ and $|\lambda|=d|w|^{d-1}$ tend to $1$, every summand has modulus tending to $1/d$, so in a limit all summands equal $1/d$. The ratio of consecutive summands is $w/b$, so $w/b\to1$ and $\mu=db^{d-1}\to1$, against $|\mu-1|\ge\delta$.

So suppose there are counterexamples $B_n,W_n$ of exact periods $p_n\ge2$ with $\eta_1\to0$; after extraction $\mu_n\to\xi$ and $\lambda_n\to\xi'$, both on the unit circle and different from $1$. We use the notation of \cref{sec:cusps} for each cycle, with subscripts $B$ and $W$, and write $s_{b_i}$ and $s_{w_i}$ for the spacings of points within their own cycles.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:comparison}
After extraction there are $K\ge1$ and $C\ge1$ such that $L_B,L_W\le K$, and
\begin{enumerate}
\item $C^{-1}r_W\le r_B\le Cr_W$ and $C^{-1}s_W\le s_B\le Cs_W$;
\item $\dist(b_i,W)\ge s_{b_i}/C$ for all $b_i\in B$, and $\dist(w_i,B)\ge s_{w_i}/C$ for all $w_i\in W$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The moduli.} Suppose $L_B\to\infty$. By \eqref{eq:quadraticlimit}, $F(b_0z)/b_0\to g(z)=1+(\xi/d)(z^d-1)$ locally uniformly. If some $w\in W$ had $w/b_0$ bounded, a limit $w_*$ would be a fixed point of $g$. The fixed point $1$ of $g$ has multiplier $\xi\ne1$, so by Hurwitz's theorem it is the limit only of the fixed point $1=b_0/b_0$, and $w_*\ne1$. A fixed point $w_*\ne1$ satisfies $\sum_{j<d}w_*^j=d/\xi$, which forces $|w_*|>1$, since for $|w_*|\le1$ equality in $|\sum_jw_*^j|\le d$ requires $w_*=1$. So $|g'(w_*)|=|w_*|^{d-1}>1$, while the multiplier $\lambda=F'(w)$ of $W$ tends to $g'(w_*)$ and $|\lambda|\to1$. Hence $r_W/r_B\to\infty$. If also $L_W\to\infty$, the same argument gives $r_B/r_W\to\infty$. If $L_W$ is bounded, \cref{cor:companions} for $W$ gives $r_B\ge\alpha r_W$. Both are impossible, so $L_B$ is bounded, and likewise $L_W$. Then \cref{cor:companions} in both directions gives $r_B\asymp r_W$.

\emph{The spacings.} Both cycles share the critical values $z_i$ and the numbers $\Pi_i$, and this puts them at one scale. Let $b_k,b_{k'}$ be a closest pair of $B$ and $\Psi(x)=b_k+(b_{k'}-b_k)x$. We claim that some $z_i$, $1\le i\le p$, satisfies $|z_i-b_k|\le C's_B$. Otherwise, after extraction, the critical values of $\tilde F=\Psi^{-1}\circ F\circ\Psi$ leave every disk, so the branch of $\tilde F^{-1}$ fixing $0$ is univalent on disks $D(0,R_n)$ with $R_n\to\infty$ and has derivative $1/\mu\to1/\xi$ at $0$. By the Koebe distortion theorem a subsequence converges on $\C$ to an injective entire function, which is $x\mapsto x/\xi$. So $\tilde F\to\xi x$ locally uniformly, against $\tilde F(1)=1$. For this $i$, \cref{prop:scaled}(a) for $B$ and for $W$ involves the same $\Pi_i$, so $\dist(z_i,W)\asymp|\Pi_i|r_W^d\asymp|\Pi_i|r_B^d\asymp\dist(z_i,B)\le C's_B$, and by \cref{prop:scaled}(c) for $W$, $s_W\le C\dist(z_i,W)$. Hence $s_W=O(s_B)$, and $s_B=O(s_W)$ by symmetry.

\emph{The separation.} For (b), the returns $f_i(x)=(F(b_i+s_{b_i}x)-b_i)/s_{b_i}$ of \cref{prop:bounded} are univalent and bounded on $D(0,\rho_0)$ with $f_i'(0)=\mu\to\xi\ne1$, so every limit has $0$ as a simple fixed point, and by Hurwitz's theorem $f_i$ has no other fixed point near $0$; a point of $W$ at distance $o(s_{b_i})$ from $b_i$ would be one. The same holds with $B$ and $W$ exchanged.
\end{proof}

\begin{proof}[End of the proof of \cref{prop:twins}]
We choose $\beta_B$ and $\beta_W$, not both zero, such that $\beta_B\mu'/\mu+\beta_W\lambda'/\lambda=0$. Exchanging the names $B$ and $W$ if necessary and multiplying by a constant, we may assume that $\beta_B=1$ and $|\beta_W|\le1$. By \cref{lem:levin}(c) and \cref{lem:defect}, $Q=Q_B+\beta_WQ_W$ is invariant and $\int\vartheta=2\pi(\log|\mu|+|\beta_W|\log|\lambda|)\to0$. By \cref{lem:comparison}, $B$ satisfies $(\mathrm H_{\eps_n})$ with $\eps_n\to0$, and so does $W$. We check \cref{prop:loop}(d) on $W$. Points of $W$ are at distance at least $s_W\ge s_B/C$ from each other, and at distance at least $s_W/C\ge s_B/C^2$ from $B$ by \cref{lem:comparison}(b). By \cref{prop:scaled}(b) for $W$, $\dist(z_j,W)\ge hs_W\ge hs_B/C$ for $1\le j\le p$. By \cref{prop:bounded} for $W$, Cauchy's estimate and \eqref{eq:simplecoeff}, the simple coefficients of $Q_W$ are $O(1/s_W)=O(1/s_B)$. So \cref{prop:loop} gives a contradiction.
\end{proof}

\section{Multiplier charts}\label{sec:charts}

We deduce \cref{thm:charts} from \cref{prop:regular,prop:twins} as outlined in the introduction.

\subsection{The curve of cycles}

For $p\ge1$ let $Y_p$ be the set of pairs $(c,B)$, $c\in\C$, with $B$ a cycle of $z^d+c$ of exact period $p$ whose multiplier $\mu(c,B)$ is not $1$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:curve}
$Y_p$ is a Riemann surface on which $c$ is a local coordinate, the cycle depending holomorphically on it, and $\mu$ is a holomorphic map from $Y_p$ to $\C\setminus\{1\}$ whose preimages of compact sets are compact. If $|\mu(c,B)|<2$, then $|c|<4$ and $B\subset D(0,3)$.
\end{lemma}

For $d=2$, $Y_p$ is the curve $\mathrm{Per}_p/\mathbb Z_p$ of \cref{sec:intro} without the points where $\lambda_p=1$, and \cref{lem:curve} without its last sentence follows from \cite[Lemma~5.2]{Mil00}; the proof below serves every $d$.

\begin{proof}
At $(c_0,B_0)\in Y_p$ and $b\in B_0$, the derivative of $F_c(z)-z$ in $z$ is $\mu-1\ne0$, so by the implicit function theorem the solution near $b$ is a holomorphic function of $c$ near $c_0$; its orbit has exact period $p$ for $c$ near $c_0$, as its points stay distinct. This gives the charts, and $\mu$ is holomorphic in them.

Let $r_{\max}$ be the largest modulus on a cycle $B$ and $b\in B$ a point where it is attained. Then $r_{\max}^d=|P(b)-c|\le r_{\max}+|c|$, so $r_{\max}\le\max(2,(2|c|)^{1/d})$, and every $b_i\in B$ has $|b_i|^d=|b_{i+1}-c|\ge|c|-r_{\max}$. If $|c|\ge4$, this gives $|b_i|>1$ for all $i$ and $|\mu|=d^p\prod_i|b_i|^{d-1}\ge2$. So $|\mu|<2$ implies $|c|<4$ and $r_{\max}\le3$; and a bounded set of multipliers bounds $c$ and the cycle in the same way.

It remains to show that preimages of compact sets are compact. Let $(c_n,B_n)\in Y_p$ with $\mu(c_n,B_n)$ in a compact $\mathcal K\subset\C\setminus\{1\}$. After extraction $c_n\to c$ and a point $b_n\in B_n$ converges to $b$ with $F_c(b)=b$ and $F_c'(b)=\mu\in\mathcal K$. Suppose $b$ has exact period $h<p$. Its multiplier $\mu_h$ for $P^h$ satisfies $\mu_h^{p/h}=\mu\ne1$, so $b$ is a simple solution of $P^h_{c'}(z)=z$ for $c'=c$, and continues to a solution of exact period $h$ for $c'$ near $c$. It is also a simple solution of $F_{c'}(z)=z$, so it is the only solution near $b$, and $b_n$ is that point of period $h$, a contradiction. So $b$ has exact period $p$ and $(c_n,B_n)$ converges in $Y_p$.
\end{proof}

Recall from \cref{sec:intro} that $\mu_H$ is proper of degree $d-1$ and ramified only over $0$, so on a simply connected open subset of $\D\setminus\{0\}$ it has exactly $d-1$ inverse branches.

\subsection{Sheets}

Fix $\delta\in(0,2]$ and choose
\begin{equation}\label{eq:rho}
0<\rho<\min\bigl\{1/2,\ \delta/4,\ \eps_1(\delta/2),\ \eta_1(\delta/2)\bigr\},
\end{equation}
with $\eps_1$ from \cref{prop:regular} and $\eta_1$ from \cref{prop:twins}; we write $\rho=\rho(\delta)$. Let $|\xi|=1$, $|\xi-1|\ge\delta$ and $\Delta=D(\xi,\rho)$. Every $\mu\in\Delta$ satisfies $||\mu|-1|<\rho$ and $|\mu-1|>\delta-\rho>\delta/2$, and $\overline\Delta$ avoids $0$ and $1$.

\needspace{6\baselineskip}
\begin{proposition}\label{prop:sheets}
For every $p\ge1$, the set $\mu^{-1}(\Delta)\subset Y_p$ is a disjoint union of open sets $\Sigma$, the sheets, each mapped by $\mu$ homeomorphically onto $\Delta$. For each sheet there are a hyperbolic component $H$ of period $p$ and an inverse branch $\psi$ of $\mu_H$ on $\Delta\cap\D$ such that $(\mu|_\Sigma)^{-1}(w)=(\psi(w),B_H(\psi(w)))$ for $w\in\Delta\cap\D$, where $B_H(c)$ is the attracting cycle; every such branch arises from exactly one sheet. The map $(c,B)\mapsto c$ is injective on $\mu^{-1}(\Delta)$.
\end{proposition}

\begin{proof}
By \cref{lem:curve}, $\mu\colon\mu^{-1}(\Delta)\to\Delta$ is proper, and by \cref{prop:regular} with $\delta/2$ it has no critical points, $c$ being a local coordinate. So it is a finite covering of the disk $\Delta$, hence trivial: $\mu^{-1}(\Delta)$ is a disjoint union of sheets mapped homeomorphically onto $\Delta$.

If $(c,B),(c,B')\in\mu^{-1}(\Delta)$ with $B\ne B'$, then $B$ and $B'$ are distinct cycles of exact period $p$ with $||\mu|-1|<\eta_1(\delta/2)$ and $|\mu-1|\ge\delta/2$ for both multipliers, against \cref{prop:twins}. So the projection to $c$ is injective.

The lens $\Delta\cap\D$ is connected, simply connected, and avoids $0$. Over it, the points of a sheet are attracting cycles, so their projections lie in hyperbolic components of period $p$, and by connectedness in one component $H$. There the cycle is $B_H(c)$, and $\mu_H\circ c=\mu$ on this part of the sheet, so $c\circ(\mu|_\Sigma)^{-1}$ is an inverse branch $\psi$ of $\mu_H$ on the lens. Conversely, for an inverse branch $\psi$ of $\mu_H$ on the lens, the connected set $\{(\psi(w),B_H(\psi(w)))\}$ lies in $\mu^{-1}(\Delta)$, hence in one sheet, which gives $\psi$ as above. Distinct sheets give distinct branches, by injectivity of the projection.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:charts}}{Theorem 1.3}}\label{ss:proofcharts}

Let $\rho=\rho(\delta)$ as in \eqref{eq:rho}, and $\xi$, $\Delta$ as there.

(1) By \cref{prop:sheets}, each inverse branch $\psi$ of $\mu_H$ on $\Delta\cap\D$ extends to $\Delta$ as $c\circ(\mu|_\Sigma)^{-1}$ for its sheet $\Sigma$, which is holomorphic since $c$ is a local coordinate on $Y_p$, and injective since the projection to $c$ is injective on $\mu^{-1}(\Delta)$.

(2) Distinct branches of one period come from distinct sheets, and the projection to $c$ is injective on their union.

(3) Let $\psi$ be any branch in (1) for $H$. The disk $U=D((1-\rho/4)\xi,\rho/4)$ lies in $D(\xi,\rho/2)\cap\D$, so $\psi(U)\subset H$. Koebe's distortion theorem on $\Delta$ gives $|\psi'|\ge(4/27)|\psi'(\xi)|$ on $U$. Thus $\area H\ge\int_U|\psi'|^2\,dA\ge\pi\rho^2|\psi'(\xi)|^2/729$. By the growth theorem,
\[
\diam\psi(D(\xi,\rho/2))\le4\rho|\psi'(\xi)|\le108\sqrt{\area H/\pi}.
\]
The components are pairwise disjoint, since $z^d+c$ has at most one finite attracting cycle, and they lie in $D(0,4)$ by \cref{lem:curve}, so only finitely many have area above any given positive number. This gives uniform convergence to zero as the period grows.

(4) At every $(c,B)\in Y_p$ with $\mu(c,B)\in\Delta$ we have $\mu'\ne0$ by \cref{prop:regular}, applied with $\delta/2$. \qed

\section{The multiplier chart at \texorpdfstring{$1$}{1}}\label{app:chart}
Throughout this section $d=2$, so that $P=P_c$ with $P_c(z)=z^2+c$. For satellite components the extension of \cref{thm:charts}(1) also exists about~$1$, on a disk of absolute radius (\cref{st:A.1}); \cref{thm:one,cor:BG} are proved in \cref{ss:proofone}. The proof of \cref{st:A.1} has three parts. Near multiplier~$1$ the multiplier of a cycle has nonzero derivative in $c$ (\cref{st:A.2}). This takes up most of the proof; we adapt the argument of \cref{sec:multiplier}, where the multiplier stays away from $1$, and the identity lemma (\cref{st:F42}) shows that the return, rescaled at a closest pair, tends to the identity on the whole plane once it does near~$0$. At the center of a component the other cycles of the same period are repelling by a definite amount (\cref{st:A.3}). Finally, the multiplier of the cycle that is born at the root of a satellite component extends holomorphically to the root and is a local coordinate there (\cref{st:A.4}). \Cref{st:A.2} makes the multiplier a covering without critical points over a punctured disk about $1$, \cref{st:A.4} makes its inverse single-valued with a holomorphic extension to $1$, and \cref{st:A.3} gives an omitted disk that makes the radius of univalence uniform.

\begin{theorem}\label{st:A.1}
There is an absolute number $\varkappa_1>0$ such that for every satellite component $H$ the map $\psi_H$ extends from $\mathbb D\cap D(1,\varkappa_1)$ to a univalent function on $D(1,\varkappa_1)$.
\end{theorem}

The theorem is stated for satellite components only, since for the main cardioid and for primitive components $\psi_H$ extends past~$1$ with a critical point there (see the paragraphs after \cref{thm:charts}).

\subsection{Transport along a cycle}\label{ssec:app.cusps}
We use the notation of \cref{sec:cusps}, with a cycle indexed by $k$ instead of $i$, which in this section is needed for the imaginary unit: $B=\{b_0,\dots,b_{p-1}\}$ with $P(b_k)=b_{k+1}$, spacings $s_k$ in $B$, and costs $\kappa_k$ and $\kappa_k^*$ at $b_k$. Let $B$ have exact period $p\ge2$ and multiplier $\mu\ne0$, so that $r>0$. If $L\le K$, then $s_k\le(1+K)|b_k|$ for every $k$, as in \eqref{eq:spacingmodulus}; if moreover $|\mu|\le2$, \cref{lem:transport} applies with $E=B$, $V=\{c\}$ and $S=\log2+4\log K+2C_2$, as in \cref{sec:critical}. We write $\rho_0$ and $C_4$ for its constants, which depend only on $K$, and call this \emph{transport along $B$}. In particular $|(P^l)'(b_k)|$ lies between $C_4^{-1}s_{k+l}/s_k$ and $C_4s_{k+l}/s_k$, and Koebe's distortion theorem gives $s_k|(P^l)''(b_k)|\le(4/\rho_0)|(P^l)'(b_k)|$.

\subsection{The identity lemma}\label{ssec:cy.identity}
If the return of a cycle whose multiplier tends to $1$ tends to the identity near one point of the cycle, and the two smallest moduli of points of the cycle are comparable, then it tends to the identity on the whole plane, and the same holds in the coordinates of all points of the cycle. The next lemma says this for an arbitrary sequence of cycles of quadratic polynomials. The idea is the following. Either the critical orbit, up to time $p$, is spread out at the scale of the cycle; then the inverse of the return can be continued from the small disk along every path that avoids the cycle and the critical values, and it stays close to the identity. Or there is a set of at most $2p$ points that is invariant up to one remaining point, and that point is unseen from the cycle; then the partial returns are close to rotations in the cusp charts of its complement, and in the limit they become symmetries of a domain $\Omega$ whose quotient has finite hyperbolic area. On a quotient of finite area every bounded holomorphic function is constant, and this forces $\Omega$ with its holes filled in to be the whole plane, so that the maximum principle gives convergence everywhere.

In this subsection all letters refer to the cycle $B$ of the lemma, with the notation of \cref{ssec:app.cusps}.

\needspace{8\baselineskip}
\begin{lemma}[identity lemma]\label{st:F42}
Let $B=\{b_0,\dots,b_{p-1}\}$, with $P(b_k)=b_{k+1}$ and indices modulo $p$, run through a sequence, indexed by $n=1,2,\dots$, of cycles of exact periods $p\ge2$ of quadratic polynomials $P=P_c$, where $c$ and $p$ may vary. Suppose that their multipliers $\mu$ tend to $1$ and that the ratio $L$ of the two smallest moduli of points of $B$, counted with multiplicity, is bounded. Number the cycle so that $b_0,b_j$ is a closest pair, instead of by modulus, while $r$ still denotes the smallest modulus on $B$, and put
\[
\ell=b_j-b_0,\qquad\Psi(x)=b_0+\ell x,\qquad \tilde F=\Psi^{-1}\circ P^p\circ\Psi .
\]
Suppose that $\tilde F$ tends to the identity uniformly on some disk about $0$ that does not depend on $n$. For $0\le k<p$ put $\ell_k=\ell\,(P^k)'(b_0)$ and $\Psi_k(x)=b_k+\ell_kx$. Then the following hold.
\begin{enumerate}
\item $\tilde F$ tends to the identity locally uniformly on $\C$.
\item $|\ell_k|/s_k$ tends to $1$ uniformly in $k$. The maps $\Psi_{k+l}^{-1}\circ P^{l}\circ\Psi_k$ tend to the identity locally uniformly on $\C$, uniformly in $0\le k<p$ and $1\le l\le p$. In particular, for every $R$, eventually $P^{l}$ is univalent on $D(b_k,Rs_k)$ for all these $k$ and $l$. For every $\varrho\ge1$, eventually the points of $\Psi_k^{-1}(B)$ in $D(0,\varrho)$ are the images under $\Psi_k^{-1}\circ P^k\circ\Psi$ of points of $\Psi^{-1}(B)$ in $D(0,\varrho+1)$, and their mutual distances are at least $1-o(1)$, uniformly in $k$.
\item After passing to a subsequence, the sets $\Psi_k^{-1}(B)$ converge locally to one closed discrete set $B_*$, uniformly in $k$. It contains $0$ and $1$, and its points have mutual distances at least $1$. For $a\in B_*$ let $k(a)$ be the index for which $\Psi^{-1}(b_{k(a)})$ tends to $a$. Then, along this subsequence, $\Psi^{-1}\circ P^{k(a)}\circ\Psi$ tends locally uniformly on $\C$ to $g_a(x)=a+\chi_ax$, with $|\chi_a|=1$. The maps $g_a$ commute and map $B_*$ onto itself. Either $B_*$ is an additive subgroup of $\C$, and $g_a$ is the translation by $a$; or $B_*$ is a regular polygon, and $g_a$ is the rotation about its center that takes $0$ to $a$. More generally, let $0\le k,l<p$ be indices that depend on $n$. If $\Psi_k^{-1}(b_{k+l})$ tends to $a\in B_*$, then $\Psi^{-1}(b_{l})$ tends to $a$, and $\Psi_k^{-1}\circ P^{l}\circ\Psi_k$ tends to $g_a$ locally uniformly on $\C$.
\end{enumerate}
\end{lemma}

Parts (b) and (c) are used in the proof of \cref{st:A.2}, where the cycle in the units of each of its points is compared with the cycle at $b_0$. In (b) the index $k+l$ is reduced modulo $p$, also in $\ell_{k+l}$; this changes $\ell_{k+l}$ at most by the factor $\mu$, which tends to $1$. Sets $A_n$ \emph{converge locally} to a closed set $A$ if for every $\varrho$ and every $\varepsilon>0$, eventually every point of $A_n$ in $D(0,\varrho)$ is within $\varepsilon$ of $A$ and every point of $A$ in $D(0,\varrho)$ is within $\varepsilon$ of $A_n$. The lemma allows $|\mu|<1$, and no rate for $\mu\to1$ is assumed. The hypothesis on $\tilde F$ near $0$ cannot be dropped: for the cycles of period $3$ of $P_c$ as $c$ tends to $-\frac74$, the root of the primitive component of period $3$, the multipliers tend to $1$ and $L$ stays bounded, but, after extraction, $\tilde F$ tends to a rescaling of $P_{-7/4}^3$.

We call the points of $\Psi^{-1}(B)$ the \emph{rescaled points}. Their mutual distances are at least $1$, so along a subsequence they converge locally to a closed discrete set that contains $0$ and $1$ and whose points have mutual distances at least $1$; in (c) this set is $B_*$. For $a\in B_*$ there is eventually exactly one index $k(a)$ with $|\Psi^{-1}(b_{k(a)})-a|<\frac12$.

All statements of the lemma are about convergence, so it suffices to prove them along a subsequence of an arbitrary subsequence, and we pass to subsequences without saying so.

\subsubsection*{Proof of \cref{st:F42}: set-up}
Let $K\ge1$ bound $L$. Eventually $|\mu|\le2$, and $r>0$, since $\mu\ne0$. So \eqref{eq:spacingmodulus} holds, and transport along $B$ holds with the constants $\rho_0$ and $C_4$ of \cref{ssec:app.cusps}, which depend only on $K$. Let $r_*>0$ be such that $\tilde F\to\mathrm{id}$ uniformly on $D(0,r_*)$.

The critical values of $P^p$ are $z_1,\dots,z_p$, where $z_l=P^l(0)$. We distinguish two cases, which are complementary along the sequence. Let $E\supset B$ be a finite set with at most $2p$ points and $v$ a point with
\begin{equation}\label{eq:cy.Y}
P(E)\cup\{c\}\subset E\cup\{v\} .
\end{equation}
For $b\in B$ let $\pi_b=\pi_b^E$ be the cusp chart of $\C\setminus E$ at $b$.

\emph{First case:} for every $\varepsilon>0$ there is $\varepsilon'>0$ with the following property. Eventually, whenever $E$ and $v$ satisfy \eqref{eq:cy.Y} and $\dist(b_k,E\setminus B)\ge\varepsilon s_k$ for at least one $k$, then $v\notin E$ and $v=\pi_b(t)$ for some $b\in B$ and some $|t|\le1-\varepsilon'$.

\emph{Second case:} there are $\varepsilon>0$ and, after extraction, sets $E$ and points $v$ as in \eqref{eq:cy.Y} with $\dist(b_k,E\setminus B)\ge\varepsilon s_k$ for at least one $k$, such that either $v\in E$ always, or $v\notin E$ always and for every $a<1$ eventually $v\notin\pi_b(D(0,a))$ for all $b\in B$.

If the first case fails, there are $\varepsilon>0$ and, for $\varepsilon'=1/q$ with $q=1,2,\dots$, arbitrarily large $n$ with sets $E$ and points $v$ for which the conclusion fails; a diagonal choice and one more extraction give the second case. In the second case, if $v\notin E$, then $v$ is unseen from $B$ (\cref{sec:unseen}). The first case is the conclusion of \cref{prop:obstruction}, which is proved there under $(\mathrm H_\eps)$; here it is an assumption on the sequence. We prove (a) in each case, and then (b) and (c).

\subsubsection*{The first case}
The aim is that the critical values of $\tilde F$ are separated from the rescaled points and from each other. The first case says that the conclusion of \cref{prop:obstruction} holds along the sequence in the form that \cref{rem:sequences} assumes, with $E$ in place of $B\cup T$. Eventually also $r>0$, $|\mu|\le2$ and $L\le K$, where $K$ is a bound for $L$. So, by \cref{rem:sequences}, the conclusions of \cref{lem:terminals} and \cref{prop:scaled} for $d=2$ hold eventually, with constants that depend on $K$ and the sequence. We use three of them. There is $\alpha_0\in(0,1)$ with $P^l(x)\notin B$ for $|x|<\alpha_0r$ and $0\le l\le p$. The points $z_0,\dots,z_p$ are pairwise distinct and not in $B$. There are $h_1,h_2>0$ with $|z_l-b_k|\ge h_1s_k$ for all $k$ and $|z_l-z_{l'}|\ge h_2\max(\sigma'_l,\sigma'_{l'})$ for $0\le l'<l\le p$, where $\sigma'_l=\dist(z_l,B)$.

\emph{Continuation of the inverse.} By these bounds, eventually the points $\Psi^{-1}(z_l)$, $1\le l\le p$, which are the critical values of $\tilde F$, have distance at least $h_1$ from the rescaled points, since $s_k\ge|\ell|$, and mutual distances at least $h_2h_1$, since $\sigma'_l\ge h_1|\ell|$. After extraction they converge locally to a closed discrete set $\Sigma_*$, and $B_*\cup\Sigma_*$ is closed and discrete. Let $I$ be the branch of $\tilde F^{-1}$ that fixes $0$; by transport it is defined and univalent on $D(0,\rho_0)$, and $|I(x)|\le C_4|x|$ there. Since $\tilde F\to\mathrm{id}$ on $D(0,r_*)$, we have $I\to\mathrm{id}$ uniformly on $D(0,\hat r)$ with $\hat r=\min(\rho_0,r_*/C_4)$: indeed $x=\tilde F(I(x))=I(x)+o(1)$.

Let $U=\C\setminus(B_*\cup\Sigma_*)$, fix $y\in D(0,\hat r)\cap U$, and let $\gamma$ be a path in $U$ from $y$. As in Step~3 of the proof of \cref{prop:loop}, cover $\gamma$ by a chain of disks $\Delta_1,\dots,\Delta_J$, consecutive ones overlapping, with $\Delta_1\subset D(0,\hat r)$, such that the concentric disks $2\Delta_q$ of twice the radius have closures in $U$. Eventually the rescaled points and the critical values of $\tilde F$ miss every $2\Delta_q$, so $I$ continues along the chain as a branch of $\tilde F^{-1}$ that is univalent on each $2\Delta_q$. Suppose that $I$ converges to the identity on $\Delta_q$. At a point of $\Delta_q\cap\Delta_{q+1}$ the values and the derivatives of $I$ then converge, the derivatives to $1$, so by Koebe's distortion theorem on $2\Delta_{q+1}$ the continued branches are bounded on $\Delta_{q+1}$. Every limit of them is univalent and equal to the identity on $\Delta_q\cap\Delta_{q+1}$, hence on $\Delta_{q+1}$. So $I$ converges to the identity along the chain. Near the end point of $\gamma$, the map $\tilde F$ is the inverse of a branch that converges to the identity univalently, so $\tilde F\to\mathrm{id}$ uniformly near that point. Since $U$ is connected, $\tilde F\to\mathrm{id}$ locally uniformly on $U$, and by the maximum principle on small circles about the points of $B_*\cup\Sigma_*$, locally uniformly on $\C$. This proves (a) in the first case.

\subsubsection*{The second case}
Let $E$, $v$ and $\varepsilon$ be as in the second case. Put $X=\C\setminus E$, and let $V=\varnothing$ if $v\in E$ and $V=\{v\}$ otherwise. Then \cref{lem:identities}(a) applies to $E$ and $V$. Steps~1 and~2 are those of the proof of \cref{prop:obstruction}. They use only \cref{lem:radius,lem:identities}, \eqref{eq:costbounds} and \cref{prop:invisible,prop:rotation}, which allow $\mu\to1$; the rest of that proof uses $\mu\to\xi\ne1$, and Steps~3 to~8 take its place.

\emph{Step 1: the costs vanish.} If $V=\varnothing$ the costs $\kappa_k$ of $V$ at the points $b_k$ are $0$. Otherwise $\sum_k\kappa_k\to0$ by \cref{prop:invisible}, since $v$ is unseen from $B$. So \cref{prop:rotation} applies, with $\xi=1$: for every $a<1$, eventually for all $k$ and $1\le l\le p$ there are univalent maps $\Phi_{k,l}\colon D(0,a)\to\D$ and numbers $|\zeta_{k,l}|=1$ with
\begin{equation}\label{eq:cy.rotation}
P^{l}\circ\pi_{b_k}=\pi_{b_{k+l}}\circ\Phi_{k,l}\ \text{ on }D(0,a),\qquad\sup_{|t|<a}\bigl(|\Phi_{k,l}(t)-\zeta_{k,l}t|+|\Phi'_{k,l}(t)-\zeta_{k,l}|\bigr)\to0
\end{equation}
uniformly in $k$ and $l$, and $\zeta_{k,p}=\mu/|\mu|\to1$.

\emph{Step 2: separation at every point of $B$.} Step~2 of the proof of \cref{prop:obstruction} applies with $T=E\setminus B$ and $h=\varepsilon$, using \eqref{eq:costbounds} for the costs of $B$ and $c$ and Step~1 for those of $E$ and $V$. It gives $c_6>0$, depending on $\varepsilon$ and $K$, such that eventually
\begin{equation}\label{eq:cy.separated}
\dist(b_k,E\setminus B)\ge c_6s_k\qquad\text{for all }k .
\end{equation}

\emph{Step 3: the limit domain.} After extraction, $\Psi^{-1}(E)\cup\{\infty\}$ converges in the Hausdorff metric of the sphere to a closed set $E_\infty\cup\{\infty\}$ with $E_\infty\supset B_*$. By \eqref{eq:cy.separated} and $s_k\ge|\ell|$, every point of $B_*$ is isolated in $E_\infty$. Let $\Omega$ be the component of $\C\setminus E_\infty$ that contains a punctured neighborhood of $0$, and let $\widehat\Omega$ be the union of the filled hulls of the compact subsets of $\Omega$; the filled hull of a compact set is its union with the bounded components of its complement. The set $\widehat\Omega$ is open, since it is the union of $\Omega$ and of open sets, and connected. It is simply connected: a closed curve in $\widehat\Omega$ lies in the filled hull of a compact set $\mathcal K\subset\Omega$, and every point $x\notin\widehat\Omega$ lies in the unbounded component of $\C\setminus\mathcal K$, which does not meet the curve, so the curve has winding number $0$ about $x$. Let $X'=\Psi^{-1}(X)$.

\emph{Normalized cusp charts.} For $b\in B$ with $\Psi^{-1}(b)$ bounded put $\tilde\pi_b=\Psi^{-1}\circ\pi_b$. On $D(0,u)$, where $u$ is the constant of \cref{lem:radius}, it is univalent with image in the disk of radius $\frac13$ times the spacing of $\Psi^{-1}(b)$ in $\Psi^{-1}(E)$, and $|\tilde\pi_b'(0)|=R^E_b/|\ell|\ge c_6$. On $\D^*$ it omits the values $0$ and $1$. By Montel's theorem and the maximum principle these maps form a locally bounded family on $\D$, and its limits are nonconstant. By Hurwitz's theorem every limit omits $E_\infty$ on $\D^*$.

\emph{Lifting.} For every compact set $\mathcal K\subset\Omega$ there is $a_{\mathcal K}<1$ such that eventually every point of $\mathcal K$ is $\tilde\pi_{b_0}(t)$ for some $t$ with $|t|\le a_{\mathcal K}$. Indeed, by the Koebe quarter theorem the points of a small circle about $0$ are $\tilde\pi_{b_0}(t)$ with $|t|\le u$. The hyperbolic density of $X'$ is at most $2/\dist(\cdot,\Psi^{-1}(E))$, so a path in $\Omega$ from this circle to a point of $\mathcal K$, at positive distance from $E_\infty$, has eventually bounded length $D$ in $X'$. The cusp chart is a covering $\D^*\to X$ and a local isometry for the metric $|dt|/(|t|\log(1/|t|))$, so the path lifts, and its end point satisfies $\log\log(1/|t|)\ge\log\log(1/u)-D$. The same holds for $\tilde\pi_{b_k}$ if $k=k(a)$ and $a\in B_*$ has a punctured neighborhood in $\Omega$, starting from a small circle about $a$.

\emph{Step 4: the return on $\widehat\Omega$.} Let $\mathcal K\subset\Omega$ be compact and $a_{\mathcal K}<a<1$. Every $x\in\mathcal K$ is $\tilde\pi_{b_0}(t)$ with $|t|\le a_{\mathcal K}$, and by \eqref{eq:cy.rotation} with $k=0$ and $l=p$,
\[
\tilde F(x)-x=\tilde\pi_{b_0}\bigl(\Phi_{0,p}(t)\bigr)-\tilde\pi_{b_0}(t).
\]
Since $\Phi_{0,p}(t)-t\to0$ uniformly on $D(0,a)$ and the derivatives of $\tilde\pi_{b_0}$ are bounded on compact subsets of $\D$, $\tilde F\to\mathrm{id}$ uniformly on $\mathcal K$. By the maximum principle $\tilde F\to\mathrm{id}$ uniformly on the filled hull of $\mathcal K$. So $\tilde F\to\mathrm{id}$ locally uniformly on $\widehat\Omega$. The second case does not use the hypothesis on $\tilde F$ near $0$, since the rotation for $P^p$ in \eqref{eq:cy.rotation} is $\mu/|\mu|$; so the example of period~$3$ after the statement of the lemma, where $\tilde F$ does not tend to the identity, falls in the first case, where the hypothesis enters in the continuation of the inverse. It remains to show $\widehat\Omega=\C$. For this we take the quotient of $\Omega$ by the symmetries that the partial returns produce in the limit, and compare areas.

\emph{Step 5: symmetries.} Let $B_\Omega$ be the set of points of $B_*$ that have a punctured neighborhood in $\Omega$; it contains $0$. Let $a\in B_\Omega$ and $k=k(a)$; for $a=0$, $k=0$ and we put $\Phi_{0,0}=\mathrm{id}$. On a compact set $\mathcal K\subset\Omega$, with $x=\tilde\pi_{b_0}(t)$ as in Step~4, we have $\Psi^{-1}P^k\Psi(x)=\tilde\pi_{b_k}(\Phi_{0,k}(t))$, and $\tilde\pi_{b_k}$ is locally bounded. So the maps $\Psi^{-1}\circ P^k\circ\Psi$ are locally bounded on $\Omega$; by transport they are also univalent on $D(0,\rho_0)$, with derivative at $0$ bounded from below. After extraction they converge on $\Omega\cup\{0\}$ to a nonconstant map $g_a$ with $g_a(0)=a$, univalent near $0$. On $\mathcal K$ their values lie in $\tilde\pi_{b_k}(\D^*)$, which does not meet $\Psi^{-1}(E)$, since $\Phi_{0,k}$ vanishes only at $0$. By Hurwitz's theorem $g_a$ omits $E_\infty$ on $\Omega$, and since it maps a punctured neighborhood of $0$ into $\Omega$, $g_a(\Omega)\subset\Omega$. In the same way, lifting to the chart at $b_k$, the maps $\Psi^{-1}\circ P^{p-k}\circ\Psi$ converge on $\Omega$ to a map $h_a$ into $\Omega$ with $h_a(a)=0$. The compositions $h_a\circ g_a$ and $g_a\circ h_a$ are limits of $\tilde F$, hence the identity. So $g_a$ is an automorphism of $\Omega$. By the maximum principle the convergence extends to $\widehat\Omega$. If $O$ is a bounded component of $\C\setminus\mathcal K$, then $g_a(O)$ is a bounded open set whose boundary lies in $g_a(\partial O)\subset g_a(\mathcal K)$, so $g_a(O)$ lies in the filled hull of $g_a(\mathcal K)$. Hence $g_a(\widehat\Omega)\subset\widehat\Omega$, likewise for $h_a$, and $g_a$ is an automorphism of $\widehat\Omega$.

As $B_\Omega$ is countable, we may assume that these limits exist for all $a\in B_\Omega$ along one sequence. Let $a,a'\in B_\Omega$. Since $\Psi^{-1}\circ P^{k(a)}\circ\Psi\to g_a$ near $a'$ and $\Psi^{-1}(b_{k(a')})\to a'$, the rescaled points $\Psi^{-1}(b_{k(a)+k(a')})$ converge to $a''=g_a(a')$. So $a''\in B_*$, and $a''\in B_\Omega$, because $g_a$ maps a punctured neighborhood of $a'$ in $\Omega$ onto one of $a''$. The index $k(a'')$ is congruent to $k(a)+k(a')$ modulo $p$, and since $\tilde F\to\mathrm{id}$, $g_a\circ g_{a'}=g_{a''}$. As $P^{k(a)}$ and $P^{k(a')}$ commute, $g_a\circ g_{a'}=g_{a'}\circ g_a$. The inverse $h_a$ is $g_{a^*}$ with $a^*=h_a(0)\in B_\Omega$. Hence $\mathcal G=\{g_a:a\in B_\Omega\}$ is a commutative group of automorphisms of $\Omega$ and of $\widehat\Omega$, and an element of $\mathcal G$ is determined by its value $g_a(0)=a$.

\emph{Step 6: disjoint images.} Let $\mathcal K\subset\Omega$ be compact with $g(\mathcal K)\cap\mathcal K=\varnothing$ for all $g\in\mathcal G\setminus\{\mathrm{id}\}$. We claim that eventually the sets $P^l(\Psi(\mathcal K))$, $0\le l<p$, are pairwise disjoint and $P^l$ is injective on $\Psi(\mathcal K)$. Injectivity follows from that of $\tilde F$ on $\mathcal K$, which holds eventually because $\tilde F\to\mathrm{id}$ on a neighborhood of $\mathcal K$. Suppose that $P^l(\Psi(x))=P^{l'}(\Psi(y))$ with $x,y\in\mathcal K$ and $0\le l<l'<p$, along a subsequence. Applying $P^{p-l}$ we obtain $\Psi(\tilde F(x))=P^{l'-l}(\Psi(\tilde F(y)))$, where $\tilde F(x),\tilde F(y)$ lie in a compact neighborhood $\mathcal K'\subset\Omega$ of $\mathcal K$. Write $\tilde F(y)=\tilde\pi_{b_0}(t)$ with $|t|\le a_{\mathcal K'}$; then $|t|$ is also bounded from below, since $\mathcal K'$ is at positive distance from $0$. By \eqref{eq:cy.rotation}, $\Psi(\tilde F(x))=\pi_b(\Phi_{0,l'-l}(t))$ with $b=b_{l'-l}\ne b_0$, and $\Phi_{0,l'-l}(t)$ lies in a fixed compact subset of $\D^*$, contained in $\overline D(0,a_*)$ for some $a_*<1$. By \cref{lem:normal} with $a=a_*$, $|\Psi(\tilde F(x))-b_0|\ge c(a_*)|b-b_0|$, so $|\Psi^{-1}(b)|\le|\tilde F(x)|/c(a_*)$ is bounded. After extraction $\Psi^{-1}(b)$ tends to a point $a\in B_*$ with $|a|\ge1$, and $\tilde\pi_b$ tends to a nonconstant map $\pi_*$ with $\pi_*(0)=a$ that omits $E_\infty$ on $\D^*$ and takes a value in $\mathcal K'$. Hence $\pi_*(\D^*)\subset\Omega$, and $\pi_*(\D)\setminus\{a\}$ is a punctured neighborhood of $a$ in $\Omega$. So $a\in B_\Omega\setminus\{0\}$, $k(a)=l'-l$, and in the limit $\tilde F(x)=\Psi^{-1}P^{k(a)}\Psi(\tilde F(y))$ gives points $x_*,y_*\in\mathcal K$ with $x_*=g_a(y_*)$. This contradicts the choice of $\mathcal K$.

\emph{Step 7: area.} Let $\mathcal K$ be as in Step~6. By the Gauss--Bonnet formula, the surface $X$ has hyperbolic area $2\pi(\#E-1)\le2\pi(2p-1)$. The $p$ maps $P^l$, $0\le l<p$, are injective on $\Psi(\mathcal K)$ and have disjoint images in $X$. They are almost isometric there for the hyperbolic metric of $X$, uniformly in $l$, by \eqref{eq:cy.rotation}, since the cusp charts are local isometries from the metric $|dt|/(|t|\log(1/|t|))$. Therefore the hyperbolic area of $\Psi(\mathcal K)$ in $X$ is at most $2\pi(2p-1)/p+o(1)\le4\pi+o(1)$. The hyperbolic density $\lambda_\Omega$ of $\Omega$ is at most the lower limit of the densities $\lambda_{X'}$. Indeed, at $x_0\in\Omega$ the universal coverings $\D\to X'$ that send $0$ to $x_0$ with positive derivative $2/\lambda_{X'}(x_0)$ omit the values $0$ and $1$, so they form a normal family; if $\lambda_{X'}(x_0)$ tends to a finite limit along a subsequence, a limit of the coverings is nonconstant, takes values in $\Omega$ by Hurwitz's theorem, and has derivative $2/\lim\lambda_{X'}(x_0)$ at $0$, so the Schwarz--Pick lemma gives the claim. By Fatou's lemma,
\begin{equation}\label{eq:cy.area}
\int_{\mathcal K}\lambda_\Omega^2\,dA\le4\pi .
\end{equation}

\emph{Step 8: the quotient.} Suppose that $\widehat\Omega\ne\C$. Then $\widehat\Omega$ is conformally equivalent to $\D$, and $\mathcal G$ acts on it by automorphisms. If elements $g_q\in\mathcal G$ tend to the identity, then $g_q(0)\to0$, and since $g_q(0)\in B_*$ and $B_*$ is discrete, $g_q(0)=0$ and $g_q=\mathrm{id}$ eventually. So $\mathcal G$ is discrete, and it acts properly discontinuously on $\widehat\Omega$, as every discrete group of automorphisms of the disk does. We construct a bounded holomorphic function $\mathcal F$ on $\widehat\Omega$ that is invariant under $\mathcal G$ and not constant. If some $g\in\mathcal G\setminus\{\mathrm{id}\}$ fixes a point $x_0\in\widehat\Omega$, then every element of $\mathcal G$ maps $x_0$ to a fixed point of $g$, by commutativity, and $g$ has no other fixed point in $\widehat\Omega$; so $\mathcal G$ fixes $x_0$, it is a discrete group of rotations about $x_0$ in a Riemann map $\varphi\colon\widehat\Omega\to\D$ with $\varphi(x_0)=0$, hence finite cyclic of some order $n_0$, and $\mathcal F=\varphi^{n_0}$. Otherwise all elements other than the identity are parabolic or hyperbolic in a Riemann map onto the upper half-plane $\HH$, and commuting elements have the same fixed points on the boundary. If $\mathcal G$ is trivial, $\mathcal F$ is a Riemann map. If $\mathcal G$ contains a parabolic element, we normalize it to $z\mapsto z+1$; then $\mathcal G$ consists of translations, it is generated by one translation $z\mapsto z+\tau_0$, and $\mathcal F(z)=e^{2\pi iz/\tau_0}$. Otherwise we normalize a hyperbolic element to $z\mapsto\beta z$; then $\mathcal G$ consists of maps $z\mapsto\beta'z$, it is generated by one of them with $\beta_0>1$, and $\mathcal F(z)=\exp(2\pi i\log z/\log\beta_0)$, which is bounded on $\HH$.

The restriction of $\mathcal F$ to $\Omega$ is not constant. Let $\Omega'$ be $\Omega$ without the fixed point $x_0$ of the elliptic case. Then $\mathcal G$ acts freely and properly discontinuously on $\Omega'$ by isometries of $\lambda_\Omega$, and $S=\Omega'/\mathcal G$ is a Riemann surface with the metric induced by $\lambda_\Omega$. Its area is at most $4\pi$. Indeed, fix $\delta>0$, let $\mathcal R\subset S$ be compact, cover it by finitely many closed disks $\Delta_1,\dots,\Delta_M$ that are evenly covered, and choose compact sets $\mathcal R_q\subset\mathcal R\cap\Delta_q\setminus(\Delta_1\cup\dots\cup\Delta_{q-1})$ whose union has area at least $\area(\mathcal R)-\delta$. Let $\mathcal K$ be the union of the images of the sets $\mathcal R_q$ under one inverse branch of the projection over each $\Delta_q$. If $g(x)=y$ with $x,y\in\mathcal K$ and $g\in\mathcal G$, then $x$ and $y$ lie over the same set $\mathcal R_q$ and in the same branch, so $x=y$ and $g=\mathrm{id}$. So \eqref{eq:cy.area} applies to $\mathcal K$, and $\area(\mathcal R)\le4\pi+\delta$. Let $\delta$ decrease to $0$.

Let $S_1$ be $\Omega$ with the metric $\lambda_\Omega$ in the elliptic case, where $\mathcal G$ is finite and $\Omega$ has area at most $4\pi n_0$, and $S$ in the other case. In both cases it is a complete Riemannian surface of finite area, since $\lambda_\Omega$ is complete and the projection $\Omega'\to S$ is a Riemannian covering, and $\mathcal F$ induces a bounded holomorphic function on it that is not constant. This is impossible. Indeed, let $h$ be the real or the imaginary part of this function, a bounded harmonic function. Fix $x_1\in S_1$, let $d_1$ be the distance from $x_1$, and for $T>0$ let $\phi_T=\min(1,\max(0,2-d_1/T))$. It is Lipschitz with $|\nabla\phi_T|\le1/T$, equal to $1$ on the ball of radius $T$, and it has compact support by completeness. Since $h$ is harmonic, $\int\langle\nabla(\phi_T^2h),\nabla h\rangle\,dA=0$, and the Cauchy--Schwarz inequality gives
\[
\int\phi_T^2|\nabla h|^2\,dA\le4\int h^2|\nabla\phi_T|^2\,dA\le\frac{4\sup h^2\,\area(S_1)}{T^2} .
\]
As $T\to\infty$, $\nabla h=0$. So $\mathcal F$ is constant on $\Omega$, a contradiction. Hence $\widehat\Omega=\C$, and $\tilde F\to\mathrm{id}$ locally uniformly on $\C$. This proves (a) in the second case.

\subsubsection*{Proof of (b) and (c)}
For $0\le k\le p$ put $T_k=\Psi_k^{-1}\circ P^k\circ\Psi$, with $\ell_p=\ell\mu$ and $\Psi_p(x)=b_0+\ell_px$. Then $T_k(0)=0$, $T_k'(0)=1$, and $\tilde F=(\Psi^{-1}\circ P^{p-k}\circ\Psi_k)\circ T_k$. Let $\varrho\ge1$. By (a), $\tilde F$ is eventually injective on $D(0,\varrho)$, and then so are the maps $T_k$ for all $k\le p$. By Koebe's growth theorem applied to $x\mapsto T_k(\varrho x)/\varrho$ we have $|T_k(x)-x|\le24|x|^2/\varrho$ for $|x|\le\varrho/2$. As $\varrho$ is arbitrary,
\begin{equation}\label{eq:cy.T}
T_k\to\mathrm{id}\qquad\text{locally uniformly on $\C$, uniformly in }k\le p .
\end{equation}
The map $P^k$ permutes $B$. If $|x|<\varrho+1$ and $\Psi_k(T_k(x))=b\in B$, then $P^{p-k}(b)=\Psi(\tilde F(x))$ is a point of $B$ near $\Psi(x)$ with the same image $b$ under $P^k$, and by the injectivity of $P^k$ on $\Psi(D(0,\varrho+2))$ it is $\Psi(x)$. Since $T_k(D(0,\varrho+1))\supset D(0,\varrho)$ eventually, it follows that the points of $\Psi_k^{-1}(B)$ in $D(0,\varrho)$ are the images under $T_k$ of rescaled points in $D(0,\varrho+1)$. Distinct rescaled points have distance at least $1$, and $T_k=\mathrm{id}+o(1)$ on $D(0,\varrho+1)$ by \eqref{eq:cy.T}. So distinct points of $\Psi_k^{-1}(B)$ in $D(0,\varrho)$ have distance at least $1-o(1)$, and the sets $\Psi_k^{-1}(B)$ converge locally to $B_*$, uniformly in $k$. Moreover $\Psi_k^{-1}(b_{k+j})=T_k(1)\to1$, since $b_{k+j}=P^k(\Psi(1))$. Hence $s_k/|\ell_k|=\dist(0,\Psi_k^{-1}(B)\setminus\{0\})\to1$ uniformly in $k$.

Let $0\le k<p$ and $1\le l\le p$. If $k+l<p$, then $\Psi_{k+l}^{-1}P^{l}\Psi_k=T_{k+l}\circ T_k^{-1}$, and if $k+l\ge p$, then $\Psi_{k+l-p}^{-1}P^{l}\Psi_k=T_{k+l-p}\circ \tilde F\circ T_k^{-1}$, where $T_k^{-1}$ is the inverse of $T_k$ on large disks. By \eqref{eq:cy.T} and (a) these maps tend to the identity locally uniformly, uniformly in $k$ and $l$. Since $s_k\le2|\ell_k|$ eventually, $P^{l}$ is univalent on $D(b_k,Rs_k)$ as soon as these maps are univalent on $D(0,2R)$. This proves (b).

For (c), the convergence of $\Psi_k^{-1}(B)$ was shown above. Let $a\in B_*$, $k=k(a)$, and $\varrho>|a|+1$. The point $b_0$ lies within $(\varrho+o(1))|\ell_k|$ of $b_k$, since $|b_0-b_k|=|\ell||\Psi^{-1}(b_k)|$ and $|\ell|\le s_k=(1+o(1))|\ell_k|$, and $b_j$ lies within $(\varrho+1+o(1))|\ell_k|$ of $b_k$. In $\Psi_k(D(0,\varrho+2))$ distinct points of $B$ have distance at least $(1-o(1))|\ell_k|$, as shown above. Hence $|\ell|=|b_j-b_0|\ge(1-o(1))|\ell_k|$, and $|\ell_k/\ell|\to1$. As $\Psi^{-1}\circ P^k\circ\Psi=\Psi^{-1}(b_k)+(\ell_k/\ell)\,T_k$, after extraction this map tends to $g_a(x)=a+\chi_ax$ with $\chi_a=\lim\ell_k/\ell$. In the same way $P^{p-k}$ maps $b_k$ to $b_0$, so $|\ell_{p-k}/\ell|\to1$ and $|b_{p-k}-b_0|\le(2\varrho+o(1))|\ell|$; the rescaled point $\Psi^{-1}(b_{p-k})$ tends, after extraction, to a point $a^*\in B_*$ with $k(a^*)=p-k$, and $g_a\circ g_{a^*}=\lim \tilde F=\mathrm{id}$. We take all these limits along one sequence, since $B_*$ is countable. If $a'\in B_*$, then $g_a(a')=\lim\Psi^{-1}(b_{k+k(a')})$ is a limit of rescaled points, so $g_a(B_*)\subset B_*$, and with $g_{a^*}=g_a^{-1}$ we get $g_a(B_*)=B_*$. As $P^k$ and $P^{k(a')}$ commute, $g_a\circ g_{a'}=g_{a'}\circ g_a$.

Evaluating $g_a\circ g_b=g_b\circ g_a$ at $0$ gives $a+\chi_ab=b+\chi_ba$, that is,
\[
a(1-\chi_b)=b(1-\chi_a)\qquad(a,b\in B_*).
\]
If all $\chi_a$ are $1$, all $g_a$ are translations. Otherwise fix $b$ with $\chi_b\ne1$ and put $x_0=b/(1-\chi_b)$; then $a=x_0(1-\chi_a)$ for all $a$, that is, $g_a(x)=x_0+\chi_a(x-x_0)$ is the rotation about $x_0$ that takes $0$ to $a$. Since $B_*=\{g_a(0):a\in B_*\}$, in the rotation case $B_*$ lies on the circle $|x-x_0|=|x_0|$; being discrete, it is finite, and the group $\{g_a\}$ is a finite group of rotations acting simply transitively on $B_*$, so $B_*$ is a regular polygon. In the translation case $B_*$ is a group under addition that contains $1$, so it is infinite. So $g_a$ is the translation by $a$ if $B_*$ is infinite, and the rotation about the center of the polygon $B_*$ that takes $0$ to $a$ if $B_*$ is finite; for $B_*=\{0,1\}$ the two maps are $g_0(x)=x$ and $g_1(x)=1-x$. In both cases $g_a$ is determined by $B_*$ and $a$. So every subsequence has a further subsequence along which $\Psi^{-1}P^{k(a)}\Psi$ tends to the same map, and no further extraction is needed.

Finally let $k,l$ be as in the last statement of (c), with $\Psi_k^{-1}(b_{k+l})\to a$. Let $\varrho>|a|+2$. Eventually $T_k$ is injective on $D(0,\varrho+2)$ and its image contains $D(0,\varrho)$, so $\Psi_k^{-1}(b_{k+l})=T_k(x)$ with $|x|<\varrho+1$. Then $P^k(\Psi(x))=b_{k+l}$, and $P^{p-k}(b_{k+l})=b_{l}$ is $P^p(\Psi(x))=\Psi(\tilde F(x))$, a point of $B$ near $\Psi(x)$ with the same image under $P^k$; as before, $\Psi(x)=b_{l}$. So $\Psi^{-1}(b_{l})=x=T_k^{-1}(\Psi_k^{-1}(b_{k+l}))\to a$, and $l=k(a)$ eventually. Moreover
\[
\Psi_k^{-1}\circ P^{l}\circ\Psi_k=T_k\circ\bigl(\Psi^{-1}\circ P^{l}\circ\Psi\bigr)\circ T_k^{-1}
\]
on large disks, and this tends to $g_a$ by \eqref{eq:cy.T}.
\qed

\needspace{8\baselineskip}
\subsection{The derivative of the multiplier near \texorpdfstring{$1$}{1}}\label{ssec:chart:stationary}

\begin{proposition}\label{st:A.2}
There is an absolute number $\eta_0\in(0,1)$ such that, if a cycle of $P_c$ has multiplier $\mu$ with $0<|\mu-1|<\eta_0$, then $d\mu/dc\ne0$ at $c$, where $\mu$ is continued holomorphically in $c$ with the cycle.
\end{proposition}

For a fixed point $b$ we have $c=b-b^2$ and $\mu=2b$, so $d\mu/dc=2/(1-\mu)\ne0$. Suppose that the proposition is false. Then there is a sequence, indexed by $n$, of parameters $c$ and of cycles $B$ of exact periods $p\ge2$ with $\mu\ne1$, $\mu\to1$ and $d\mu/dc=0$. We fix such a sequence and replace it by subsequences without further notice. Limits are along the sequence, and $C$, $c_7$ and $c_8$ are positive constants that do not depend on $n$.

The proof follows that of \cref{prop:regular}. Since $d\mu/dc=0$, Levin's differential of the cycle is invariant, and the mass it creates is at most $2\pi|\mu-1|$. If $L\to\infty$, we adapt the argument of the case $L\to\infty$ in \cref{sec:multiplier} to the differential $(1-\mu)Q$. If $L$ is bounded, the return in units of a closest pair tends to the identity near $0$, and then on the whole plane by \cref{st:F42}; here the proof leaves that of \cref{prop:loop}, whose contradiction is a limit return with derivative $\xi\ne1$ at $0$. The new steps show that the displacement of the return, divided by $\mu-1$, converges to an entire function $v$ with $v^2Q_*=1$ for the limit $Q_*$ of the rescaled differentials. This leaves two pairs $(v,Q_*)$, and the argument principle on a polygon through points of the cycle excludes both.

\subsubsection*{Notation and the quadratic differential}
We use the notation of \cref{ssec:app.cusps} for $B$, with $P(b_k)=b_{k+1}$ and indices modulo $p$, and put $\tau=\mu-1$. Since $\mu\ne0$, the points of $B$ are different from $0$.

Let $Q=Q_B$ be Levin's differential of the cycle $B$ (\cref{lem:levin}), whose simple coefficients are $a_k=(P^p)''(b_k)/(\mu(1-\mu))$ by \eqref{eq:simplecoeff}. Because $d\mu/dc=0$, \cref{lem:levin}(c) with $W=\emptyset$ and $\beta_B=1$ gives $P_*Q=Q$ and $Q(z)=O(|z|^{-3})$ at infinity. By \cref{lem:defect} the function $\vartheta=P_*|Q|-|Q|$ is nonnegative and its integral over $\mathbb C$ is $2\pi\log|\mu|$. In particular
\begin{equation}\label{eq:chart:mass}
0\le\log|\mu|\le|\mu|-1\le|\tau| .
\end{equation}
Let $V$ be a compact set without points of $B$, let $1\le m\le p$, and let $I$ be a branch of $P^{-m}$ on a neighborhood of $V$ whose nodes of depth less than $m$ cover every point of $\mathbb C$ at most $\nu$ times. Then \cref{lem:tree,lem:defect} give
\begin{equation}\label{eq:chart:tree}
\int_V\bigl(|I^*Q|+|Q-I^*Q|-|Q|\bigr)\,dA\le2\pi\nu\log|\mu| .
\end{equation}
\subsubsection*{The two smallest moduli are comparable}
Suppose that $L\to\infty$ along a subsequence. The argument is that of the case $L\to\infty$ in \cref{sec:multiplier}, with two changes. Since $|1-\mu|$ is not bounded from below, \eqref{eq:simplecoeff} bounds the simple coefficients of $Q$ only after multiplication by $1-\mu$, so we use $(1-\mu)Q$, whose double coefficients tend to~$0$; its limit then has at most a simple pole at~$0$, and at the second zero of the limit return, which is simple since $d=2$, the pull-back still has a pole. Number $B$ so that $|b_0|=r$, and let $r_k$ be the lengths of \cref{prop:isolatedreturns}, which applies with $\xi=1$. By its parts (a), (c) and (d), for every $\varrho\ge1$ the disks $D(b_k,\varrho r_k)$ are eventually pairwise disjoint; the maps $x\mapsto(P^p(b_k+r_kx)-b_k)/r_k$ are locally bounded uniformly in $k$, and their limits are polynomials $g$ of degree $2$ with $g(0)=0$ and $g'(0)=1$; and there is $c_7>0$ such that for every $k$ the branch of $P^{-p}$ that fixes $b_k$ is defined on $D(b_k,c_7r_k)$, and its nodes of depth $i<p$ lie in the disks $D(b_{k-i},r_{k-i})$. Let $r_{k_0}$ be the smallest of the lengths and put $\Lambda(x)=b_{k_0}+r_{k_0}x$. We consider the differential $(1-\mu)\Lambda^*Q$. Its double coefficients are $1-\mu$. Its simple coefficients are $r_{k_0}(P^p)''(b_k)/\mu$; they are $O(r_{k_0}/r_k)=O(1)$, and the one at $0$ tends to $g''(0)\ne0$, where $g$ is the limit that belongs to $k=k_0$. The other points of $\Lambda^{-1}(B)$ tend to infinity. So, by \cref{lem:packing}, after division by suitable numbers $N\ge1$, the differentials converge on $\mathbb C\setminus\{0\}$ to a function $Q_*$ that is either a nonzero polynomial of degree at most one or has a simple pole at $0$ and no other pole.

So the branch of $P^{-p}$ that fixes $b_{k_0}$ is defined on $\Lambda(D(0,c_7))$, and its nodes of depth less than $p$ are pairwise disjoint. The differential $(1-\mu)Q$ is that of \cref{lem:levin}(c) with $\beta_B=1-\mu$, and by \cref{lem:defect} its density has integral $2\pi|1-\mu|\log|\mu|\to0$. Let $I$ be the branch of $g^{-1}$ near $0$ with $I(0)=0$, the limit of these branches in the coordinate $x$. By \cref{lem:tree}, with $\nu=1$, and \cref{lem:invariance}, $I^*Q_*=\gamma Q_*$ near $0$ for a constant $\gamma\in[0,1]$, and comparison of the leading terms at $0$ gives $\gamma=1$, since $I'(0)=1$. Therefore $g^*Q_*=Q_*$ near $0$, and hence on $\mathbb C$. If $Q_*$ is a polynomial of degree $m\le1$, then $g^*Q_*$ has degree $2m+2>m$. If $Q_*$ has a simple pole at $0$, consider the zero $x_1\ne0$ of $g$. It is simple, so $g^*Q_*$ has a pole at $x_1$, where $Q_*$ is regular. Both cases are impossible, and so $L$ is bounded.

\subsubsection*{The return near a closest pair}
So $L$ is bounded, and transport along $B$ holds with constants that do not depend on $n$ (\cref{ssec:app.cusps}). From now on we number $B$ so that $b_0,b_j$ is a closest pair, and we use $\ell$, $\Psi$, $\tilde F$ and the rescaled points as in \cref{st:F42} and after it. Thus $\tilde F$ fixes $0$ and $1$, and after extraction the rescaled points converge locally to a closed discrete set $B_*$ that contains $0$ and $1$.

The simple coefficients of $\Psi^*Q$ are the numbers $\ell a_k$. They are controlled by the one at $0$. Indeed, differentiating $P^p\circ P^k=P^k\circ P^p$ twice at $b_0$ we obtain
\begin{equation}\label{eq:chart:simple}
a_k=\frac1{(P^k)'(b_0)}\Bigl(a_0-\frac{(P^k)''(b_0)}{(P^k)'(b_0)}\Bigr).
\end{equation}
By transport along $B$ and since $s_k\ge s_0=|\ell|$, the modulus of $(P^k)'(b_0)$ is bounded from below and that of $\ell(P^k)''(b_0)/(P^k)'(b_0)$ from above. So $|\ell a_k|\le C(1+|\ell a_0|)$ for all $k$. We divide $\Psi^*Q$ by $\max(1,|\ell a_0|)$ and apply \cref{lem:packing}: the rescaled points have mutual distances at least $1$, the coefficients of the double poles have modulus at most $1$, the simple coefficients are bounded, and at $0$ one of the two has modulus $1$. There are numbers $N\ge1$ such that, after extraction,
\begin{equation}\label{eq:chart:limitQ}
N^{-1}\Psi^*Q\to Q_*
\end{equation}
locally uniformly on $\mathbb C\setminus B_*$, where $Q_*$ is meromorphic on $\mathbb C$, does not vanish identically, and has order at least $-2$ at $0$. If $\max(1,|\ell a_0|)$ is bounded and $N\to\infty$, then $Q_*$ is a polynomial of degree at most one.

By transport along $B$ the branches of $\tilde F^{-1}$ that fix $0$ converge, after extraction, on a disk about $0$ to a univalent function $I$ with $I(0)=0$ and $I'(0)=1$, and their nodes of depth less than $p$ are pairwise disjoint. As in the case $L\to\infty$, \cref{lem:tree,lem:invariance} give $I^*Q_*=Q_*$ near $0$. Suppose that $I(x)=x+\gamma x^{q+1}+O(x^{q+2})$ with $\gamma\ne0$ and $q\ge1$, and let $n_0\ge-2$ be the order of $Q_*$ at $0$. Then $I^*Q_*/Q_*=1+(n_0+2q+2)\gamma x^q+O(x^{q+1})$, and $n_0+2q+2>0$. So $I$ is the identity, and $\tilde F$ converges to the identity near $0$.

\subsubsection*{The return on the whole plane}
The sequence now satisfies the hypotheses of \cref{st:F42}, with the same $B$, $\ell$, $\Psi$ and $\tilde F$, if the disk about $0$ is taken a little smaller than the one on which the branches of $\tilde F^{-1}$ converge. We pass to a further subsequence of the one in \eqref{eq:chart:limitQ}, along which the conclusions of that lemma hold. Its set $B_*$ is the limit of the rescaled points found above. By \cref{st:F42}(a),
\begin{equation}\label{eq:chart:id}
\tilde F\to\mathrm{id}\qquad\text{locally uniformly on }\mathbb C .
\end{equation}

\subsubsection*{All points of the cycle}
We now compare the cycle at $b_k$, in its own units, with the cycle at $b_0$. For $0\le k\le p$ let $\ell_k=\ell\,(P^k)'(b_0)$, $\Psi_k(x)=b_k+\ell_kx$ and $T_k=\Psi_k^{-1}\circ P^k\circ\Psi$ be as in \cref{st:F42} and its proof, so that $T_k(0)=0$, $T_k'(0)=1$ and $T_p=\mu^{-1}\tilde F$. By \eqref{eq:cy.T}, $T_k\to\mathrm{id}$ locally uniformly on $\C$, uniformly in $k\le p$. By \cref{st:F42}(b), for every $\varrho\ge1$ the points of $\Psi_k^{-1}(B)$ in $D(0,\varrho)$ are eventually the images under $T_k$ of rescaled points, and distinct ones have distance at least $1-o(1)$, uniformly in $k$. As $\Psi(1)=b_j$, we have $b_{k+j}=P^k(b_j)=\Psi_k(T_k(1))$, and so
\begin{equation}\label{eq:chart:edge}
(b_{k+j}-b_k)/\ell_k\to1\qquad\text{uniformly in }k .
\end{equation}
Since no two points of $B$ are closer than $|\ell|$, this gives $|\ell_k|\ge(1-o(1))|\ell|$ uniformly in $k$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:chart:shift}
Let $\varrho\ge1$ and $\varepsilon>0$. Eventually the following holds. If $0<k<p$ and $P^k$ maps some point of $\Psi(\overline{D(0,\varrho)})$ into this set, then $\bigl||\ell_k/\ell|-1\bigr|<\varepsilon$ and $|\Psi^{-1}(b_k)|\le2\varrho+1$. Every point of $\mathbb C$ lies in at most $\#(B_*\cap\overline{D(0,2\varrho+3)})$ of the sets $P^k(\Psi(\overline{D(0,\varrho)}))$ with $0\le k<p$.
\end{lemma}

\begin{proof}
Let $P^k(\Psi(x))=\Psi(y)$ with $|x|,|y|\le\varrho$. Then $\Psi(y)=\Psi_k(T_k(x))$ has distance at most $(\varrho+o(1))|\ell_k|$ from $b_k$ and at most $\varrho|\ell|$ from $b_0$. As $|\ell|\le(1+o(1))|\ell_k|$, the two points $b_0,b_j$ lie in $\Psi_k(D(0,2\varrho+2))$. There distinct points of $B$ have distance at least $(1-o(1))|\ell_k|$. So $|\ell|\ge(1-o(1))|\ell_k|$, which proves the first assertion, and the second follows.

Let $z$ lie in several of the sets, let $k_0$ be the smallest index that occurs and $k$ another one, and write $z=P^{k_0}(\Psi(y))=P^k(\Psi(x))$. Application of $P^{p-k_0}$ gives $\Psi(\tilde F(y))=P^{k-k_0}(\Psi(\tilde F(x)))$. By the first part, with $\varrho+1/2$ in place of $\varrho$, the rescaled point $\Psi^{-1}(b_{k-k_0})$ lies in $\overline{D(0,2\varrho+2)}$, and it is different from $0$. Different indices $k$ give different rescaled points. Hence the number of indices is at most the number of rescaled points in this disk, counting $0$ for $k_0$, and eventually this is at most the number of points of $B_*$ in $\overline{D(0,2\varrho+3)}$.
\end{proof}

For $a\in B_*$ let $k(a)$ be the index of \cref{st:F42}(c), for which $\Psi^{-1}(b_{k(a)})$ tends to $a$. By that lemma $\Psi^{-1}\circ P^{k(a)}\circ\Psi$ converges locally uniformly on $\mathbb C$ to
\[
g_a(x)=a+\chi_ax,\qquad |\chi_a|=1 .
\]
These maps commute and map $B_*$ onto itself. They are the translations by the points of $B_*$ if $B_*$ is infinite, and the rotations of the regular polygon $B_*$ about its center if $B_*$ is finite. So they form a commutative group $\mathcal G$ of isometries of the plane that preserve $B_*$, and $g_a(0)=a$. No element $g_a$ other than the identity fixes a point of $B_*$. Indeed, if $g_a(a')=a'$, then $g_{a'}(a)=g_{a'}g_a(0)=g_ag_{a'}(0)=a'=g_{a'}(0)$, hence $a=0$.

\subsubsection*{The first-order displacement}
We prove that after extraction
\begin{equation}\label{eq:chart:v}
\frac{\tilde F(x)-x}\tau\to v(x)\qquad\text{locally uniformly on }\mathbb C
\end{equation}
with an entire function $v$ such that $v(a)=0$ and $v'(a)=1$ for all $a\in B_*$, and that the numbers $N$ in \eqref{eq:chart:limitQ} are bounded.

Let $\mathcal A=\{\varrho_1\le|x|\le\varrho_2\}$ be an annulus without points of $B_*$ and zeros of $Q_*$; here $\varrho_2$ can be taken arbitrarily large. Let $I$ now denote the inverse of $\tilde F$ on a large disk, $I(x)=x+u(x)$, and let
\[
\zeta=\frac{I^*\Psi^*Q}{\Psi^*Q}-1 .
\]
By \eqref{eq:chart:id} and \eqref{eq:chart:limitQ}, $u\to0$ locally uniformly and $\zeta\to0$ uniformly on $\mathcal A$. We apply \eqref{eq:chart:tree} to $\Psi(\mathcal A)$ and the branch of $P^{-p}$ that corresponds to $I$. Its node of depth $0$ is $\Psi(\mathcal A)$, and the others of depth less than $p$ lie in the sets of \cref{lem:chart:shift} with $k\ge1$ and a slightly larger radius. So the number $\nu$ is bounded. Moreover, $|\Psi^*Q|/N$ lies between positive constants on $\mathcal A$. Since $|1+\zeta|=1+\operatorname{Re}\zeta+O(|\zeta|^2)$, we get
\begin{equation}\label{eq:chart:phase}
\int_{\mathcal A}(|\zeta|+\operatorname{Re}\zeta)\,dA\le\frac{C\log|\mu|}N+o(1)\int_{\mathcal A}|\zeta|\,dA .
\end{equation}
Let $\sigma$ be the larger of $|\tau|$ and the mean of $|\zeta|$ over $\mathcal A$. In the interior of $\mathcal A$ the functions $\zeta/\sigma$ are locally bounded, and after extraction they converge to a holomorphic function $\zeta_*$.

\emph{The displacement is $O(\sigma)$.} Let $\varrho=(\varrho_1+\varrho_2)/2$ and let $\varepsilon$ be the maximum of $|u|$ on $|x|=\varrho$. By Taylor's formula, with $Q_N=N^{-1}\Psi^*Q$,
\begin{equation}\label{eq:chart:taylor}
2u'Q_N+uQ_N'=\zeta Q_N+O\bigl((|u|+|u'|)^2\bigr)
\end{equation}
on compact subsets of the interior of $\mathcal A$. In particular $|u'|\le C(\sigma+\varepsilon)$ on $|x|=\varrho$. Suppose that $\varepsilon/\sigma$ is unbounded. After extraction it tends to infinity, and by the maximum principle $u/\varepsilon$ is bounded by $1$ on $D(0,\varrho)$ and has bounded derivative there. So $u/\varepsilon$ converges uniformly on the closed disk to a function $v_0$ with $\max|v_0|=1$. We have $v_0(0)=0$ and $v_0'(0)=\lim(\mu^{-1}-1)/\varepsilon=0$. By \eqref{eq:chart:taylor} the limit satisfies $2v_0'Q_*+v_0Q_*'=0$ for $\varrho_1<|x|<\varrho$. Hence $v_0^2Q_*$ is constant there, and on the whole disk by continuation. It vanishes at $0$, where $v_0^2$ has a zero of order at least $4$ and $Q_*$ at most a double pole. So $v_0=0$, a contradiction. Thus $u/\sigma$ is bounded on $D(0,\varrho)$. After extraction it converges locally uniformly to a function $v_1$ with
\begin{equation}\label{eq:chart:first}
2v_1'Q_*+v_1Q_*'=\zeta_*Q_*\quad(\varrho_1<|x|<\varrho),\qquad v_1(0)=0,\qquad v_1'(0)=-\lim\frac\tau\sigma .
\end{equation}

\emph{The size of $\sigma$.} Suppose that $\sigma/|\tau|$ is unbounded; after extraction it tends to infinity. Then $\sigma$ is the mean of $|\zeta|$, and $\log|\mu|=o(\sigma)$ by \eqref{eq:chart:mass}. From \eqref{eq:chart:phase} we see that $|\zeta_*|+\operatorname{Re}\zeta_*=0$, so $\zeta_*$ is a real constant, and that the mean of $\operatorname{Re}\zeta/\sigma$ over $\mathcal A$ tends to $-1$. The mean of a holomorphic function over a circle $|x|=s$ in $\mathcal A$ is its constant Laurent coefficient and does not depend on $s$. Therefore $\zeta_*=-1$. The equation \eqref{eq:chart:first} continues to the disk $D(0,\varrho)$, and now $v_1'(0)=0$. If $n_0$ is the order of $Q_*$ at $0$, then the left side has order at least $n_0+1$ at $0$ and the right side has order $n_0$. This is impossible. Hence $\sigma=O(|\tau|)$.

So $u=O(|\tau|)$ on $D(0,\varrho)$. Here $\varrho$ is arbitrarily large, and \eqref{eq:chart:v} follows after extraction. Recall that $a_k$ is the simple coefficient of $Q$ at $b_k$. If $x_k$ is the rescaled point near $a\in B_*$, then $\tilde F(x_k)=x_k$ and $\tilde F'(x_k)=\mu$, and this gives $v(a)=0$ and $v'(a)=1$. Moreover
\begin{equation}\label{eq:chart:residue}
\ell a_k=\frac{\tilde F''(x_k)}{\mu(1-\mu)}\to-v''(a) ,
\end{equation}
and in particular $\ell a_0$ is bounded.

\emph{The numbers $N$ are bounded.} Otherwise, after extraction, $N\to\infty$. By the remark after \eqref{eq:chart:limitQ} and since $\ell a_0$ is bounded, $Q_*$ is a nonzero polynomial of degree at most one. After extraction the functions $\zeta/\tau$ converge in the interior of $\mathcal A$. The limit takes values in a fixed half-line, by \eqref{eq:chart:phase} and $\log|\mu|/N=o(|\tau|)$, which holds by \eqref{eq:chart:mass} since $N\to\infty$, and so it is a constant $-\gamma$. Since $u/\tau\to-v$, we get $2v'Q_*+vQ_*'=\gamma Q_*$ on $\mathbb C$. If $Q_*$ is constant, then $v$ is affine. If $Q_*$ is a multiple of $x-x_0$, then the coefficient of $(x-x_0)^k$ in $v$, multiplied by $2k+1$, is $\gamma$ for $k=1$ and $0$ otherwise, and again $v$ is affine. But $v(0)=v(1)=0$ and $v'(0)=1$. This contradiction shows that $N$ is bounded.

From now on we take $N=1$ in \eqref{eq:chart:limitQ} and write $Q_*$ for the corresponding limit of $\Psi^*Q$. At $a\in B_*$ its principal part is $(x-a)^{-2}-v''(a)(x-a)^{-1}$ by \eqref{eq:chart:residue}, and it has no other poles.

\subsubsection*{The set of rescaled points in the limit}
The maps $P^{k(a)}$ and $P^p$ commute. Dividing this relation by $\tau$ in the coordinate $x$ and passing to the limit we obtain
\begin{equation}\label{eq:chart:equi}
v(g_a(x))=\chi_av(x)\qquad(a\in B_*).
\end{equation}
Suppose that all $g_a$ are translations. Then $B_*$ is a discrete subgroup of $\mathbb C$. If it had two independent periods, $v$ would be bounded by \eqref{eq:chart:equi}, hence constant. So it is generated by one element, and as it contains $1$ and its points have distance at least $1$, it is $\mathbb Z$. If some $g_a$ is not a translation, it is a rotation about a point $x_0$. All elements of $\mathcal G$ commute with it and fix $x_0$, so $B_*$ lies on a circle and is finite. Thus either $B_*=\mathbb Z$ and $v$ has period $1$, or $B_*$ is finite.

\subsubsection*{The product of $v^2$ and the differential}
Put $\mathcal S=2v'Q_*+vQ_*'$. The principal parts just found and $v(x)=(x-a)+v''(a)(x-a)^2/2+\cdots$ show that the poles at $a\in B_*$ cancel, so $\mathcal S$ is entire. Our aim is to prove $\mathcal S=0$. This suffices, since $(v^2Q_*)'=v\mathcal S$ and $v^2Q_*$ equals $1$ at $0$. After extraction $\tau/|\tau|$ converges to a number $\theta$ with $|\theta|=1$. Define
\[
\mathcal E=|\mathcal S|-\operatorname{Re}\Bigl(\theta\mathcal S\,\frac{\overline{Q_*}}{|Q_*|}\Bigr)\ge0
\]
outside the poles and zeros of $Q_*$. Let $V\subset\overline{D(0,\varrho)}$ be compact without such points. On $V$ we have $\zeta/|\tau|\to-\theta\mathcal S/Q_*$. We divide \eqref{eq:chart:tree} for $\Psi(V)$ by $|\tau|$ and let the sequence tend to its limit. With \eqref{eq:chart:mass} and \cref{lem:chart:shift}, and letting $V$ exhaust the disk, we get
\begin{equation}\label{eq:chart:defect}
\int_{D(0,\varrho)}\mathcal E\,dA\le2\pi\,\#\bigl(B_*\cap\overline{D(0,2\varrho+5)}\bigr)\qquad(\varrho\ge1).
\end{equation}
The right side is bounded if $B_*$ is finite, and $O(\varrho)$ if $B_*=\mathbb Z$.

\emph{The case of finite $B_*$.} Here $Q_*$ is the sum of its principal parts and of a polynomial of degree at most one, by \cref{lem:packing}. So $Q_*(x)$ is asymptotic to a nonzero multiple of $x^m$ at infinity, with an integer $m\le1$. On a large circle $|x|=s$ the unimodular factor $\overline{Q_*}/|Q_*|$ differs by $O(1/s)$ from a constant times $(x/|x|)^{-m}$. Let $\mathcal M(s)$ and $\mathcal E(s)$ be the means of $|\mathcal S|$ and $\mathcal E$ over the circle and $\gamma_m$ the coefficient of $x^m$ in $\mathcal S$, which is $0$ if $m<0$. Then
\[
(1-O(1/s))\mathcal M(s)\le\mathcal E(s)+|\gamma_m|s^m .
\]
Since $\mathcal E$ is integrable over $\mathbb C$, there are arbitrarily large $s$ with $\mathcal E(s)\le1/s$. If $m<0$, then $\mathcal M(s)\to0$ along these $s$ and $\mathcal S=0$. Let $m\ge0$. Cauchy's estimates give that $\mathcal S$ is a polynomial of degree at most $m$. As $(v^2Q_*)'=v\mathcal S$, on every ray from $0$, far from $0$,
\[
\bigl(v\sqrt{Q_*}\bigr)'=\frac{\mathcal S}{2\sqrt{Q_*}}=O(|x|^{m/2}) .
\]
Integration gives $v=O(|x|)$, so $v$ is affine, which contradicts $v(0)=v(1)=0$ and $v'(0)=1$. Hence $m<0$ and $\mathcal S=0$.

\emph{The case $B_*=\mathbb Z$.} The function $v$ has period $1$, so all the numbers $v''(a)$ are equal, and \cref{lem:packing} gives
\[
Q_*(x)=\frac{\pi^2}{\sin^2\pi x}+r_1\pi\cot\pi x+r_2x+r_3
\]
with complex constants $r_1,r_2,r_3$. Suppose that $r_2\ne0$. For integers $j$ we have $\mathcal S(x+j)=\mathcal S(x)+2r_2jv'(x)$. Hence $\mathcal E(x+j)/j$ tends, as $j\to+\infty$, to $2|r_2|$ times $|v'|-\operatorname{Re}(\theta v')$, uniformly on compact sets without integers. Since $v'$ is not constant, the limit is bounded from below by a positive constant on some closed disk of radius less than $1/2$. The integral of $\mathcal E$ over the translate of this disk by $j$ is then at least $c_8j$ for large $j$, and the sum over $j\le\varrho$ contradicts the bound $O(\varrho)$ in \eqref{eq:chart:defect}. So $r_2=0$.

Now $Q_*$, $\mathcal S$ and $\mathcal E$ have period $1$, and \eqref{eq:chart:defect} shows that $\mathcal E$ is integrable over the strip $0\le\operatorname{Re}x\le1$. Consider the upper end and let $w=e^{2\pi ix}$. There $Q_*$ is a nonzero multiple of $w^h(1+O(|w|))$ with an integer $h\ge0$, since $Q_*$ has a finite limit. Let $\sum_k\gamma_kw^k$ be the Laurent series of $\mathcal S$ in $0<|w|<1$. Taking means over horizontal segments of length $1$, that is, over circles $|w|=s$, we find as before
\[
(1-O(s))\mathcal M(s)\le\mathcal E(s)+|\gamma_h|s^h .
\]
There are arbitrarily small $s$ with $\mathcal E(s)$ arbitrarily small. For these, $|\gamma_{-k}|s^{-k}\le\mathcal M(s)$ shows that $\gamma_{-k}=0$ for all $k>0$, and if $h>0$ also $\gamma_0=0$. The same holds at the lower end with $w^{-1}$ in place of $w$. Thus $\mathcal S$ is bounded, hence constant, and it is $0$ if $Q_*$ tends to $0$ at one of the ends. If $Q_*$ has a nonzero limit at the upper end, then near this end $\sqrt{Q_*}$ has period $1$ and $(v\sqrt{Q_*})'=\mathcal S/(2\sqrt{Q_*})$. The integral of the left side over a period is $0$ and that of the right side tends to $\mathcal S/(2\sqrt{Q_*(+i\infty)})$. So $\mathcal S=0$ in this case too.

So $(v^2Q_*)'=v\mathcal S=0$. At $0$ the product $v^2Q_*$ equals $1$. Therefore
\begin{equation}\label{eq:chart:vQ}
v^2Q_*=1 .
\end{equation}

\subsubsection*{The two possible displacements}
By \eqref{eq:chart:vQ} every zero of $v$ is a pole of $Q_*$ and belongs to $B_*$. If $B_*$ were finite, some $g_a$ would be a rotation about a point $x_0$ with $\chi_a\ne1$. Then $v(x_0)=0$ by \eqref{eq:chart:equi}, and $x_0$ would be a point of $B_*$ fixed by $g_a\ne\mathrm{id}$, which the paragraph after \cref{lem:chart:shift} excludes. So $B_*=\mathbb Z$. With $w=e^{2\pi ix}$ we have
\[
\frac{\pi^2}{\sin^2\pi x}=\frac{-4\pi^2w}{(w-1)^2},\qquad \pi\cot\pi x=\pi i\,\frac{w+1}{w-1},
\]
so $(w-1)^2Q_*$ is a polynomial in $w$ of degree at most $2$. It has no zeros in $\mathbb C\setminus\{0\}$, since $v$ is entire, and equals $-4\pi^2$ at $w=1$. Thus it is $-4\pi^2w^h$ with $h\in\{0,1,2\}$. For $h=1$ we would have $v=\pm\sin(\pi x)/\pi$, which does not have period $1$. There remain
\begin{align}
v_+&=\frac{w-1}{2\pi i},&Q_+&=\frac{-4\pi^2}{(w-1)^2},\label{eq:chart:plus}\\
v_-&=\frac{1-w^{-1}}{2\pi i},&Q_-&=\frac{-4\pi^2w^2}{(w-1)^2}.\label{eq:chart:minus}
\end{align}
The map $(v,Q_*)\mapsto(-v(-x),Q_*(-x))$, under which $w$ becomes $w^{-1}$, exchanges them: $-v_\pm(-x)=v_\mp(x)$ and $Q_\pm(-x)=Q_\mp(x)$.

\subsubsection*{A polygon through points of the cycle}
To exclude the two remaining cases we join every $b_k$ to $b_{k+j}$ by a segment and apply the argument principle on a polygon built from these segments: to $Q$ in the case \eqref{eq:chart:plus}, and to $P^p(z)-z$ in the case \eqref{eq:chart:minus}. First we extend the limits to all points of the cycle. From \eqref{eq:cy.T} and \eqref{eq:chart:v}, since $\Psi_k^{-1}\circ P^p\circ\Psi_k=T_k\circ \tilde F\circ T_k^{-1}$, we get
\begin{equation}\label{eq:chart:allv}
\frac{P^p(b_k+\ell_kx)-b_k-\ell_kx}{\tau\,\ell_k}\to v(x)
\end{equation}
locally uniformly on $\mathbb C$ and uniformly in $k$. Similarly
\begin{equation}\label{eq:chart:allQ}
\ell_k^2\,Q(b_k+\ell_kx)\to Q_*(x)
\end{equation}
locally uniformly on $\mathbb C\setminus\mathbb Z$ and uniformly in $k$. To prove this, let $V\subset\mathbb C\setminus\mathbb Z$ be a closed disk and let $I$ be the branch of $P^{-p}$ on $\Psi(V)$ that is close to the identity. Its nodes are the sets $V_k=P^k(I(\Psi(V)))$, $0\le k\le p$. The set $V_k$ is the node of depth $p-k$, and $J_k=P^k\circ I$ is the branch of $P^{-(p-k)}$ onto it; in the notation of the proof of \cref{lem:tree}, with $m=p$, they are $U_{p-k}$ and $J_{p-k}$. Let $M_k$ be the integral of $|Q|$ over $V_k$. Summing \eqref{eq:nodebelow} along $I$ from depth $p-k$ to depth $p$, and applying \eqref{eq:alongbranch} to the branch $J_k$, with $m=p-k$, we get, with the bounded number $\nu$ of \cref{lem:chart:shift},
\[
M_0\le M_k+2\pi\nu\log|\mu|,\qquad
\int_{\Psi(V)}|Q-J_k^*Q|\,dA\le M_p-M_k+2\pi\nu\log|\mu| .
\]
Both $M_0$ and $M_p$ converge to the integral of $|Q_*|$ over $V$. So the second integral tends to $0$ uniformly in $k$. In the coordinates $\Psi$ and $\Psi_k$ the map $J_k$ is the composition of $T_k$ and the inverse of $\tilde F$ and converges to the identity uniformly in $k$. By the mean value property, convergence in the mean gives \eqref{eq:chart:allQ} on smaller disks.

Let $e_k=b_{k+j}-b_k$. By \eqref{eq:chart:edge}, $e_k/\ell_k\to1$ uniformly in $k$. In the coordinate $\Psi_k^{-1}$ the points of $B$ converge to $\mathbb Z$, uniformly in $k$, and $b_{k+mj}$ is the one near $m$ for every fixed integer $m$; this follows from the case $k=0$, where $g_1(x)=x+1$, and from \eqref{eq:cy.T}. The segments $[b_k,b_{k+j}]$ form closed polygons, whose numbers of edges tend to infinity. We claim that eventually two such segments have at most a common endpoint, that this happens only for consecutive segments, and that therefore the polygons are simple and pairwise disjoint. Suppose that $[b_k,b_{k+j}]$ and $[b_{k'},b_{k'+j}]$ intersect and that the first one is not the shorter. In the coordinate $\Psi_k^{-1}$ both lie in $D(0,4)$, so $k'=k+mj$ with $|m|\le3$, and the segments are close to $[0,1]$ and $[m,m+1]$. This proves the claim.

Choose a polygon $\mathcal P$ such that no other polygon lies in its interior. Then the interior contains no points of $B$, because every point of $B$ is a vertex of one of the polygons. After extraction, $\mathcal P$ is positively oriented by the direction from $b_k$ to $b_{k+j}$ or by the direction from $b_k$ to $b_{k-j}$. In the second case put $j'=p-j$, $\omega=\Psi^{-1}(b_{j'})$ and $\ell_k'=\omega\ell_k$. The pair $b_0,b_{j'}$ need not be a closest pair, and we do not apply \cref{st:F42} to it; we only change the coordinate. By the previous paragraph, with $k=0$ and $m=-1$, $\omega\to-1$, and with $m=-1$, $(b_{k+j'}-b_k)/\ell_k'=\omega^{-1}\Psi_k^{-1}(b_{k+j'})\to1$ uniformly in $k$. Since $b_k+\ell_k'x=\Psi_k(\omega x)$, the previous paragraph, \eqref{eq:chart:allv} and \eqref{eq:chart:allQ} continue to hold with $j'$ and $\ell_k'$ in place of $j$ and $\ell_k$ and with the limits $-v(-x)$ and $Q_*(-x)$, which are again given by \eqref{eq:chart:plus} or by \eqref{eq:chart:minus}. We write $j$, $e_k$, $\ell_k$, $\Psi_k$, $v$ and $Q_*$ again for the new quantities. So we may assume that $\mathcal P$ is positively oriented by the direction from $b_k$ to $b_{k+j}$, with $v$ and $Q_*$ given by \eqref{eq:chart:plus} or by \eqref{eq:chart:minus}; we do not know which. On $\mathcal P$ itself the limits give no control, since its vertices are the poles of $Q$ and the zeros of $P^p(z)-z$. So we move each vertex $b_k$ to $b_k+ie_k$, into $\mathcal P$ by the length of its edge and away from the points of $B$. Let $\mathcal P'$ be the closed polygon with the vertices
\[
b_k'=b_k+i\,e_k ,
\]
where $b_k$ runs through the vertices of $\mathcal P$ in the same order. In the coordinate $\Psi_k^{-1}$ its edge from $b_k'$ to $b_{k+j}'$ is close to the segment from $i$ to $1+i$, uniformly in $k$. As in the previous paragraph, it follows that $\mathcal P'$ is simple and disjoint from $\mathcal P$ and from $B$. The segment from the midpoint of an edge of $\mathcal P$ to the midpoint of the corresponding edge of $\mathcal P'$ starts on the left of the edge and does not meet $\mathcal P$ again, so $\mathcal P'$ lies in the interior of $\mathcal P$, and there are no points of $B$ in the interior of $\mathcal P'$. Put $e_k'=b_{k+j}'-b_k'$. The exterior angles of $\mathcal P$ are the arguments of $e_{k+j}/e_k$ in $(-\pi,\pi)$. They are $o(1)$ uniformly in $k$, and their sum is $2\pi$. Since $e_k'/e_k\to1$ uniformly, the exterior angles of $\mathcal P'$ have the same sum, and $\mathcal P'$ is positively oriented.

On the edge of $\mathcal P'$ from $b_k'$ we use the coordinate $x=\Psi_k^{-1}(z)$, which is close to the segment $[i,1+i]$, so that $|w|=e^{-2\pi\operatorname{Im}x}$ is close to $e^{-2\pi}<0.0019$, and eventually $|w|<1/500$.

\emph{The case \eqref{eq:chart:plus}.} By \eqref{eq:chart:allQ}, on this edge $e_k^2Q(z)/(-4\pi^2)$ is close to $(1-w)^{-2}$ and has an argument of modulus less than $1/100$. At the vertex $b_{k+j}'$ the corresponding functions for the edges from $b_k'$ and from $b_{k+j}'$ differ by the factor $(e_{k+j}/e_k)^2$. Adding over all edges we see that the argument of $Q$ changes along $\mathcal P'$ by $-2$ times the sum of the exterior angles of $\mathcal P$, that is, by $-4\pi$. By the argument principle $Q$ has poles in the interior of $\mathcal P'$. But its poles are the points of $B$, a contradiction.

\emph{The case \eqref{eq:chart:minus}.} On this edge, by \eqref{eq:chart:allv}, the quotient $(P^p(z)-z)/(\tau\ell_k)$ is close to $v_-(x)=-(2\pi i)^{-1}e^{-2\pi ix}(1-w)$. The real part of $x$ increases from $o(1)$ to $1+o(1)$, so the argument of $P^p(z)-z$ changes along the edge by $-2\pi+O(1/100)$. Hence its total change along $\mathcal P'$ is negative. Since $P^p(z)-z$ is a polynomial without zeros on $\mathcal P'$, this contradicts the argument principle.

Both cases are impossible, and \cref{st:A.2} is proved.

\subsection{Inverse lifts that are close to the identity}\label{ssec:orbit:agree}
The next two subsections bound the multipliers of cycles from below by an area argument for inverse lifts of iterates of $P$, in the complement of a finite critical orbit, as \cref{st:A.3} needs, or of an early part of an escaping one, which our paper on unbounded denominators~\cite{JasSat} uses.

Let $P=P_c$, and let $X\subset\C$ be a domain with a hyperbolic metric such that $c\notin X$ and $P^{-1}(X)$ is a proper subset of $X$. Then $P^j\colon P^{-j}(X)\to X$ is a covering for every $j\ge1$. Let $\pi\colon\D\to X$ be a universal covering. An \emph{inverse lift of order $j$} is a holomorphic map $I\colon\D\to\D$ with $P^j\circ\pi\circ I=\pi$. If $P^j(\pi(y))=\pi(x)$, then there is exactly one inverse lift of order $j$ with $I(x)=y$. The composition of two inverse lifts is an inverse lift, and the orders are added. If $g$ is a deck transformation, then $gIg^{-1}$ is an inverse lift of the same order as $I$. For $j\ge1$ the image of $\pi\circ I$ lies in $P^{-j}(X)\ne X$, so $I$ is not an automorphism, and by the Schwarz lemma it has at most one fixed point.

We put $e(z)=e^{2\pi iz}$ for $z\in\C$ and write $\HH$ for the upper half-plane. We write $\lambda_X|dz|$ for the hyperbolic metric of $X$, of curvature $-1$, and $d_X$ for its distance, and likewise for $\D$, where $d_\D(0,u)=\log\frac{1+|u|}{1-|u|}$; $D_\D(x,r)$ is the disk of radius $r$ about $x$ in the metric $d_\D$. For a holomorphic function $h$ on $\D$ with $\operatorname{Re}h\ge0$ the Schwarz--Pick theorem gives the Harnack inequalities $|h(u)|\le\frac{1+|u|}{1-|u|}|h(0)|$ and $\operatorname{Re}h(u)\ge\frac{1-|u|}{1+|u|}\operatorname{Re}h(0)$. Let $g$ be a deck transformation of $\pi$ other than the identity. If $g$ is parabolic and is written as the translation $z\mapsto z+s$ of $\HH$, then $\sinh\frac12d_\D(u,gu)=|s|/(2\operatorname{Im}z)$ at the point $u$ with coordinate $z$. If $g$ is hyperbolic with translation length $l_g$, then this number is $\sinh(l_g/2)$ times the hyperbolic cosine of the distance of $u$ from the axis. In both cases it changes at most by the factor $e^{d_\D(u,u')}$ between two points $u$ and $u'$. At a puncture $w$ of $X$ we also use the upper half-plane model. Let $\eta\in\partial\D$ be the fixed point of a parabolic deck transformation that belongs to a small loop around $w$, and let $A$ be a M\"obius map of $\D$ onto $\HH$ with $A(\eta)=\infty$ in which the stabilizer of $\eta$ consists of the translations by integers. Then $\pi\circ A^{-1}=\pi_w\circ e$ for a suitable choice of the cusp chart $\pi_w$, and the \emph{cusp height} of a point $u\in\D$ at $\eta$ is $\operatorname{Im}A(u)$.

\needspace{5\baselineskip}
\begin{lemma}\label{st:or.agree}
Let $I$ and $I'$ be inverse lifts of the same order $j\ge1$.
\begin{enumerate}
\item Let $0<\theta\le1$, and let $x\in\D$ be a point that every deck transformation other than the identity moves by at least $\theta$. If $I$ and $I'$ move every point of $D_\D(x,\theta/4)$ by at most $\theta/10$, then $I=I'$.
\item Suppose that $I$ has a fixed point $v$, and let $\Sigma\subset\D$ be a union of geodesic segments that start at $v$. Suppose that
\begin{equation}\label{eq:orbit:small}
\begin{aligned}
&\text{every deck transformation other than the identity moves $v$ by more than $\tfrac1{10}$,}\\
&\text{and $I$ moves every point at distance at most $1$ from $\Sigma$ by at most $\tfrac1{200}$.}
\end{aligned}
\end{equation}
Then every deck transformation other than the identity moves every point of $\Sigma$ by at least $\frac1{10}$. If $I'$, $v'$ and $\Sigma'$ have the same properties and $g$ is a deck transformation such that $g\Sigma$ meets $\Sigma'$, then $gv=v'$.
\end{enumerate}
\end{lemma}

Part (b), applied to $I'=I$ and $\Sigma'=\Sigma$, shows that $\pi$ is injective on $\Sigma$. If $\pi(v)\ne\pi(v')$, then it shows that $\pi(\Sigma)$ and $\pi(\Sigma')$ are disjoint.

\begin{proof}
(a) Let $y\in D_\D(x,\theta/8)$. If $z$ is on the boundary of $D_\D(x,\theta/4)$, then the geodesic from $z$ to $I(z)$ is shorter than $\theta/8$ and does not contain $y$. So the curve $I(\partial D_\D(x,\theta/4))$ winds around $y$ once, and $I(z)=y$ has exactly one solution $z=q(y)$ in $D_\D(x,\theta/4)$. The same holds for $I'$, with a solution $q'(y)$. Now $\pi(q(y))=P^j(\pi(I(q(y))))=P^j(\pi(y))=\pi(q'(y))$. The map $\pi$ is injective on $D_\D(x,\theta/4)$, because two points of this disk over the same point differ by a deck transformation that moves $x$ by less than $\theta/2$. Hence $q=q'$, the maps $I$ and $I'$ agree on an open set, and $I=I'$.

(b) The smallest distance by which deck transformations other than the identity move a point is a continuous function of the point. If the first claim is false, then on one of the segments there is a first point $x$, counted from $v$, at which this function has the value $\frac1{10}$. Let $g$ be a deck transformation that moves $x$ by this amount. If $y\in D_\D(x,\frac1{10})$, then $d_\D(g^{-1}y,x)=d_\D(y,gx)\le\frac15$, so both $I$ and $gIg^{-1}$ move $y$ by at most $\frac1{200}$. By (a) with $\theta=\frac1{10}$ they are equal. But they fix the different points $v$ and $gv$, a contradiction.

For the second claim let $x\in g\Sigma\cap\Sigma'$. The maps $gIg^{-1}$ and $I'$ move the points of $D_\D(x,\frac1{10})$ by at most $\frac1{200}$, and $x$ is moved by at least $\frac1{10}$ by every deck transformation other than the identity. By (a) the two maps are equal, so their fixed points $gv$ and $v'$ are equal.
\end{proof}

\subsection{Cycles whose multiplier has a power close to one}\label{ssec:orbit:area}
For a complex number $\mu\ne0$ let
\[
\Delta(\mu)=\inf_{h\ge1}|1-\mu^{-h}|,
\]
where $h$ runs over the positive integers. If $\Delta(\mu)$ is small for the multiplier $\mu$ of a repelling cycle, then an inverse branch of some iterate that fixes a point of the cycle is close to the identity on a large part of the disk. By \cref{st:or.agree} this part embeds, and if the critical orbit is finite there is not much room for it.

\needspace{6\baselineskip}
\begin{lemma}\label{st:or.area}
There are absolute constants $\varepsilon_A\in(0,\frac12)$ and $C_A$ with the following properties.
\begin{enumerate}
\item Let the critical orbit $\mathcal O=\{z_j:j\ge0\}$ of $P_c$ be finite. Then every cycle with nonzero multiplier is repelling, and $l/\Delta(\mu)\le C_A\#\mathcal O$ for every cycle of period $l$ with multiplier $\mu\ne0$ and $\Delta(\mu)<\varepsilon_A$.
\item Let $|c|\le3$, suppose that the critical orbit is unbounded, and let $N$ be the first index with $|z_N|\ge10^4$. Then every cycle is repelling, and $l/\Delta(\mu)\le C_AN$ for every cycle of period $l$ with multiplier $\mu$ and $\Delta(\mu)<\varepsilon_A$.
\item In the situation of \textup{(a)} let $\mathcal Z$ be a cycle that is disjoint from $\mathcal O$, with multiplier $\mu$, and let $|1-\mu^{-h}|<\varepsilon_A$ for some $h\ge1$. In the universal covering of $\C\setminus\mathcal O$ every deck transformation other than the identity moves each point over $\mathcal Z$ by more than $\frac12$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $c=0$, then $\mathcal O=\{0\}$, and the cycles other than $\mathcal O$ have multipliers $2^l$ with $\Delta(2^l)\ge\frac12$, so there is nothing to prove in (a) and (c). Let $c\ne0$.

\emph{The inverse lifts.} In (a) and (c) let $X=\C\setminus\mathcal O$. Then $\#\mathcal O\ge2$, $c\notin X$, and $P^{-1}(X)\subset X$ since $P(\mathcal O)\subset\mathcal O$. The set $P^{-1}(\mathcal O)$ has $2\#\mathcal O-1>\#\mathcal O$ points, because only $c$ has a single preimage, so $P^{-1}(X)\ne X$. Let $\mathcal Z$ be a cycle in $X$ with period $l$ and multiplier $\mu$, let $h\ge1$, and let $I$ be the inverse lift of order $hl$ that fixes a point $v$ over $\mathcal Z$. Its derivative at $v$ is $\mu^{-h}$, and $I$ is not an automorphism, so $|\mu|>1$. In a disk coordinate $u$ with $v=0$ let
\[
V(u)=1-\frac{I(u)}u,\qquad V(0)=1-\mu^{-h}.
\]
Then $\operatorname{Re}V>0$. We suppose that $\varepsilon=|1-\mu^{-h}|<\varepsilon_A$, with an $\varepsilon_A$ that is chosen at the end.

\emph{Proof of \textup{(c)}.} Let $2s$ be the smallest distance between two different points over $\mathcal Z$, let $v$ and $v'$ be two points at this distance, and suppose that $2s\le\frac12$. Let $x$ be the midpoint of the segment between them. Every deck transformation $g\ne1$ moves $v$ by at least $2s$. Since $\sinh\frac12d_\D(x,gx)$ and $\sinh\frac12d_\D(v,gv)$ differ at most by the factor $e^s$ (\cref{ssec:orbit:agree}), $g$ moves $x$ by at least $2\arsinh(e^{-s}\sinh s)\ge s$. In the coordinate $u$ with $v=0$ the disk $D_\D(x,s)$ is contained in $\{|u|\le s\}$. There $|V|\le2\varepsilon$ by the Harnack inequalities of \cref{ssec:orbit:agree}, so $I$ moves the points of $D_\D(x,s)$ by at most $C\varepsilon_As$. The same is true for the inverse lift $I'$ of order $hl$ that fixes $v'$. If $\varepsilon_A$ is small, then $I=I'$ by \cref{st:or.agree}(a) with $\theta=s$, which is impossible because the fixed points are different. Hence $2s>\frac12$, and (c) follows since $gv$ is a point over $\mathcal Z$.

\emph{Proof of \textup{(a)} for a cycle $\mathcal Z$ that is disjoint from $\mathcal O$.} Let $\Delta=\Delta(\mu)<\varepsilon_A$, and choose $h$ with $|1-\mu^{-h}|=\Delta$. This is possible since $\Delta<1$ and $\mu^{-h}\to0$. Let $A_0\ge1$ be an absolute constant, to be chosen large, and suppose that $2A_0\varepsilon_A\le\frac12$. In the coordinate $u$ above consider the set
\[
S_v=\{u:A_0\Delta\le1-|u|\le2A_0\Delta,\ |V(u)|\le16\Delta\} .
\]
It contains at least half of every circle about $0$ in the annulus. Indeed $\sqrt V$ is holomorphic with $\operatorname{Re}\sqrt V\ge\sqrt{|V|/2}$, and the mean of $\operatorname{Re}\sqrt V$ over the circle is at most $\sqrt\Delta$, whereas $\operatorname{Re}\sqrt V>\sqrt{8\Delta}$ outside $S_v$. So the hyperbolic area of $S_v$ is at least $1/(CA_0\Delta)$. Let $\Sigma_v$ be the union of the radii $[0,u]$ with $u\in S_v$.

Let $u\in S_v$, and let $u'$ be a point at distance at most $1$ from a point $u''$ of $[0,u]$. The Schwarz--Pick theorem for maps into the right half-plane gives
\begin{equation}\label{eq:orbit:growth}
|V(u')|\le e^{d_\D(u',u)}|V(u)|\le e\,\frac{2(1-|u''|)}{1-|u|}\cdot16\Delta\le\frac C{A_0}(1-|u'|).
\end{equation}
Thus $|I(u')-u'|\le\frac C{A_0}(1-|u'|)$, and for large $A_0$ the map $I$ moves every point at distance at most $1$ from $\Sigma_v$ by at most $\frac1{200}$. By (c) the condition \eqref{eq:orbit:small} is satisfied. The choice of $A_0$ and then of $\varepsilon_A$ does not depend on the cycle. By \cref{st:or.agree}(b) the map $\pi$ is injective on $S_v\subset\Sigma_v$, and the sets $\pi(S_v)$ are disjoint for the $l$ points of $\mathcal Z$, where one point $v$ is taken over each of them. The area of $X$ is $2\pi(\#\mathcal O-1)$, so $l/(CA_0\Delta)\le2\pi\#\mathcal O$.

\emph{Proof of \textup{(a)} for a cycle $\mathcal Z\subset\mathcal O$.} Let $w\in\mathcal Z$, let $\pi_w$ be the cusp chart at $w$ of the plane punctured at $\mathcal O$, and consider $\pi(z)=\pi_w(e(z))$ on $\HH$. First let $h\ge1$ be arbitrary. Since $P^{hl}$ has local degree one at $w$, its local inverse that fixes $w$ takes a small loop around $w$ to such a loop. So $\pi_w$ lifts through the covering $P^{hl}\colon P^{-hl}(X)\to X$, and the lift, whose values lie in $X$, lifts through $\pi_w$. We get a holomorphic map of the punctured disk into itself that extends to $0$ with the value $0$ and the derivative $\mu^{-h}$. It vanishes only at $0$, and it is not a rotation because the image of $\pi_w$ is not contained in $P^{-hl}(X)$. Hence $|\mu|>1$, and the map has the form $t\mapsto te^{-V(t)}$ with a holomorphic function $V$ on $\D$, $\operatorname{Re}V>0$. Now let $\Delta=\Delta(\mu)<\varepsilon_A$ and choose $h$ with $|1-\mu^{-h}|=\Delta$. For small $\varepsilon_A$ we can take $V$ with $|V(0)|\le2\Delta$. On $\HH$ we obtain the inverse lift
\[
\hat I(z)=z+\frac i{2\pi}V(e(z)),\qquad\operatorname{Im}\hat I(z)>\operatorname{Im}z .
\]

Since the cusp charts are univalent with disjoint images on a disk of absolute radius, by \cref{lem:radius}(b), there is an absolute $Y_1$ such that the sets $\{\operatorname{Im}z>Y_1\}$ for the different points of $\mathcal O$ project injectively modulo $z\mapsto z+1$ and to disjoint sets. So a deck transformation that does not fix $\infty$ moves each point of cusp height $e\cdot Y_1$ (\cref{ssec:orbit:agree}) by at least $2$, where $e$ is Euler's number. The translations $z\mapsto z+r$, $r\in\mathbb Z\setminus\{0\}$, move each point of cusp height at most $e\cdot Y_1$ by more than $\theta_0=\min(\frac12,\arsinh(1/(2e\cdot Y_1)))$. Let
\[
S_w=\{z\in\HH:A_0\Delta\le\operatorname{Im}z\le2A_0\Delta,\ |V(e(z))|\le32\Delta\}.
\]
As before, $S_w$ contains at least half of every horizontal segment of length $1$ in this strip, and its area modulo $z\mapsto z+1$ is at least $1/(4A_0\Delta)$. For $z\in S_w$, $s\ge0$ and $d_\HH(z',z+is)\le1$ we get as in \eqref{eq:orbit:growth}
\[
|V(e(z'))|\le e\,\frac{\operatorname{Im}z+s}{\operatorname{Im}z}\cdot32\Delta\le\frac C{A_0}\operatorname{Im}z' .
\]
So if $A_0$ is large, $\hat I$ moves the points at distance at most $1$ from the vertical line above $z$ by at most $\theta_0/20$. Now go down on this line from the cusp height $e\cdot Y_1$ to $z$. Suppose that on the way there is a first point $x$ that some deck transformation $g\ne1$ moves only by $\theta_0$. Then $g\infty\ne\infty$. By \cref{st:or.agree}(a) the maps $\hat I$ and $g\hat Ig^{-1}$ are equal, as in the proof of part (b) of that lemma. So $\hat I$ raises the cusp height at both ends $\infty$ and $g\infty$. This is impossible, since in a half-plane in which these ends are $\infty$ and $0$ the two cusp heights are multiples of $\operatorname{Im}z$ and $\operatorname{Im}z/|z|^2$, and their product attains its maximum at the points of the geodesic that joins the ends. Therefore every deck transformation $g\ne1$ moves the points of $S_w$ by at least $\theta_0$. We compare the sets $S_w$ in the disk. For $w\in\mathcal Z$ let $\eta_w\in\partial\D$ and $A_w$ be the point and the M\"obius map of \cref{ssec:orbit:agree} for the puncture $w$, so that $\pi\circ A_w^{-1}=\pi_w\circ e$, and let $I_w=A_w^{-1}\circ\hat I\circ A_w$ for the map $\hat I$ of $w$. These are inverse lifts of the same order $hl$, and $I_w$ raises the cusp height at $\eta_w$. Let $x\in A_w^{-1}(S_w)$ and $x'\in A_{w'}^{-1}(S_{w'})$ have the same projection, so that $x'=gx$ for a deck transformation $g$. Then $gI_wg^{-1}$ and $I_{w'}$ move every point at distance at most $1$ from $x'$ by at most $\theta_0/20$, and every deck transformation other than the identity moves $x'$ by at least $\theta_0$; so $gI_wg^{-1}=I_{w'}$ by \cref{st:or.agree}(a). This map raises the cusp heights at $g\eta_w$ and at $\eta_{w'}$, so $g\eta_w=\eta_{w'}$ by the comparison just made. Points of $\partial\D$ fixed by the parabolic deck transformations of small loops around different punctures are not equivalent under deck transformations, so $w=w'$, and $g$ fixes $\eta_w$: in the coordinate $A_w$ it is a translation by an integer. Hence the projections of the $l$ sets $S_w$ are injective modulo $z\mapsto z+1$ and pairwise disjoint, and $l/(4A_0\Delta)\le2\pi\#\mathcal O$.

\emph{Proof of \textup{(b)}.} Let $R=|z_N|/2$ and $X=\{|z|<R\}\setminus\{z_1,\dots,z_{N-1}\}$. Since $|z_{j+1}|\le|z_j|^2+3$, we have $N\ge4$ and $5000\le R\le10^8$. The points $z_j$ are different from each other. If $P(z)\in X$, then $|z|\le\sqrt{R+3}<R/4$, and $z$ is none of the points $z_1,\dots,z_{N-1}$, as their images are not in $X$. So $P^{-1}(X)\subset X\cap D(0,R/4)$, and $c\notin X$. If $|z|\ge3$, then $|P(z)|\ge|z|^2-3\ge2|z|$, so all cycles lie in $D(0,3)$, and they lie in $X$. The definition of $I$, $V$, $S_v$ and $\Sigma_v$ and the proofs of (c) and of the first case of (a) apply without change to a cycle in $X$, except for the area. The points of $\pi(S_v)$ are moved by at most $\frac1{200}$ into $P^{-1}(X)$, and the distance between the circles of radii $R/4$ and $R/2$ in $X$ is at least their distance in $D(0,R)$, which is $\log\frac95$. Hence $\pi(S_v)\subset D(0,R/2)$, and it remains to show that the area of $X\cap D(0,R/2)$ is at most $CN$.

Let $X'=\C\setminus\{z_1,\dots,z_{N-1}\}$, a surface of area $2\pi(N-2)$. We have $|z_{N-1}|^2\ge2R-3$ and $|z_{N-2}|^2\le|z_{N-1}|+3$, and $|z_{N-1}|\le\sqrt{2R+3}<R/4$ since $|z_N|=2R$. These place $z_{N-2}$ and $z_{N-1}$ in $D(0,R/4)$, at distance at least $\sqrt R/4$ from each other. So in the plane without $z_{N-2}$ and $z_{N-1}$, whose metric is smaller than that of $X'$, the circles of radii $R/2$ and $R$ are at distance at least an absolute constant $c_9>0$, since $R\le10^8$. Therefore the disk of radius $c_9$ about a point of $X\cap D(0,R/2)$ in the metric of $X'$ lies in $X$, and by the Schwarz lemma $\lambda_X\le C\lambda_{X'}$ at this point. The area in question is at most $C^2\cdot2\pi N$.
\end{proof}

For every $c$ let $G_c(z)=\lim_{j\to\infty}2^{-j}\log\max(1,|P_c^j(z)|)$ be the escape potential of $P_c$. Shifting the index gives $G_c\circ P_c=2G_c$ for every $c$. A \emph{positive image} of $0$ is a point $P_c^j(0)$ with $j\ge1$.

\needspace{4\baselineskip}
\begin{corollary}\label{st:C.orbit}
There is an absolute constant $a>0$ with the following property. Let $|c|\le3$, let $k\ge1$ be an integer, and let $\mu\ne0$ be the multiplier of a cycle of $P_c$ of exact period $l$. Suppose that $G_c(c)\ge2^{-kl}$, or that $0$ has at most $kl$ positive images. Then
\[
\log|\mu|\ge\frac a{k^2} .
\]
In the first case, moreover, the first index $N$ with $|P_c^N(0)|\ge10^4$ satisfies $G_c(P_c^{N-1}(0))<16$.
\end{corollary}

The last assertion is a step of the proof; our paper on unbounded denominators~\cite{JasSat} uses it.

\begin{proof}
Let $P=P_c$, $z_j=P^j(0)$ and $\Delta=\Delta(\mu)$. In the first case the critical orbit is unbounded, and in the second it is finite, so the cycle is repelling by \cref{st:or.area}(a),(b), and $\varepsilon=\log|\mu|>0$. We first show that $\Delta\ge\gamma_0/k$ with $\gamma_0=\min(\varepsilon_A,1/(6C_A))$. This is clear if $\Delta\ge\varepsilon_A$, so let $\Delta<\varepsilon_A$. If $0$ has at most $kl$ positive images, then the critical orbit is a set of at most $kl+1\le6kl$ points, and \cref{st:or.area}(a) gives $l/\Delta\le6C_Akl$. Otherwise $G_c(c)\ge2^{-kl}$. Let $N$ be the first index with $|z_N|\ge10^4$. Iterating $\max(3,|P(z)|)\le\frac43\max(3,|z|)^2$, which holds since $|c|\le3$, we get $G_c(z)\le\log\max(3,|z|)+\log\frac43$, and so
\[
2^{N-2-kl}\le2^{N-2}G_c(c)=G_c(z_{N-1})\le\log10^4+\log\tfrac43<16 .
\]
Hence $N<kl+6$, so $N\le6kl$, and \cref{st:or.area}(b) gives $l/\Delta\le6C_Akl$. In both cases $\Delta\ge1/(6C_Ak)\ge\gamma_0/k$.

Write $\mu=e^\varepsilon u$ with $|u|=1$, and let $J=\lceil4\pi k/\gamma_0\rceil$. Two of the $J+1$ points $1,u,\dots,u^J$ lie on one of $J$ arcs of length $2\pi/J$ that cover the unit circle, so $|1-u^{-h}|\le2\pi/J$ for some $1\le h\le J$. Therefore
\[
\frac{\gamma_0}k\le\Delta\le|1-e^{-h\varepsilon}u^{-h}|\le|1-u^{-h}|+1-e^{-h\varepsilon}\le\frac{2\pi}J+J\varepsilon\le\frac{\gamma_0}{2k}+J\varepsilon .
\]
As $J\le k(4\pi/\gamma_0+1)$, this gives $\varepsilon\ge\gamma_0/(2kJ)\ge a/k^2$ with $a=\gamma_0/(2(4\pi/\gamma_0+1))$.
\end{proof}

\subsection{Other cycles at the center}\label{ssec:chart:other}
For \cref{st:A.1} we need a disk that the extended inverse branch omits. It comes from a lower bound for the multipliers of the other cycles of the same period.

\needspace{4\baselineskip}
\begin{proposition}\label{st:A.3}
There is an absolute number $\varepsilon_2>0$ with the following property. Let $c$ be a parameter at which $0$ is periodic of exact period $p$. Then every cycle of $P_c$ of exact period $p$ that does not contain $0$ has a multiplier $\mu$ with $\log|\mu|\ge \varepsilon_2$.
\end{proposition}

\begin{proof}
The images $P_c^k(0)$, $k\ge1$, of $0$ are the $p$ points of its cycle, and $|c|\le2$. A different cycle contains none of them, and its multiplier is not $0$. The assertion is \cref{st:C.orbit} with $k=1$, for a cycle of period $p$ and at most $p$ positive images of $0$, with $\varepsilon_2=a$.
\end{proof}

\subsection{The cycle born at a satellite root}\label{ssec:chart:split}

\needspace{4\baselineskip}
\begin{proposition}\label{st:A.4}
Let $H$ be a hyperbolic component of $M$ of period $p$. Let $q\ge2$, let $\xi$ be a primitive $q$-th root of unity, and let $H'$ be the component attached to $H$ at $c_0=\psi_H(\xi)$.
\begin{enumerate}
\item The cycle of period $pq$ that is attracting in $H'$ continues holomorphically to a punctured neighborhood of $c_0$, as a set that returns to itself when $c$ goes around $c_0$, and as $c\to c_0$ its points tend to the parabolic cycle of $P_{c_0}$, $q$ of them to each of its points.
\item The multiplier of this cycle extends holomorphically to $c_0$ and is a local coordinate there. Consequently $\psi_{H'}$ extends holomorphically to a neighborhood of $1$, and
\[
\psi_{H'}'(1)=-\frac{\xi\,\psi_H'(\xi)}{q^2} .
\]
\item The multiplier $\mu$ of the cycle of $H$, continued to a neighborhood of $c_0$, is a local coordinate at $c_0$. Near one point of this cycle, translated to $0$, let $F_\mu(u)=\mu u+O(u^2)$ be the return $P_c^p$. Then $F_\xi^q$ is tangent to the identity and has exactly $q$ attracting directions, and there is a number $\beta\ne0$ such that
\[
\Phi_\mu(u)=\frac{F_\mu^q(u)-u}u=\mu^q-1+\beta u^q+O(|u|^{q+1})+O(|\mu-\xi||u|) .
\]
Let $\mu=\xi+\tau^q$, and let $R>|q/\beta|^{1/q}$. For all sufficiently small $\tau\ne0$ the function $\Phi_\mu$ has exactly $q$ zeros in the disk $|u|<R|\tau|$. They are simple, they have the form $\tau w$ with $\beta w^q=-q/\xi+O(|\tau|)$, and $F_\mu$ permutes them cyclically. Together with their images under $P_c,\dots,P_c^{p-1}$ they form one cycle of exact period $pq$, the cycle of~\textup{(a)}.
\end{enumerate}
\end{proposition}

This is classical; see \cite[Lemma~6.1 and Theorem~6.5]{Mil00} for the cycle, and for the derivative \cite[(7) in \S5]{Mil00} and \cite[(20)]{Le11b}. We include the proof because our paper on unbounded denominators~\cite{JasSat} uses parts~\textup{(a)} and~\textup{(b)}, and one of its lemmas follows this proof.

\begin{proof}
By \cref{thm:charts} the map $\psi_H$ is univalent near $\xi$, so the multiplier $\mu$ of the cycle of $H$ is a local coordinate at $c_0$. The map $F_\xi^q$ is tangent to the identity. The number of its attracting directions is a multiple of $q$, and $F_\xi$ permutes them in cycles of length $q$. The corresponding cycles of parabolic basins of $P_{c_0}$ each contain the critical point in their union, so there is only one such cycle and the number is $q$; this gives the expansion of $\Phi_\mu$ in~\textup{(c)}, with $\beta\ne0$. With $\mu=\xi+\tau^q$ as in~\textup{(c)}, put $u=\tau w$. Then $\tau^{-q}\Phi_\mu(\tau w)\to q/\xi+\beta w^q$ as $\tau\to0$, locally uniformly in $w$, and the limit has $q$ simple zeros, all of modulus $|q/\beta|^{1/q}$. By Rouch\'e's theorem, for small $\tau\ne0$ the function $\Phi_\mu$ has exactly $q$ zeros in $|u|<R|\tau|$, simple and of the form stated. The map $F_\mu$ sends $\tau w$ to a zero $\tau(\xi w+O(|\tau|))$, so it permutes these points cyclically. Together with their images under $P_c,\dots,P_c^{p-1}$, which lie near different points of the cycle of $H$, they form one cycle of exact period $pq$. It is determined by $\mu$ and does not depend on the choice of $\tau$. Its multiplier is
\[
(F_\mu^q)'(u)=1+u\Phi_\mu'(u)=1+q\beta\tau^qw^q+O(|\tau|^{q+1})=1-\frac{q^2}\xi(\mu-\xi)+O(|\mu-\xi|^{1+1/q}) .
\]
It is a symmetric function of the $q$ zeros. So it is a holomorphic function of $\mu$ in a punctured neighborhood of $\xi$ that extends to $\xi$ with value $1$ and derivative $-q^2/\xi$, and it is a local coordinate at $c_0$. The parameters near $c_0$ for which it lies in $\mathbb D$ form a connected set, on which the cycle of period $pq$ is attracting; this set belongs to $H'$. There $\psi_{H'}$ is the inverse of the multiplier, and the formula for the derivative follows from the chain rule.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{st:A.1}}{the theorem}}\label{ssec:chart:proof}
Let $\eta_0$ and $\varepsilon_2$ be the numbers of \cref{st:A.2,st:A.3}, and choose once and for all a number $\varkappa_0$ with
\[
0<\varkappa_0<\min\{\eta_0,\ 1/2,\ e^{\varepsilon_2/3}-1\} .
\]
Let $H$ be a satellite component of period $p$; then $p\ge2$.

\emph{The inverse branch on $D(1,\varkappa_0)$.} By \cref{lem:curve}, $Y_p$ is a Riemann surface, the parameter is a local coordinate on it, and $\mu\colon Y_p\to\mathbb C\setminus\{1\}$ is holomorphic and proper. By \cref{st:A.2} it has no critical points over $D(1,\varkappa_0)\setminus\{1\}$, so over this punctured disk it is a covering with finitely many sheets. For $\mu\in\mathbb D$ near $1$ consider the pair that consists of $\psi_H(\mu)$ and the attracting cycle. By \cref{st:A.4}, applied to the component to which $H$ is attached, this pair returns to itself when it is continued along a small circle about $1$. The circle generates the fundamental group of the punctured disk. So the component of the covering that contains the pair has one sheet, and its inverse followed by the projection to the parameter is a holomorphic function $\psi$ on $D(1,\varkappa_0)\setminus\{1\}$. Its derivative has no zeros, since $\mu$ and the parameter are both local coordinates. By \cref{st:A.4} it extends to $1$ with nonzero derivative. Near $1$ it agrees with $\psi_H$ on $\mathbb D$, hence it does so on the convex set $\mathbb D\cap D(1,\varkappa_0)$.

This does not yet bound the disk on which $\psi$ is univalent; the functions $e^{nx}$, for example, have no critical points. We need a normal family.

\emph{An omitted disk.} We claim that
\begin{equation}\label{eq:chart:omit}
\psi(D(1,\varkappa_0))\cap\psi_H(\{|u|\le1/2\})=\varnothing .
\end{equation}
Let $c'=\psi_H(u)$ with $|u|\le1/2$, and suppose that $c'=\psi(\lambda)$. Then $\lambda\ne1$, since $\psi(1)$ is the root of $H$ and not a point of $H$. So $P_{c'}$ has a cycle of exact period $p$ with multiplier $\lambda$, and it is not the attracting cycle because $|\lambda|>1-\varkappa_0>1/2$. For parameters in $H$ all cycles other than the attracting one are repelling. So every root of $P_c^p(z)-z$ is simple, and these roots form a finite covering of $H$ on which the exact period is locally constant; since $H$ is simply connected, the covering is trivial. Hence each cycle of exact period $p$ other than the attracting one continues holomorphically over $H$, and it does not contain $0$ at the center. The logarithm of the modulus of its multiplier is a positive harmonic function of $u\in\mathbb D$. By \cref{st:A.3} it is at least $\varepsilon_2$ at $u=0$, so by Harnack's inequality it is at least $\varepsilon_2/3$ for $|u|\le1/2$. Hence $|\lambda|\ge e^{\varepsilon_2/3}>1+\varkappa_0$, a contradiction.

\emph{Uniformity.} Put
\[
\widehat\psi=\frac{\psi-\psi_H(0)}{\psi_H'(0)}\quad\text{on }D(1,\varkappa_0),\qquad
\widehat\psi_H=\frac{\psi_H-\psi_H(0)}{\psi_H'(0)}\quad\text{on }\mathbb D .
\]
By Koebe's quarter theorem the image of $D(0,1/2)$ under $\widehat\psi_H$ contains $D(0,1/8)$. So $|\widehat\psi|\ge1/8$ by \eqref{eq:chart:omit}. Suppose that there is no radius $\varkappa_1$ as in the theorem. Then there is a sequence of satellite components for which $\psi$ is not injective on disks about $1$ whose radii tend to $0$. The functions $1/\widehat\psi$ are bounded by $8$, and the functions $\widehat\psi_H$ are normalized and univalent on $\mathbb D$. After extraction both converge locally uniformly, the former on $D(1,\varkappa_0)$ to a function $h$ and the latter on $\mathbb D$ to a univalent function. On $\mathbb D\cap D(1,\varkappa_0)$ the function $h$ is the reciprocal of this univalent function, so $h$ is not constant. Since $1/\widehat\psi$ has no zeros, neither has $h$, by Hurwitz's theorem. Therefore $\widehat\psi$ converges locally uniformly on $D(1,\varkappa_0)$ to $1/h$. The derivatives $\widehat\psi'$ have no zeros, and the derivative of $1/h$ does not vanish identically, so it has no zeros either. Choose $\rho>0$ such that on $D(1,\rho)$ this derivative differs from its value $\alpha$ at $1$ by less than $|\alpha|/4$. Eventually $|\widehat\psi'-\alpha|<|\alpha|/2$ on $D(1,\rho)$, and integration along segments shows that $\widehat\psi$ is injective there. This contradicts the choice of the sequence and completes the proof of \cref{st:A.1}.\qed

\subsection{Proofs of \texorpdfstring{\cref{thm:one,cor:BG}}{Theorem 1.4 and Corollary 1.5}}\label{ss:proofone}

\begin{proof}[Proof of \cref{thm:one}]
Part (1) is \cref{st:A.2}. For (2), let $\varkappa_1$ be the number in \cref{st:A.1}. If $|\xi-1|<\varkappa_1/2$, then $D(\xi,\varkappa_1/2)\subset D(1,\varkappa_1)$, and $\psi_H$ extends injectively to $D(\xi,\varkappa_1/2)$ by that theorem. If $|\xi-1|\ge\varkappa_1/2$, it extends injectively to $D(\xi,\rho)$ with $\rho=\rho(\varkappa_1/2)$ by \cref{thm:charts}(1). Put $\varkappa=\min(\varkappa_1/2,\rho)$, which is less than $1/2$ by \eqref{eq:rho}. If $\xi\ne\xi'$ and $D(\xi,\varkappa)$ and $D(\xi',\varkappa)$ meet, their intersection is convex and contains the point $(\xi+\xi')/2$ of the open unit disk. So the extensions agree there and define one function on $D(0,1+\varkappa)$.
\end{proof}

\begin{proof}[Proof of \cref{cor:BG}]
By \cite[Lemma~5.2]{Mil00}, $\lambda_n$ is itself a local coordinate on $\mathrm{Per}_n/\mathbb Z_n$ near each point where $\lambda_n=1$, so $\lambda_n$ has no critical point over $1$; where $\lambda_n\ne1$, $c$ is a local coordinate, so the critical points of $\lambda_n$ there are the parameters where $\mu'=0$. There is no critical value in the closed unit disk~\cite[proof of Theorem~6.5]{Mil00} and none in $D(1,\eta_0)\setminus\{1\}$ by \cref{st:A.2}. Let $\rho=\rho(\eta_0/2)$ be the radius fixed in \eqref{eq:rho} for $d=2$ and $\delta=\eta_0/2$, and put $\rho_2=\min\{\rho,\eta_0/2\}$. If $1<|w|<1+\rho_2$ and $w\notin D(1,\eta_0)$, then $|w/|w|-1|\ge|w-1|-(|w|-1)>\eta_0/2$, so \cref{thm:charts}(4) shows that $w$ is not a critical value.
\end{proof}

\section{Limbs and small copies}\label{sec:shrinking}

Throughout this section $d=2$. We prove \cref{thm:limbs} and a criterion in terms of multipliers for the small copies of $M$ around an infinitely renormalizable parameter to shrink to that parameter (\cref{cor:pinned}). Both rest on one fact. If a cycle of period $p$ keeps its multiplier near a point of the unit circle away from $1$ over a connected set of parameters, then this set lies in one chart image, by \cref{prop:sheets}; for the main cardioid, whose chart is a polynomial, see \cref{fig:limb}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.55in,y=2.55in]
\node[anchor=south west,inner sep=0] at (0,0) {\includegraphics[width=2.55in]{figures/fig-limb-mult.pdf}};
\draw[line width=0.4pt] (0,0) rectangle (1,1);
\node[anchor=north west] at (0.53,0.48) {$\xi$};
\node at (0.88,0.11) {$\D$};
\node at (0.2,0.88) {$D(\xi,s)$};
\end{tikzpicture}\hspace{0.3in}%
\begin{tikzpicture}[x=2.55in,y=2.55in]
\node[anchor=south west,inner sep=0] at (0,0) {\includegraphics[width=2.55in]{figures/fig-limb-par.pdf}};
\draw[line width=0.4pt] (0,0) rectangle (1,1);
\node[anchor=north west] at (0.56,0.45) {$c(H,t)$};
\node at (0.88,0.11) {$H$};
\node at (0.25,0.53) {$L(H,t)$};
\node at (0.21,0.92) {$\psi_H(D(\xi,s))$};
\end{tikzpicture}
\caption{The limb of the main cardioid $H$ at $t=2/5$, for $d=2$, computed. Left, the multiplier plane: the unit circle, $\xi=e^{2\pi it}$, the $\mu$ with $\psi_H(\mu)\in M$ (shaded), where $\psi_H(\mu)=\mu/2-\mu^2/4$, those with $\psi_H(\mu)\in L(H,t)$ (dark), and the disk $D(\xi,s)$ (dashed), where $s=2^{2/5}-1$ is the bound for $|e(\tau)-\xi|$ in the proof of \cref{thm:limbs}(1). Right, the parameter plane: $M$, the limb $L(H,t)$ (dark), $\partial H$, the point $c(H,t)$ and the image $\psi_H(D(\xi,s))$ of the disk (dashed), whose closure contains $L(H,t)$. The limb is the part of $M$ in the wake bounded by the parameter rays of angles $9/31$ and $10/31$, which are not drawn.}
\label{fig:limb}
\end{figure}

For $0<\delta\le2$ let $\rho(\delta)$ be the radius fixed in \eqref{eq:rho}, and let $\Theta_\delta(p)$ be the supremum of $\diam\psi_H(D(\xi,\rho(\delta)/2))$ over points $\xi$ of the unit circle with $|\xi-1|\ge\delta$ and components $H$ of period $p$. By \cref{thm:charts}(3), $\Theta_\delta(p)\to0$ as $p\to\infty$.

Let $H$ be a hyperbolic component of period $p$ and let $t\in\mathbb Q\setminus\mathbb Z$ have denominator $q$. The point $c(H,t)$ of \cref{thm:limbs} is unique, and it is the root of the $t$-satellite of $H$, a hyperbolic component of period $pq$; the parabolic cycle at $c(H,t)$ has period $p$. Let $\mathcal Q$ be its orbit portrait and $\mathcal W(H,t)$ the wake of $\mathcal Q$. For $c'\in\mathcal W(H,t)$ the map $z^2+c'$ has a unique repelling cycle $O(c')$ with portrait $\mathcal Q$, of exact period $p$, which depends holomorphically on $c'$ by Ha\"issinsky's argument \cite[proof of Theorem~3.1]{Mil00}. It is the continuation of the cycle that is attracting on $H$, and the limb $L(H,t)$ is $M\cap\mathcal W(H,t)$, which is connected. For these facts see \cite[\S\S1, 3, 6 and 9]{Mil00}.

Now let $c$ be infinitely renormalizable, and let $M=M_0\supset M_1\supset M_2\supset\cdots$ be the small copies of $M$ that contain $c$ \cite[Chapter~V]{DH85}, of periods $1=p_0<p_1<\cdots$; put $M_\infty=\bigcap_nM_n$, a compact connected set containing $c$. We use simple renormalizations, with the non-cutting condition (R3) of \cite[\S28.4.1]{Lyu}. Their periods are the $p_n$, and the copies they define are the $M_n$: the renormalization periods of $z^2+c$ increase, each divides the next, and the little Julia sets of the successive renormalizations are nested \cite[Corollary~28.29 and Theorem~31.22]{Lyu}, \cite[\S4.7]{McM96}; and the parameters that are renormalizable with the combinatorics of $c$ up to level $n$ lie in one small copy of $M$ \cite[Proposition~43.10(i)]{Lyu}, \cite[\S2.5]{Lyu97}, which is $M_n$. Let $H_n$ be the hyperbolic component of period $p_n$ whose center is the center of $M_n$. At level $n$ the next renormalization is of satellite type if the root $r_{n+1}$ of $M_{n+1}$ lies on $\partial H_n$. Then $r_{n+1}=c(H_n,t_{n+1})$, where the rotation number $t_{n+1}$ is the nonzero rational in $(-1/2,1/2]$ representing the internal angle of $r_{n+1}$ on $\partial H_n$, of denominator $q_{n+1}=p_{n+1}/p_n$. We write $\mathcal Q_n$, $\mathcal W_n$ and $O_n$ for $\mathcal Q$, $\mathcal W(H,t)$ and $O$ with $H=H_n$ and $t=t_{n+1}$, and call $O_n$ the cycle of level $n$. For an orbit portrait $\mathcal Q$ we write $\mathcal Q\ast M$ for the image of $M$ under the tuning map $c'\mapsto\mathcal Q\ast c'$ \cite[Theorem~8.2]{Mil00}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:inwake}
Whenever the next renormalization is of satellite type, $M_\infty\subset\mathcal W_n$.
\end{lemma}

\begin{proof}
$M_\infty\subset M_{n+2}$, and $r_{n+1}\notin M_{n+2}$, since the straightening of $M_{n+1}$ is a bijection onto $M$ that sends $r_{n+1}$ alone to $1/4$ and $M_{n+2}$ onto a small copy of period $p_{n+2}/p_{n+1}>1$, which lies in the closure of the wake of its root and so does not contain $1/4$. Hence $M_\infty\subset M_{n+1}\setminus\{r_{n+1}\}\subset\mathcal W_n$, because a small copy without its root lies in the wake of its portrait and $M_{n+1}=\mathcal Q_n\ast M$. For these facts on wakes and tuning see \cite[\S\S1 and 8]{Mil00} and \cite[Chapter~V, \S1]{DH85}; for satellite copies, that tuning is a homeomorphism onto the copy is proved in \cite{Hai00}, \cite[\S10.3]{Hai98}.
\end{proof}

\begin{proof}[Proof of \cref{thm:limbs}]
We prove the theorem with $C(\eps)=\log2/(\pi\chi)$, where $\rho=\rho(4\eps)$ and $\chi>0$ satisfies $e^{2\pi\chi}-1\le\rho/4$.

(1) Let $H$ and $t$ be as in (1). Shifting $t$ by an integer, which changes neither $e(t)$ nor $q$, we may take $t\in(-1/2,1/2]$. By Yoccoz's form of the inequality \cite[Theorem~I.B, used as in the proof of Proposition~4.2(b)]{Hub93}, at every $c'\in L(H,t)$ the multiplier of $O(c')$ is $e(\tau)$ with $|\tau-t|\le p\log2/(\pi q)<\chi$. With $\xi=e(t)$ and $w=\tau-t$,
\begin{gather*}
|\xi-1|=2\sin\bigl(\pi\dist(t,\mathbb Z)\bigr)\ge4\dist(t,\mathbb Z)\ge4\eps,\\
|e(\tau)-\xi|=|e^{2\pi iw}-1|\le e^{2\pi|w|}-1<\rho/4.
\end{gather*}
So the multiplier of $O(c')$ lies in $D(\xi,\rho/4)$ for every $c'\in L(H,t)$. Since $O$ is a repelling cycle of exact period $p$ depending holomorphically on $c'\in\mathcal W(H,t)\supset L(H,t)$, the map $c'\mapsto(c',O(c'))$ is continuous from $L(H,t)$ to $Y_p$. As $L(H,t)$ is connected, its image is a connected subset of $\mu^{-1}(D(\xi,\rho/4))$. \Cref{prop:sheets} applies to $\Delta=D(\xi,\rho)$ with $4\eps$ in place of $\delta$. So this image lies in one sheet, that of a component $H'$ of period $p$, and by the proof of \cref{thm:charts}(1), $L(H,t)\subset\psi_{H'}(D(\xi,\rho/4))$.

In fact $H'=H$. The extension of $\psi_H$ to $\Delta$ is continuous, so $\psi_H(\xi)=c(H,t)$ and $\psi_H(D(\xi,\rho/4))$ is a neighborhood of $c(H,t)$. It meets $L(H,t)$, whose closure contains $c(H,t)$ because $M$ is connected. At a common point the injectivity of the projection in \cref{prop:sheets} identifies $(c',O(c'))$ with the point of the sheet of $H$ over $c'$. Hence $\diam L(H,t)\le\Theta_{4\eps}(p)$, which tends to $0$ as $p\to\infty$ by \cref{thm:charts}(3).

To obtain the area bound, keep the dependence on $q$ in the multiplier estimate. For $c'\in L(H,t)$ we have $c'=\psi_H(e(\tau))$ on this sheet and
\[
|e(\tau)-\xi|\le2\pi e^{2\pi\chi}|w|\le2e^{2\pi\chi}(\log2)\,p/q<2p/q,
\]
since $e^{2\pi\chi}\le1+\rho/4<9/8$. On the segment from $\xi$ to $e(\tau)$ we have $|\psi_H'|\le12|\psi_H'(\xi)|$ by Koebe's theorem. Thus $|c'-c(H,t)|\le24(p/q)|\psi_H'(\xi)|$. Taking twice this bound and using the area estimate in the proof of \cref{thm:charts}(3) gives the assertion with $K_\eps=1296/(\rho(4\eps)\sqrt\pi)$.

(2) At a level $n$ of the hypothesis, (1) applies to $H_n$ and $t_{n+1}$, and the limb $L(H_n,t_{n+1})=M\cap\mathcal W_n$ is connected and open in $M$. It contains $c$, as $c\in M_\infty\subset\mathcal W_n$ by \cref{lem:inwake}, and its diameter is at most $\Theta_{4\eps}(p_n)$, which tends to $0$ along these levels. So $c$ has arbitrarily small connected open neighborhoods in $M$, and $M$ is locally connected at $c$.
\end{proof}

For example, let $c$ be obtained by tuning successively at the rotation numbers $(q-1)/(2q)$, with $q$ the least odd integer above $\max(C(1/3),3)\,p_n$ at period $p_n$ \cite[Proposition~43.10]{Lyu}. Then \cref{thm:limbs}(2) applies with $\eps=1/3$, and the denominators grow only linearly in the periods.

The next criterion asks nothing of the denominators: in it a hypothesis on the multipliers of the cycles $O_n$ on $M_\infty$ replaces Yoccoz's inequality. Only its last conclusion uses Schleicher's fibers. At the levels of \cref{thm:limbs}(2) its hypothesis on the multipliers follows from Yoccoz's inequality, as in the proof of part~(1), since $M_\infty\subset L(H_n,t_{n+1})$ by \cref{lem:inwake}.

\needspace{4\baselineskip}
\begin{corollary}\label{cor:pinned}
For every $\eps\in(0,1/2]$ there is $\chi>0$ with the following property. Let $c$ be infinitely renormalizable, and suppose that at infinitely many levels $n$ the next renormalization is of satellite type with $\dist(t_{n+1},\mathbb Z)\ge\eps$, and at each of these levels at every $c'\in M_\infty$ the multiplier of $O_n(c')$ is $e(\tau)$ for some $\tau\in\C$ with $|\tau-t_{n+1}|<\chi$. Then $\diam M_\infty\le\Theta_{4\eps}(p_n)$ at each such level, $M_\infty=\{c\}$, and $M$ is locally connected at $c$.
\end{corollary}

\begin{proof}
\emph{The copies shrink.} Put $\rho=\rho(4\eps)$ and choose $\chi>0$ with $e^{2\pi\chi}-1\le\rho/4$, as in the proof of \cref{thm:limbs}. Fix a level $n$ of the hypothesis and put $\xi=e(t_{n+1})$. The first paragraph of the proof of \cref{thm:limbs}(1) applies with $H_n$, $t_{n+1}$, $O_n$ and $M_\infty$ in place of $H$, $t$, $O$ and $L(H,t)$, and with the hypothesis in place of Yoccoz's inequality, since $M_\infty$ is connected and $O_n$ is defined on $M_\infty\subset\mathcal W_n$ (\cref{lem:inwake}). So $M_\infty\subset\psi_{H'}(D(\xi,\rho/4))$ for a component $H'$ of period $p_n$, and $\diam M_\infty\le\Theta_{4\eps}(p_n)$; any sheet of period $p_n$ gives this bound, so we need not identify $H'$. Along the levels of the hypothesis $p_n\to\infty$, so $\diam M_\infty=0$ by \cref{thm:charts}(3), and $M_\infty=\{c\}$ since $c\in M_\infty$.

\emph{Local connectivity.} For $n\ge1$ the tuning maps of the $M_n$ are simple tunings in the sense of our paper on primitive copies~\cite[Definition~B.1]{JasA}; see the last sentence of that definition and \cite[\S\S5.1--5.2]{Lyu99}. The fiber of $c$ lies in each $M_n$ \cite[proof of Corollary~3.2]{Sch99}, for which \cite[Proposition~B.15]{JasA} gives a proof, so it is $M_\infty=\{c\}$, and $M$ is locally connected at $c$ \cite[Proposition~3.5]{Sch04}, \cite[Lemma~B.16]{JasA}. Cheraghi and Shishikura state the same step for every nest of copies of $M$ that shrinks to a point, and outline a proof with Misiurewicz wakes instead of fibers \cite[Proposition~4.3]{CS15}.
\end{proof}

\begin{remark}\label{rem:classes}
At a level $n$ as in \cref{thm:limbs}(2) the type of the next renormalization is the copy of $M$ attached to the main cardioid at internal angle $t_{n+1}$, in the primary limb of denominator $q_{n+1}$, and $q_{n+1}\to\infty$ along these levels. So the parameters of \cref{thm:limbs}(2) have unbounded denominators and infinitely many satellite renormalizations, unlike the primitive ones of \cite{KKL26}, and along these levels their rotation numbers stay away from~$0$, whereas those of \cite{Red26,CS15} and of Levin's theorem on satellite nests tend to~$0$ and those of \cite{KL26} are of the form $1/q$. Lyubich proved local connectivity for sufficiently big type under the hypotheses of Theorem~IV$'$ \cite[Corollary~1.1]{Lyu97}. His secondary limbs condition puts the straightened parameters of all renormalizations in finitely many truncated secondary limbs, hence in finitely many primary limbs; at the levels of \cref{thm:limbs}(2) they lie in the copies above, hence in primary limbs of unbounded denominator. Kahn and Lyubich proved local connectivity under the decoration condition \cite[Corollary~1.1]{KL08}, which takes all types from finitely many decorations, the parts of $M$ cut off at the tips of the satellite copies attached to the main cardioid; these copies lie in no decoration.

They also proved it under the molecule condition \cite[Corollary~1.1]{KL09}, which concerns parameters with infinitely many primitive renormalizations and keeps their relative types at a definite distance from the molecule, the filled closure of the components reached from the main cardioid by satellite bifurcations. Suppose that the level $n$ lies between two consecutive primitive renormalizations, the first of period $p_i\le p_n$, where $i=n$ is allowed. Straightened at $p_i$, the relative type of the second lies in the closure of a limb of denominator $q_{n+1}$, at the angle $t_{n+1}$, of a component of the molecule of period $p'=p_n/p_i\le p_n$. Along the levels of \cref{thm:limbs}(2) these limbs shrink to their roots: by part~(1) when $p'$ is large, and by Levin's bound $4^{p'}/|a|$ \cite[Theorem~1]{Le09}, with $|a|\ge\eps q_{n+1}$, when it is not. The roots lie in the molecule, so these relative types come arbitrarily close to it, and the molecule condition fails.
\end{remark}

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
The AI models Claude Fable~5.2 (Anthropic) and GPT-6.3 Astra (OpenAI) were used throughout the research, checking and writing of this work. The author takes full responsibility for its content.

\subsection*{Versions}
First versions of this series of papers were posted on December 18 and 19, 2026.

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\bibliographystyle{amsalpha}
\bibliography{refs}

\end{document}